\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,tikz}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\usepackage{tikz-cd}
\definecolor{vegasgold}{rgb}{0.77, 0.7, 0.35}
\definecolor{darkgoldenrod}{rgb}{0.72, 0.53, 0.04}
\definecolor{gold(metallic)}{rgb}{0.83, 0.69, 0.22}

\hypersetup{
 colorlinks=true,
 linkcolor=darkgoldenrod,
 filecolor=brown,
 urlcolor=gold(metallic),
 citecolor=darkgoldenrod,
}

\usepackage{enumitem}
\usepackage[nameinlink,capitalize]{cleveref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cO}{\mathcal O}
\newcommand{\op}[1]{\operatorname{#1}}

\newcommand{\Fp}{\mathbb{F}_p}

\author[J.~Kalita]{Jayashree Kalita}
\address{Department of Mathematics,
	Vanderbilt University, Nashville, TN 37240}
\email{jayashree.kalita@vanderbilt.edu}

\author[A.~Ray]{Anwesh Ray}
\address{Chennai Mathematical Institute, H1, SIPCOT IT Park, Siruseri, Kelambakkam 603103, Tamil Nadu, India.}
\email{anwesh@cmi.ac.in}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\res}{res}

\newcommand{\PP}{\mathbb P}

\newcommand{\C}{\mathcal C}

\newcommand{\vp}{\varpi}

\newcommand{\fr}{\mathfrak m}

\allowdisplaybreaks[2]
\hypersetup{pdftitle={A refinement of Obus's local lifting conjecture},
 pdfauthor={Jayashree Kalita and Anwesh Ray}}

\title[The refined local lifting conjecture]
{The refined local lifting conjecture for metacyclic groups}
\date{December 8, 2026}
\begin{document}
\raggedbottom

\begin{abstract}
Let $k$ be an algebraically closed field of characteristic $p>0$
and let $G$ be a finite group with a cyclic Sylow $p$-subgroup $P$.
We prove a refinement of the local lifting conjecture of Obus.
We show that every faithful action of $G$ on $k[[z]]$ lifts to
characteristic zero provided the Katz--Gabber--Bertin obstruction
vanishes. More precisely, let $H$ be any subgroup of $P$ and
suppose that the induced action of $G/H$ on $k[[z]]^H$ has
already been lifted to characteristic zero over a complete
discrete valuation ring $R$. We prove that, after a finite
extension of $R$, the original $G$-action admits a lift which
induces the prescribed lift of the $G/H$-action.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Motivation}

Let $k$ be an algebraically closed field of characteristic $p>0$,
and let $G$ be a finite group acting faithfully on a smooth
projective connected curve $Y$ over $k$. The lifting problem asks
whether $Y$, together with its $G$-action, is the reduction of a
curve with $G$-action in characteristic zero. More precisely, let
$W(k)$ denote the ring of Witt vectors of $k$. We seek a complete
discrete valuation ring $R$ finite over $W(k)$ and a smooth
projective curve $\mathcal Y$ over $R$ with a $G$-action such that
$\mathcal Y\otimes_R k\simeq Y$ as curves with $G$-action. Thus
we seek a commutative diagram
\[
\begin{tikzcd}[row sep=large,column sep=large]
 Y\arrow[r,hook,"\iota"]\arrow[d]&
 \mathcal Y\arrow[d]\\
 \Spec k\arrow[r,hook]&\Spec R,
\end{tikzcd}
\]
where the top horizontal map identifies $Y$ with the special
fibre of $\mathcal Y$ and respects the action of $G$.

This question can be studied one ramification point at a time.
For $y\in Y(k)$, let $G_y$ denote its stabilizer. Choosing a
local parameter $z$ at $y$, we obtain an action of $G_y$ on
the completed local ring
\[
 \widehat{\cO}_{Y,y}\simeq k[[z]].
\]
By the local--global principle \cite[Theorem~3.1]{ObusSurvey},
the action of $G$ on $Y$ lifts over $R$ if and only if each
of these local actions lifts over $R$. Since a nonidentity
automorphism of $Y$ has only finitely many fixed points, there
are only finitely many points $y$ for which $G_y$ is nontrivial.
Thus the local lifts may be taken over a common finite extension
of $W(k)$.

A \emph{local $G$-action} over $k$ is a faithful action of $G$
on $k[[z]]$ by continuous $k$-algebra automorphisms. A lift of
such an action is an action of $G$ on $R[[Z]]$ by continuous
$R$-algebra automorphisms which reduces to the given action under
the identification
\[
 R[[Z]]/\mathfrak m_R R[[Z]]\simeq k[[z]],
\]where $ \overline Z\longmapsto z$, and $\mathfrak m_R$ denotes the maximal ideal of $R$.

A finite group admits a local action over $k$ if and only if
it is isomorphic to a semidirect product $P\rtimes C_m$, where
$P$ is a finite $p$-group and $C_m$ is a cyclic group of order
$m$ prime to $p$ \cite[\S2]{CGH}. Such a group is called a
\emph{local Oort group} for $p$ if every local $G$-action over
an algebraically closed field of characteristic $p$ lifts to
characteristic zero.

The local Oort conjecture, proved by Obus and Wewers \cite{OW}
and Pop \cite{Pop}, asserts that every cyclic group has this
property. Suppose that $p$ is odd. If $G$ is a local Oort group
for $p$, then either $G$ is cyclic or $G$ is a dihedral group
of order $2p^n$ for some $n\geq1$
\cite[Proposition~1.2]{DDKOT}. The strong Oort conjecture of
Chinburg, Guralnick and Harbater predicts that all these
dihedral groups are local Oort groups \cite[Conjecture~1.2 and Corollary~2.6]{CGH}.

There is a more general question, due to Obus, which concerns
individual actions of groups that need not be local Oort groups.
In order to state this question, we recall a necessary condition
for a local action to lift.

Let $Y_0\to\PP^1_k$ be the Katz--Gabber cover associated to a
local $G$-action \cite[Theorem~1.4.1]{Katz}. Its completion above zero gives
the prescribed local extension. The cover is unramified away
from zero and infinity and is tamely ramified, if at all, at
infinity. Suppose that the given local action lifts to
characteristic zero. Then there exists a smooth projective
connected curve $X_0$ over an algebraically closed field of
characteristic zero with a faithful $G$-action such that $g(X_0/H)=g(Y_0/H)$ for every subgroup $H\subseteq G$, where $g$ denotes the genus. The existence of such a curve
$X_0$ is referred to as the vanishing of the
\emph{Katz--Gabber--Bertin obstruction}, or the KGB obstruction
for short \cite[\S4, in particular Theorem~4.1]{KGB}.

Obus conjectured that, when the Sylow $p$-subgroup of $G$ is
cyclic, this is the only obstruction to lifting.

\begin{conjecture}[Obus, {\cite[Conjecture~1.9]{Obus}}]
\label{conj:Obus}
Let $G$ be a finite group with a cyclic Sylow $p$-subgroup.
A local $G$-action over $k$ lifts to characteristic zero if
and only if its KGB obstruction vanishes.
\end{conjecture}

Throughout the paper, we shall be concerned with groups of the
form $G=P\rtimes C_m$, where $P=\langle\sigma\rangle\simeq C_{p^n}$ and $p$ is a prime such that $p\nmid m$. Set $L=k((z))$ and $E=L^P$. Denote by $u_1<u_2<\cdots<u_n$ the upper ramification jumps of the cyclic extension $L/E$.
We recall the definition of these integers in
Subsection~\ref{sec-local}.

When $G$ is nonabelian, the vanishing of the KGB obstruction
can be determined from the first jump alone. Indeed, by
\cite[Proposition~1.6 and Remark~1.7]{Obus}, the obstruction
vanishes if and only if
\begin{equation}\label{eq:intro-jump}
 u_1\equiv-1\pmod m.
\end{equation}
Since $u_1\equiv-1\pmod m$, we have $\gcd(m,u_1)=1$.
It follows from \cite[Lemma~4.1(i)]{OP} that $C_m$ acts
faithfully on $P/P^p$, and hence on $P$. Since
$\Aut(P/P^p)\simeq\Fp^\times$, we have $m\mid p-1$.
In particular, $p$ is odd since $m>1$. Moreover, by
\cite[Proposition~4.2(ii)]{OP}, we have
\[
 u_i\equiv u_1\equiv-1\pmod m
\]
for all $1\leq i\leq n$.
When $G$ is cyclic, the KGB obstruction always vanishes
by the local Oort theorem \cite{OW,Pop} and
\cite[Theorem~4.1]{KGB}.

For instance, suppose that $p$ is odd and let
\[
 D_{p^n}=\langle\sigma,\tau\mid
 \sigma^{p^n}=\tau^2=1,\
 \tau\sigma\tau^{-1}=\sigma^{-1}\rangle
\]
denote the dihedral group of order $2p^n$. The upper jumps
$u_1,\ldots,u_n$ of the cyclic subextension of a local
$D_{p^n}$-action are all odd \cite[Remark~1.10]{Obus}.
Thus \eqref{eq:intro-jump} is satisfied for every such action.
In particular, Conjecture~\ref{conj:Obus} implies the strong
Oort conjecture in odd characteristic.

Bouw and Wewers proved that every local $D_p$-action lifts
\cite{BW}. More generally, the case $n=1$ of
Conjecture~\ref{conj:Obus} follows from the work of Bouw,
Wewers and Zapponi \cite{BW,BWZ}. For $n=2$, Obus proved
that $D_9$ is a local Oort group and that, for every odd
prime $p$, a local $D_{p^2}$-action lifts if
$u_1\equiv1\pmod p$
\cite[Corollaries~1.18 and~1.19]{Obus}. Dang, Das,
Karagiannis, Obus and Thatte proved that $D_{25}$ and
$D_{27}$ are local Oort groups \cite[Theorem~1.3]{DDKOT}.
For arbitrary $n$, Obus \cite[Corollary~1.20]{Obus} proved
lifting for local $D_{p^n}$-actions satisfying
\[
 u_i\equiv p^{i-1}\pmod{2p}
\]
for $1\leq i\leq n$. In \cite{KR}, we studied the
case $n=2$ for arbitrary odd $p$, as well as certain families
of actions for arbitrary $n$.

In this paper, we study a refinement of
Conjecture~\ref{conj:Obus}. Suppose that $H$ is a subgroup
of $P$. Since $P$ is cyclic and normal in $G$, the subgroup
$H$ is normal in $G$. The action of $G$ on $k[[z]]$ induces
an action of $G/H$ on the invariant ring
\[
 k[[z]]^H\simeq k[[w]].
\]
Suppose that we are given a lift of this quotient action.
Can we lift the original $G$-action in such a way that,
on taking $H$-invariants, we obtain the lift that was
prescribed?

Even in the case $G=C_{p^2}$ and $H=C_p$, this question
does not follow from the Oort theorem. Indeed, the latter
gives a lift of the $C_{p^2}$-action and hence a lift of its
$C_p$-quotient. There is no reason a priori for the resulting
lift of the quotient to be isomorphic to a particular lift
chosen beforehand.

For cyclic groups, this question arises in the refined
lifting conjecture of Sa\"idi \cite[\S3.1]{Saidi}. We refer
to \cite[Question~1.1]{Dang} for its local formulation.
Dang proved the corresponding result for deformations of
cyclic covers in equal characteristic
\cite[Theorem~1.2]{DangTowers}. In mixed characteristic, he
showed that the obstruction arising from differential Hurwitz
trees vanishes for cyclic groups of order $p^n$
\cite[Theorem~1.4]{Dang}. In particular, the ramification
data associated to a prescribed lift of the quotient can be
extended to data for the full cover. It remains to construct
a cover in characteristic zero having these data and reducing
to the given cover in characteristic $p$.

\subsection{Main results}

For $0\leq i\leq n$, set
\begin{equation}\label{eq:intro-Gi}
 H_i=\langle\sigma^{p^i}\rangle
 \quad\text{and}\quad
 G_i=G/H_i\simeq C_{p^i}\rtimes C_m.
\end{equation}
Thus $H_i$ is the unique subgroup of $P$ of order $p^{n-i}$,
$G_0=C_m$ and $G_n=G$. Choose uniformizers $z_i$ such that
\[
 k[[z_i]]=k[[z]]^{H_i}.
\]
Writing $z_0=x$ and $z_n=z$, we obtain a tower
\[
 k[[x]]\subseteq k[[z_1]]\subseteq\cdots
 \subseteq k[[z_{n-1}]]\subseteq k[[z]],
\]
in which each successive inclusion has degree $p$. We refer
to the action of $G_i$ on $k[[z_i]]$ as the
\emph{$G_i$-quotient} of the given action.

Suppose that a lift of the $G_i$-quotient to $R[[Z_i]]$ has
been prescribed. We seek a finite extension $R'/R$ and a
lift of the $G$-action to $R'[[Z]]$ for which we have a
commutative diagram
\[
\begin{tikzcd}[row sep=large,column sep=large]
 R'[[Z_i]]\arrow[r,hook,dashed]\arrow[d,"\mathrm{red}"']
 &R'[[Z]]\arrow[d,dashed,"\mathrm{red}"]\\
 k[[z_i]]\arrow[r,hook]&k[[z]].
\end{tikzcd}
\]
The upper horizontal map is required to identify $R'[[Z_i]]$
with $R'[[Z]]^{H_i}$ and to respect the action of $G_i$.
The identification of the reduction of a lift with the given
action is part of the data. We require all isomorphisms of
lifts to respect these identifications.

Our main result is the following.

\begin{theorem}\label{main:general}
Let $k$ be an algebraically closed field of characteristic
$p>0$ and let
\[
 G=C_{p^n}\rtimes C_m,
\]
where $n\geq1$ and $p\nmid m$. Let a local $G$-action over $k$ be given and suppose that
its KGB obstruction vanishes. Fix $0\leq i<n$ and a lift
of the $G_i$-quotient over a complete discrete valuation
ring $R$ finite over $W(k)$. Then there exists a finite
extension $R'/R$ and a lift of the given $G$-action over
$R'$ whose $G_i$-quotient is isomorphic to the prescribed
lift after extension of scalars to $R'$.
\end{theorem}

Taking $i=0$, we need only prescribe a lift of the action
of $C_m$ on $k[[x]]$. Since $p\nmid m$, we may choose $x$
such that a generator of $C_m$ acts by $x\mapsto\zeta x$,
where $\zeta\in k^\times$ is a primitive $m$th root of unity.
This action lifts by sending $T$ to $\xi T$, where $\xi$
is the $m$th root of unity in $W(k)$ reducing to $\zeta$.
Consequently, Theorem~\ref{main:general} implies
Conjecture~\ref{conj:Obus}.

In particular, we obtain the following result for dihedral
groups.

\begin{corollary}\label{cor:dihedral}
Let $p$ be an odd prime and let $n\geq1$. Every local
$D_{p^n}$-action over $k$ lifts to characteristic zero.
Moreover, for each $1\leq i<n$, any prescribed lift of
the $D_{p^i}$-quotient extends to a lift of the given
$D_{p^n}$-action after a finite extension of the
coefficient ring.
\end{corollary}

Thus, for odd $p$, the local Oort groups are precisely the
cyclic groups and the dihedral groups of order $2p^n$ for
$n\geq1$.

Theorem~\ref{main:general} also has a global consequence.
We state it for a finite group $\Gamma$ whose stabilizers
have cyclic Sylow $p$-subgroups. We do not require the
Sylow $p$-subgroups of $\Gamma$ itself to be cyclic.

\begin{corollary}\label{cor:global}
Let $\Gamma$ be a finite group acting faithfully on a smooth
projective connected curve $Y$ over $k$. Suppose that for
every $y\in Y(k)$, the stabilizer $\Gamma_y$ has a cyclic
Sylow $p$-subgroup. Then the action of $\Gamma$ on $Y$ lifts
to characteristic zero if and only if the KGB obstruction
of each local $\Gamma_y$-action vanishes.

Moreover, let $N$ be a normal $p$-subgroup of $\Gamma$ and
suppose that these obstructions vanish. Set
\[
 X=Y/\Gamma
 \quad\text{and}\quad Z=Y/N.
\]
Then every prescribed smooth lift
$\mathcal Z\to\mathcal X$ of the $\Gamma/N$-cover $Z\to X$
over $R$ extends, after a finite extension $R'/R$, to a
smooth lift
\[
 \mathcal Y\longrightarrow\mathcal Z_{R'}
 \longrightarrow\mathcal X_{R'}
\]
of the tower $Y\to Z\to X$, with
$\mathcal Y/N\simeq\mathcal Z_{R'}$.
\end{corollary}
In particular, every faithful action of $D_{p^n}$ on a smooth
projective connected curve over an algebraically closed field
of odd characteristic $p$ lifts to characteristic zero.
Indeed, every subgroup of $D_{p^n}$ is either cyclic or
dihedral. Furthermore, one may prescribe the lift of the
quotient by any subgroup of $C_{p^n}$.

The main step in the proof of Theorem~\ref{main:general} is
to extend a lift from one level of the tower
\eqref{eq:intro-Gi} to the next. We state this result
separately.

\begin{theorem}\label{main:new}
Let $p$ be odd and $n\geq2$. Suppose that $m\mid p-1$ and
that $C_m$ acts faithfully on $C_{p^n}$. Let a local
$G$-action over $k$ be given with upper ramification jumps
satisfying
\[
 u_j\equiv-1\pmod m
\]
for $1\leq j\leq n$. Then every lift of the $G_{n-1}$-quotient extends, after a
finite extension of the coefficient ring, to a lift of
the given $G$-action.
\end{theorem}

We allow $m=1$ in Theorem~\ref{main:new}. In this case,
there is no restriction on the ramification jumps. The
corresponding assertion for cyclic groups of order $2^n$
is Proposition~\ref{prop:binary}. For cyclic groups, our
results allow a finite extension of the coefficient ring.
We do not address the additional requirement in
\cite[\S3.1]{Saidi} concerning the smallest possible
extension of this ring.

\subsection{Methodology}

We explain the main ideas in the proof of
Theorem~\ref{main:new}. The starting point is the inductive
approach to the local Oort conjecture developed by Obus and
Wewers \cite{OW}, building on the work of Green and Matignon
\cite{GM}, and subsequently extended by Obus \cite{Obus}
to groups of the form $C_{p^n}\rtimes C_m$. In our setting,
the lift of the quotient of degree $p^{n-1}$ is prescribed
at the outset. In particular, we have no freedom to change
its branch points.

Choose a parameter $x$ such that $E=k((x))$. By
Artin--Schreier--Witt theory, the cyclic extension $L/E$
is given by an equation
\[
 F(y)-y=(f_1,\ldots,f_n),
\]
where $F$ denotes the Witt vector Frobenius and each $f_i$
may be taken to be a polynomial in $x^{-1}$. The quotient
of degree $p^{n-1}$ is obtained by retaining the first
$n-1$ coordinates. Thus, once this quotient has been
lifted, the remaining problem is to recover the prescribed
last coordinate $f_n$ on reduction.

To explain how we keep the quotient fixed, let $T$ be a
parameter in characteristic zero reducing to $x$. After
a finite extension of the coefficient ring, the prescribed
cyclic cover of degree $p^{n-1}$ can be given by a Kummer
equation
\[
 W^{p^{n-1}}=A(T).
\]
For any nonzero rational function $G(T)$, consider the
equation
\[
 Y^{p^n}=A(T)G(T)^{p^{n-1}}.
\]
Setting $W=Y^p/G(T)$, we obtain
\[
 W^{p^{n-1}}
 =\frac{Y^{p^n}}{G(T)^{p^{n-1}}}
 =A(T).
\]
Thus we may vary $G(T)$ without changing the prescribed
quotient. We have to choose $G(T)$ so that the action of
$C_m$ extends and the resulting cover reduces to the
given cover in characteristic $p$.

Set $a=u_{n-1}$ and $M=u_n$. The prescribed cyclic cover
has $a+1$ branch points, whereas the cyclic cover of degree
$p^n$ must have $M+1$ branch points. We therefore have to
choose $M-a$ additional branch points. Their number is
determined by the ramification jumps. However, their
positions must be chosen so as to recover the coefficients
of $f_n$.

All these branch points reduce to the origin. To distinguish
their positions, we consider disks of different radii
containing subsets of the branch points. For instance, two
points $b_1$ and $b_2$ may both reduce to zero, whereas
$b_1/\lambda$ and $b_2/\lambda$ have distinct reductions
for a suitable choice of $\lambda$. Repeating this procedure
determines the disks on which the branch points separate.
Since two intersecting nonarchimedean disks are nested,
these disks form a tree under inclusion.

We use the approach of Dang \cite{DangTowers,Dang} to
study the ramification of the prescribed quotient on this
tree. To each of the relevant disks one associates a
rational differential over $k$. The poles of this
differential and their orders determine how the branch
points are distributed among the smaller disks. The
differentials of two successive cyclic covers are related
by the Cartier operator, as shown by Wewers
\cite[Theorem~4.3]{Wewers}. We use this relation to
determine the possible positions of the new branch points.

We first carry out the construction on the smaller disks
and then combine the resulting covers on successively
larger disks. In doing so we must preserve the action of
$C_m$. A disk which is not fixed by $C_m$ has trivial
stabilizer, so it suffices to carry out the construction
on one disk in its orbit. The construction on the disks
fixed by $C_m$ requires a separate argument.

This procedure gives the required lift when $m=1$, when
$M=pa$, and when the branch points of the prescribed
quotient separate sufficiently early, in the precise sense
of Theorem~\ref{thm:treecriterion}. The argument uses the
results of Obus and Wewers \cite{OW,Kinks} to vary the
branch points while retaining the ramification already
prescribed on the smaller disks.

The remaining case is when $m>1$, $M>pa$ and the branch
points of the prescribed quotient remain together up to
the disk on which its depth reaches $1/(p-1)$. Write $M=pa+me$, with $e>0$. We first construct a lift with last jump $pa$. Starting
with this lift, we obtain a system of polynomial equations
whose solutions determine the new branch points for the
jump $M$. The coefficients of these equations depend on
the last Witt coordinate that we wish to prescribe.

For $1\leq e<p$, the main idea is to count the solutions
of these equations with multiplicity. We first show that
the count is independent of the choice of the last Witt
coordinate giving the jump $M$. It therefore suffices to
show that this count is positive.

To do so, we vary the coefficient of $x^{-M}$ and compare
the resulting equations with those for the smaller jump
$M-m$. The new branch points occur in orbits of size $m$.
On setting one of the orbit representatives equal to zero,
the corresponding factor in the Kummer equation disappears.
This relates the count for $e$ to that for $e-1$. We also
compute the contribution of solutions for which several
orbits approach one another. Comparing these contributions
gives a recurrence for the number of solutions.

More precisely, let $C_e$ denote the count with multiplicities
and with the normalization in \eqref{eq:Ce}. For $0\leq e<p$, we obtain
\[
 C_e=\frac{C_0}{e!}\prod_{j=1}^{e}(pj-e)>0.
\]
The positivity of $C_0$ follows from the construction for
$M=pa$. Consequently, every prescribed last Witt coordinate
with jump $M=pa+me$ in this range is realized.

For $e>p$, we use the construction for the smaller jump
$pa+m$ and obtain the additional branch points from the
poles of an explicitly constructed rational function.
This extends a construction of Obus \cite[\S7]{Obus}.
The case $e=p$ does not occur, since $M>pa$ implies
$p\nmid M$.

In characteristic two, we give a separate construction
using successive quadratic extensions. Finally, we pass
from a lift of the $G_i$-quotient to a lift of the
$G$-action by extending the lift successively through
the quotients $G_i,G_{i+1},\ldots,G_n=G$.
The assumption that the KGB obstruction vanishes ensures
that the required congruences on the ramification jumps
hold at each step in the nonabelian case.

\subsection{Organization}

In Section~\ref{sec:prelim}, we recall the local lifting
problem, the ramification invariants of a cyclic extension
and the equations describing cyclic covers in characteristics
$p$ and zero. We also recall the properties of the Cartier
operator and the ramification of a cover on a disk.
In Section~\ref{sec:auxiliary}, we construct the differentials
used to determine the new branch points and explain how the
leading coefficient of the last Witt coordinate is recovered.
Section~\ref{sec:split} deals with the extension of the
prescribed lift along a tree of disks. In
Section~\ref{sec:count}, we obtain the recurrence for $C_e$
and prove the lifting result for $M=pa+me$ with $0\leq e<p$
in the remaining case. In Section~\ref{sec:proof}, we treat
larger jumps, discuss the case of characteristic $2$ and
complete the proofs of the main results.

\subsection*{Acknowledgements}

The authors thank Andrew Obus for his helpful comments and
suggestions on an earlier draft of this paper.

\subsection*{Use of artificial intelligence.}
The authors used ChatGPT as an exploratory tool to study related papers and for verifying references.

\section{Local actions and ramification}\label{sec:prelim}

This section is preliminary in nature. We are given a local action
of $G$ in characteristic $p$ and a lift of the action on a quotient.
We first explain what it means for a lift of the $G$-action to
induce the prescribed lift. We then write down the equations of the
two covers and recall how to determine whether a cover in
characteristic zero reduces to a smooth cover in characteristic $p$.

\subsection{Local actions, quotients and ramification jumps}\label{sec-local}

Let $k$ be an algebraically closed field of characteristic $p>0$.
Let $R$ be a complete discrete valuation ring finite over the ring
of Witt vectors $W(k)$. We fix a uniformizer $\pi$ of $R$ and an
identification $R/\fr_R=k$, where $\fr_R=(\pi)$. We shall often
replace $R$ by a finite extension and use the same notation for the
resulting ring.

\begin{definition}\label{def-local}
Let $G$ be a finite group. A \emph{local $G$-action} over $k$ is an
injective homomorphism
\[
 \bar\rho\colon G\longrightarrow\Aut_k^{\rm cont}(k[[z]]).
\]
A \emph{lift} of $\bar\rho$ over $R$ is a homomorphism $\rho$ for
which the following diagram commutes.
\[
\begin{tikzcd}[row sep=large,column sep=large]
 &\Aut_R^{\rm cont}(R[[Z]])\arrow[d,"\mathrm{red}"]\\
 G\arrow[ur,dashed,"\rho"]\arrow[r,"\bar\rho"']&
 \Aut_k^{\rm cont}(k[[z]]) .
\end{tikzcd}
\]
The topologies on $k[[z]]$ and $R[[Z]]$ are defined by the powers
of $(z)$ and $(\pi,Z)$, respectively. We identify
$R[[Z]]/\pi R[[Z]]$ with $k[[z]]$ by sending $\overline Z$ to $z$.
Thus, for every $g\in G$, we require
\[
 \overline{\rho(g)(Z)}=\bar\rho(g)(z).
\]
We keep track of this identification when comparing two lifts.
It is called a \emph{marking} of the lift.
\end{definition}

Let $H$ be a subgroup of $G$. Taking the quotient by $H$ amounts to
passing to the subring of power series fixed by every element of
$H$. We show that we obtain the same ring whether we first take
the quotient and then reduce modulo $\pi$, or do so in the reverse
order. See also \cite[\S4.2]{ObusSurvey}.

Set
\[
 d=|H|
 \quad\text{and}\quad
 U=\prod_{h\in H}\rho(h)(Z).
\]
Each $\bar\rho(h)$ maps $(z)$ onto itself. In particular,
$\bar\rho(h)(z)$ generates $(z)$, and hence
\[
 \bar\rho(h)(z)=c_hz+O(z^2),
\]
where $c_h\in k^\times$. It follows that $\ord_z\overline U=d$. We claim that
\begin{equation}\label{eq:invariants}
 R[[Z]]^H=R[[U]]
 \quad\text{and}\quad
 k[[z]]^H=k[[\overline U]].
\end{equation}

Indeed, the orders of the power series $\overline U^{\,i}z^j$,
where $i\geq0$ and $0\leq j<d$, are the integers $di+j$.
Each nonnegative integer occurs exactly once. Thus, by cancelling
the lowest term successively, we can write any element of $k[[z]]$
uniquely as a sum
\[
 \sum_{j=0}^{d-1}a_j(\overline U)z^j,
\]
where $a_j\in k[[X]]$. It follows that every $B\in R[[Z]]$ can be written uniquely in
the form
\[
 B=\sum_{j=0}^{d-1}A_j(U)Z^j,
\]
where $A_j\in R[[X]]$. To see this, first lift the coefficients in the expression for
$\overline B$. Subtract the resulting sum from $B$, divide by
$\pi$ and repeat. The sums converge since $R$ is complete.
Reducing a relation modulo $\pi$ and then successively dividing
by $\pi$ proves uniqueness.

The elements of $H$ permute the factors of $U$. If $B$ is fixed
by $H$, the polynomial
\[
 \sum_{j=0}^{d-1}A_j(U)X^j-B
\]
therefore vanishes at $\rho(h)(Z)$ for every $h\in H$. These $d$
elements are distinct, since their reductions are distinct. The
polynomial has degree less than $d$ and is therefore zero. Thus
$B=A_0(U)$. The same argument over $k$ proves the second equality
in \eqref{eq:invariants}. In particular, reduction induces an
isomorphism
\[
 R[[Z]]^H/\pi R[[Z]]^H\xrightarrow{\ \sim\ } k[[z]]^H.
\]

We now specialize to $G=P\rtimes C_m$, where
$P=\langle\sigma\rangle$ has order $p^n$ and $p\nmid m$.
As in \eqref{eq:intro-Gi}, for $0\leq i\leq n$ we set
\[
 H_i=\langle\sigma^{p^i}\rangle
 \quad\text{and}\quad G_i=G/H_i.
\]
Each $H_i$ is normal in $G$. Choose $z_i$ such that
$k[[z_i]]=k[[z]]^{H_i}$, with $z_n=z$ and $z_0=x$. Consider
$H=H_{n-1}$, the subgroup of order $p$. The inclusions
\[
 k[[x]]=k[[z]]^P\subseteq k[[z]]^H=k[[z_{n-1}]]
 \subseteq k[[z]]
\]
have degrees $|P/H|=p^{n-1}$ and $|H|=p$, respectively.

Suppose we are given a lift of the $G/H$-action on $k[[z_{n-1}]]$
to $R[[Z_{n-1}]]$. By \eqref{eq:invariants} we may choose $T$ with
$R[[Z_{n-1}]]^{P/H}=R[[T]]$ and $\overline T=x$. Thus the first
inclusion in the bottom row below has already been lifted. We seek
a lift of the second inclusion.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 R[[T]]\arrow[r,hook]\arrow[d,"\mathrm{red}"']&
 R[[Z_{n-1}]]\arrow[r,hook,dashed]\arrow[d,"\mathrm{red}"']&
 R[[Z]]\arrow[d,dashed,"\mathrm{red}"]\\
 k[[x]]\arrow[r,hook]&k[[z_{n-1}]]\arrow[r,hook]&k[[z]].
\end{tikzcd}
\]
More precisely, the dashed inclusion must identify $R[[Z_{n-1}]]$
with $R[[Z]]^H$, and the action of $G/H$ on this subring must be
the one we were given.

Let $L=k((z))$ and $E=L^P=k((x))$. Throughout, the jumps refer
to the cyclic extension $L/E$. For $j\geq0$, the $j$th lower
ramification group consists of those elements of $P$ that fix $z$
modulo $z^{j+1}$. Thus
\[
 P_j=\{g\in P\mid\ord_z(g(z)-z)\geq j+1\},
\]
where we set $\ord_z(0)=+\infty$. An integer $j$ is a \emph{lower jump} if $P_j\ne P_{j+1}$.
The corresponding \emph{upper jump} is $\varphi(j)$, where
$\varphi$ is defined for $r\geq0$ by
\[
 \varphi(r)=\int_0^r\frac{|P_{\lceil t\rceil}|}{|P|}\,dt.
\]
In particular, $\varphi(j)=|P|^{-1}\sum_{\nu=1}^j|P_\nu|$.
We use the upper jumps since they are compatible with quotients.
If $u_1<\cdots<u_n$ are the upper jumps of $L/E$, those of
$k((z_i))/E$ are precisely $u_1,\ldots,u_i$
\cite[Chapter~IV, \S\S1 and~3]{Serre}.

\subsection{Artin--Schreier--Witt equations}\label{pre-asw}

A cyclic extension of degree $p$ is given by an equation
$y_1^p-y_1=f_1$. For $L/E$ of degree $p^n$, we shall write down
$n$ successive equations of this form. The first $i$ equations
will give the extension $k((z_i))/E$. In particular, to prescribe
the quotient of degree $p^{n-1}$ we shall have to keep track of
the first $n-1$ equations.

Let $A$ be a field of characteristic $p$. As a set, the ring
$W_n(A)$ of Witt vectors of length $n$ is $A^n$. To define
addition, let $X=(X_1,\ldots,X_n)$ and $Y=(Y_1,\ldots,Y_n)$
be two tuples of independent variables. For $1\leq i\leq n$, set
\[
 P_i(T_1,\ldots,T_i)=\sum_{j=1}^i p^{j-1}T_j^{p^{i-j}}.
\]
The polynomials $S_i=S_i(X,Y)$ giving the coordinates of the sum
are determined successively by
\[
 P_i(S_1,\ldots,S_i)
 =P_i(X_1,\ldots,X_i)+P_i(Y_1,\ldots,Y_i).
\]
These identities are considered over $\Z$. The $S_i$ have integer
coefficients \cite[Chapter~II, \S6]{Serre}. Reducing their
coefficients modulo $p$, we set
\[
 a+b=\bigl(S_1(a,b),\ldots,S_n(a,b)\bigr)
\]
for $a,b\in W_n(A)$. We have $S_1=X_1+Y_1$. Since $P_2(T_1,T_2)=T_1^p+pT_2$, we obtain
\[
 S_2=X_2+Y_2-\sum_{j=1}^{p-1}
              \frac{\binom pj}{p}X_1^jY_1^{p-j}.
\]
Thus the second coordinate of the sum depends also on the first
coordinates. More generally,
\[
 S_i=X_i+Y_i+C_i(X_1,\ldots,X_{i-1},Y_1,\ldots,Y_{i-1}),
\]
where $C_i$ is a polynomial with integer coefficients.

The Frobenius endomorphism $F$ of $W_n(A)$ is given by
\[
 F(y_1,\ldots,y_n)=(y_1^p,\ldots,y_n^p).
\]
Set $\wp=F-\operatorname{id}$, where subtraction is with respect
to the addition law defined above. Let $E^{\rm sep}$ be a
separable closure of $E$ and let $f=(f_1,\ldots,f_n)\in W_n(E)$.
The Artin--Schreier--Witt equation $\wp(y)=f$, with
$y\in W_n(E^{\rm sep})$, can be written as
\begin{equation}\label{eq:asw}
 F(y)=y+f.
\end{equation}
Comparing coordinates, we obtain
\[
 \begin{aligned}
 y_1^p-y_1&=f_1,\\
 y_i^p-y_i&=f_i+
 C_i(y_1,\ldots,y_{i-1},f_1,\ldots,f_{i-1}),
 \end{aligned}
\]
where $2\leq i\leq n$. Thus, once $y_1,\ldots,y_{i-1}$ have been determined, the
$i$th equation is an Artin--Schreier equation over
$E(y_1,\ldots,y_{i-1})$.

Since the derivative of $X^p-X$ is $-1$, we may solve these
equations successively in $E^{\rm sep}$. Fix such a solution $y$.
For $g\in G_E=\Gal(E^{\rm sep}/E)$, set
$g(y)=(g(y_1),\ldots,g(y_n))$. As $g$ commutes with $\wp$,
\[
 \wp(g(y)-y)=g(\wp(y))-\wp(y)=g(f)-f=0.
\]
Now $\wp(b)=0$ if and only if $b_i^p=b_i$ for every $i$. Thus
$\ker\wp=W_n(\Fp)$. We identify its additive group with
$\Z/p^n\Z$ by sending $(1,0,\ldots,0)$ to $1$
\cite[Chapter~II, \S6]{Serre}. The \emph{Witt character}
associated to $f$ is the map $\chi_f\colon G_E\longrightarrow\Z/p^n\Z$
given by
\[
 \chi_f(g)=g(y)-y.
\]
Any two solutions differ by an element of $W_n(\Fp)$, which is
fixed by $G_E$. Hence $\chi_f$ is independent of the choice of
$y$. For the same reason,
\[
 \chi_f(gh)=g(h(y)-y)+g(y)-y=\chi_f(h)+\chi_f(g).
\]
The kernel is $\Gal(E^{\rm sep}/E(y_1,\ldots,y_n))$. It is open
in $G_E$, so $\chi_f$ is continuous.

Replacing $f$ by $f+\wp(b)$, with $b\in W_n(E)$, replaces $y$
by $y+b$ and leaves $\chi_f$ unchanged. By Artin--Schreier--Witt
theory \cite[\S2.B]{Pop}, we have an isomorphism
\begin{equation}\label{eq-witt}
 \begin{aligned}
 W_n(E)/\wp W_n(E)&\xrightarrow{\ \sim\ }
 \operatorname{Hom}_{\rm cont}(G_E,\Z/p^n\Z)\\
 {[f]}&\longmapsto\chi_f.
 \end{aligned}
\end{equation}

Identify $P=\Gal(L/E)$ with $\Z/p^n\Z$ by sending $\sigma$ to
$1$. By \eqref{eq-witt}, the restriction map $G_E\to P$ is
$\chi_f$ for some $f\in W_n(E)$. Comparing kernels gives
\[
 L=E(y_1,\ldots,y_n)
 \quad\text{and}\quad \sigma(y)=y+(1,0,\ldots,0).
\]
Keeping only the first $i$ coordinates commutes with $F$ and
with addition. On $W_n(\Fp)$ this is the reduction map
$\Z/p^n\Z\to\Z/p^i\Z$. It follows that
\[
 k((z_i))=L^{H_i}=E(y_1,\ldots,y_i)
 \quad\text{and}\quad
 \wp(y_1,\ldots,y_i)=(f_1,\ldots,f_i).
\]

We now use the freedom to replace $f$ by $f+\wp(b)$ to simplify
the equations.

\begin{definition}
A polynomial $h\in k[x^{-1}]$ is said to be \emph{standard} if
it is of the form
\[
 h(x)=\sum_{\substack{q>0\\p\nmid q}}c_qx^{-q},
\]
where $c_q\in k$ and all but finitely many $c_q$ are zero. In particular, the
zero polynomial is standard. A Witt vector
$f=(f_1,\ldots,f_n)\in W_n(E)$ is said to be \emph{standard}
if each $f_i$ is standard.
\end{definition}

\begin{lemma}\label{lem:standard}
Every class in \eqref{eq-witt} has a unique representative with
standard coordinates. If the character has order $p^n$ and
$d_i=\deg_{x^{-1}}f_i$, with $\deg 0=-\infty$, then
\begin{equation}\label{eq:jumps}
 u_1=d_1\quad\text{and}\quad
 u_i=\max\{pu_{i-1},d_i\},
\end{equation}
where $2\leq i\leq n$.
\end{lemma}

\begin{proof}
First suppose that $n=1$. If $a\in k[[x]]$, the equation
$b^p-b=a$ has a solution modulo $x$ since $k$ is algebraically
closed. Its derivative is $-1$, so Hensel's lemma gives a solution
in $k[[x]]$. This removes the entire power series part of $f_1$.
For the negative powers of $x$ we use the identity
\[
 cx^{-pq}-c^{1/p}x^{-q}=(c^{1/p}x^{-q})^p-c^{1/p}x^{-q}
\]
for $q>0$. Repeating this operation leaves only powers $x^{-q}$ with
$p\nmid q$. If $b$ has a pole of order $j>0$, then $b^p-b$
has a pole of order $pj$. Hence no nonzero standard polynomial
is of the form $b^p-b$. This proves uniqueness.

For $n>1$, suppose the first $i-1$ coordinates have been made
standard. Adding $\wp(0,\ldots,0,b,0,\ldots,0)$, with $b$ in
position $i$, adds $b^p-b$ to the $i$th coordinate and leaves
all preceding coordinates unchanged. We may therefore proceed
in order from $i=1$ to $i=n$.

For uniqueness, suppose $f-g=\wp(b)$ for two standard vectors
which agree through position $i-1$. Then
$(b_1,\ldots,b_{i-1})\in W_{i-1}(\Fp)$. Subtracting from $b$ an
element of $W_n(\Fp)$ with these first $i-1$ coordinates, we may
assume that they are all zero. We now have $f_i-g_i=b_i^p-b_i$,
so $f_i=g_i$ by the case $n=1$. Finally, \eqref{eq:jumps}
follows from \cite[\S2.B, Fact~2.3(2)(b)]{Pop}.
\end{proof}

We shall use the following consequence of the addition law.
If $f_i=g_i$ for $i<n$, then
\[
 f-g=(0,\ldots,0,f_n-g_n).
\]
Indeed, adding a vector whose first $n-1$ coordinates vanish
amounts to ordinary addition in the last coordinate. In terms of
the map $V\colon W_j(E)\longrightarrow W_{j+1}(E)$ given by
\[
 V(b_1,\ldots,b_j)=(0,b_1,\ldots,b_j),
\]
the vector $(0,\ldots,0,d)$ is $V^{n-1}(d)$. This map $V$ is
called the \emph{Verschiebung} \cite[Chapter~II, \S6]{Serre}.
Since $V^{n-1}(1)$ corresponds to $p^{n-1}$ in $\Z/p^n\Z$,
adding the character of $Z^p-Z=d$ to $\chi_g$ replaces $g_n$
by $g_n+d$ and leaves the quotient of degree $p^{n-1}$ unchanged.

\subsection{The prescribed quotient and Kummer equations}
\label{ss-prescribed-lower}\label{sec:Kummer}

Suppose that $n\geq2$. In characteristic $p$ we obtained the
quotient of degree $p^{n-1}$ by omitting the last Witt coordinate.
We now explain how to write down an equation in characteristic
zero in which the lift of this quotient is fixed. We shall also
determine the condition on this equation for the action of $C_m$
to extend to the cover of degree $p^n$.

Until Subsection~\ref{sec:cyclic-tame}, we assume that $m\mid p-1$,
that $C_m$ acts faithfully on $P$ and that
$u_1\equiv-1\pmod m$, as in \eqref{eq:intro-jump}. We allow
$m=1$. Let $\tau$ generate $C_m$. We first choose a parameter
$x$ of $E$ for which the action of $\tau$ is particularly simple.
Let $x_0$ be any uniformizer of $E$ and write
\[
 \tau(x_0)=\zeta x_0+O(x_0^2).
\]
Since $\tau^m=1$, we have $\zeta^m=1$. Set
\begin{equation}\label{eq:average}
 x=\frac{1}{m}\sum_{j=0}^{m-1}\zeta^{-j}\tau^j(x_0).
\end{equation}
Each summand is congruent to $x_0$ modulo $x_0^2$. Shifting the
index of summation gives
\[
 x\equiv x_0\pmod{x_0^2}
 \quad\text{and}\quad \tau(x)=\zeta x.
\]
The only elements of $G$ acting trivially on $E$ are those of
$P$. Thus $\zeta$ has order $m$ and $L^G=k((x^m))$. Since
$m\mid p-1$, we have $\zeta\in\Fp^\times$. Let $\xi\in\Z_p^\times$
be the unique $m$th root of unity reducing to $\zeta$.

Choose the standard representative $f$ of the character of $L/E$
in the parameter $x$, with $\sigma(y)=y+1$. Here $1$ denotes the
Witt vector $(1,0,\ldots,0)$. Write
\begin{equation}\label{eq:conjugation}
 \tau\sigma\tau^{-1}=\sigma^\ell,
\end{equation}
where $\ell\in(\Z/p^n\Z)^\times$. Since $\sigma\tau=\tau\sigma^{\ell^{-1}}$, we have
\[
 \wp(\tau y)=f(\zeta x)
 \quad\text{and}\quad
 \sigma(\tau y)=\tau y+\ell^{-1}.
\]
Consequently, $f(\zeta x)$ represents $\ell^{-1}\chi_f$.
In the first coordinate both $f_1(\zeta x)$ and
$(\ell^{-1}\bmod p)f_1(x)$ are standard. Comparing the coefficients
of $x^{-u_1}$ gives
\[
 \ell^{-1}\bmod p=\zeta^{-u_1}=\zeta.
\]
The last equality follows from $u_1\equiv-1\pmod m$. Since
$\ell^m=1$ in $(\Z/p^n\Z)^\times$, it follows that
$\ell^{-1}\equiv\xi\pmod{p^n}$.

Under $W_n(\Fp)\simeq\Z/p^n\Z$, the element $\xi\bmod p^n$
corresponds to $(\zeta,0,\ldots,0)$. Multiplication by this
vector multiplies the $i$th coordinate by
$\zeta^{p^{i-1}}=\zeta$ \cite[Chapter~II, \S6]{Serre}.
Thus $f(\zeta x)$ and $\xi f(x)$ are standard representatives
of the same class. By Lemma~\ref{lem:standard},
\begin{equation}\label{eq:eigen}
 f_i(\zeta x)=\zeta f_i(x)
 \quad\text{and hence}\quad
 f_i(x)=\sum_{\substack{q>0,\ q\equiv-1\bmod m\\p\nmid q}}
                c_{iq}x^{-q}.
\end{equation}
Indeed, a term $c_{iq}x^{-q}$ with $c_{iq}\ne0$ must satisfy
$\zeta^{-q}=\zeta$. We call a positive integer $q$ \emph{allowed}
if $q\equiv-1\pmod m$, and \emph{primitive} if in addition
$p\nmid q$. In the dihedral case $m=2$, the allowed integers
are precisely the positive odd integers.

We may arrange that $\tau(y)=\xi y$. For $m=1$ this is automatic.
For $m>1$, \eqref{eq:eigen} gives
$\wp(\tau(y)-\xi y)=0$. Thus $c=\tau(y)-\xi y$ belongs to
$W_n(\Fp)$. Since $1-\xi$ is a unit in $\Z_p$, replacing $y$
by $y-c/(1-\xi)$ has the desired effect and leaves $\wp(y)$
unchanged.

We now return to the prescribed lift on $R[[Z_{n-1}]]$. Starting
with any parameter of its $P/H_{n-1}$-invariant ring reducing to
$x$, apply \eqref{eq:average} with $\xi$ in place of $\zeta$.
The resulting parameter $T$ satisfies
\[
 \overline T=x
 \quad\text{and}\quad \tau(T)=\xi T.
\]
To write an equation with coefficients rational in $T$, we first
extend the prescribed lift from the formal disk to the projective
line. We explain how the two parts of this cover are obtained.

Over $k(x)$, the first $n-1$ Witt equations define a cyclic cover
whose completion at $x=0$ is the prescribed quotient in
characteristic $p$. Away from $0$, all the $f_i$ are regular,
including at infinity. Each equation is monic in the new variable
and has derivative $-1$ in that variable. Thus the cover is
finite \'etale there. In particular, it is unramified.

For $R_j=R/\pi^jR$ we use the two maps
\[
 R_j[T^{-1}]\longrightarrow R_j((T))
 \longleftarrow R_j[[T]],
\]
where $R_j((T))=R_j[[T]][1/T]$. On the left we take the unique lift of the finite \'etale cover
of $k[x^{-1}]$. On the right we take the given lift modulo
$\pi^j$. Over $R_j((T))$ both covers are finite \'etale, and
their reductions are identified over $k((x))$. Since $\pi^j=0$
in $R_j$, reduction modulo $\pi$ gives an equivalence on finite
\'etale covers \cite[Tag~0BQB]{Stacks}. In particular, the
identification over $k((x))$ lifts uniquely to $R_j((T))$.
By uniqueness it respects the group actions and is compatible
as $j$ varies. Patching these covers as in
\cite[proof of Theorem~3.1]{ObusSurvey} gives a cover of
$\PP^1_R$ with the prescribed completion. All branch points of
the cyclic cover in characteristic zero reduce to $x=0$.

Let $K_0=\Frac(R)$ and normalize its valuation by $v(p)=1$.
After a finite extension, assume that $K_0$ contains primitive
$p^i$th roots of unity $\zeta_{p^i}$, chosen so that
$\zeta_{p^i}^p=\zeta_{p^{i-1}}$ for $2\leq i\leq n$.
By Kummer theory \cite[Tag~09DX]{Stacks}, the prescribed cyclic
cover over $K_0(T)$ has an equation
\begin{equation}\label{eq:prescribed-kummer}
 W^{p^{n-1}}=A(T),
\end{equation}
where $A(T)\in K_0(T)^\times$. We choose $W$ so that $\sigma(W)=\zeta_{p^{n-1}}W$, writing
$\sigma$ also for its image in $P/H_{n-1}$. Replacing $W$ by
$D(T)W$ multiplies $A$ by $D(T)^{p^{n-1}}$.

For $B\in K_0(T)^\times$, let $\kappa_i(B)$ denote the character
of $Y^{p^i}=B$. Explicitly, if $g$ belongs to the absolute Galois
group of $K_0(T)$ and $g(Y)=\zeta_{p^i}^jY$, then
\[
 \kappa_i(B)(g)=\frac{j}{p^i}\bmod\Z.
\]
Taking products and $p$th powers of solutions gives
\[
 \kappa_i(BD)=\kappa_i(B)+\kappa_i(D)
 \quad\text{and}\quad p\kappa_i(B)=\kappa_{i-1}(B),
\]
where $\kappa_0=0$. A character of a cyclic cover is
\emph{faithful} if its order is the degree of the cover.

We can read off the branch points from $B$. At a geometric point
$b$ of the $T$-line, let $s$ be a local parameter and write
$B=s^h U$, where $h=\ord_b B$ and $U$ is a unit. Over
$\overline K_0[[s]]$ the unit $U$ has a $p^i$th root by Hensel's
lemma. We are left with $Y^{p^i}=s^h$. The denominator of $h/p^i$
in lowest terms is the ramification index
\[
 e_b=\frac{p^i}{\gcd(p^i,h)}.
\]
In particular, $b$ is a branch point if and only if $p^i\nmid h$.
We call the branch points of \eqref{eq:prescribed-kummer} the
\emph{old branch points}.

Set $\chi_-=\kappa_{n-1}(A)$ and let $\tau^*$ denote substitution
of $\xi T$ for $T$ in a Kummer equation. We claim that
$\tau^*\chi_-=\xi\chi_-$. Indeed, if $h$ is an integer congruent
to $\xi$ modulo $p^{n-1}$, then \eqref{eq:conjugation} gives
\[
 \sigma(\tau W)=\tau(\sigma^{\ell^{-1}}W)
               =\zeta_{p^{n-1}}^h\tau W.
\]
Thus $\tau W/W^h$ is fixed by $\sigma$ and belongs to $K_0(T)$.
Raising to the power $p^{n-1}$ gives
\[
 \frac{A(\xi T)}{A(T)^h}
 =\left(\frac{\tau W}{W^h}\right)^{p^{n-1}},
\]
as claimed. This is the Kummer analogue of \eqref{eq:eigen}
\cite[\S6.2.2]{Obus}.

\begin{lemma}
Suppose that $m>1$. Then $T=0$ is not a branch point of the
prescribed cyclic cover.
\end{lemma}

\begin{proof}
Taking orders at $T=0$ in the preceding identity gives
\[
 (1-h)\ord_0 A\equiv0\pmod{p^{n-1}}.
\]
Since $h\bmod p=\zeta\ne1$, it follows that
$p^{n-1}\mid\ord_0 A$.
\end{proof}

We first construct a character $\chi_0$ of order $p^n$ such that
$p\chi_0=\chi_-$ and $\chi_0$ has precisely the old branch points.
After extending $K_0$, assume that these points are rational.
For each old point $b$ we have to lift the exponent $\ord_b A$
from $\Z/p^{n-1}\Z$ to $\Z/p^n\Z$.

Suppose $m>1$. The old points are nonzero and occur in sets
$\{b,\xi b,\ldots,\xi^{m-1}b\}$. Comparing orders at $T=b$ in
the formula for $A(\xi T)/A(T)^h$ gives
\[
 \ord_{\xi b}A\equiv\xi\ord_b A\pmod{p^{n-1}}.
\]
Choose an integer $h_b$ lifting $\ord_b A$ for one point in
each set and choose the other exponents so that
\[
 h_{\xi^i b}\equiv\xi^i h_b\pmod{p^n}
\]
for $0\leq i<m$. Since $1+\xi+\cdots+\xi^{m-1}=0$, their sum is divisible by
$p^n$. Subtracting this sum from one exponent makes the sum
zero without changing any of the congruences.

If $m=1$, we may translate $T$ by an element of $\fr_R$ to
make one old point the origin. Lift all but one of the exponents
arbitrarily and take the last to be the negative of their sum.
This gives the required residue class since infinity is
unramified in \eqref{eq:prescribed-kummer}.

In either case, $\prod_b(T-b)^{h_b}$ differs from $A$ by a
$p^{n-1}$th power and a constant. Indeed, the orders of the ratio
at all points are divisible by $p^{n-1}$. After adjoining a root
of the constant and changing $W$ accordingly, we may take this
product to be $A$ itself. Then $\chi_0=\kappa_n(A)$ satisfies
\begin{equation}\label{eq:chi0-eigen}
 p\chi_0=\chi_-
 \quad\text{and}\quad \tau^*\chi_0=\xi\chi_0.
\end{equation}
For the second equality, the orders of $A(\xi T)/A(T)^h$ are
divisible by $p^n$ if $h\equiv\xi\pmod{p^n}$, and its value at
infinity is $1$.

If $p\chi=\chi_-$, then $p(\chi-\chi_0)=0$. By Kummer theory
there exists $G(T)\in K_0(T)^\times$ such that
$\chi=\chi_0+\kappa_1(G)$. We call this operation a \emph{twist}.
The reason for introducing $G(T)$ is the identity
\[
 Y^{p^n}=A(T)G(T)^{p^{n-1}}
 \quad\Longrightarrow\quad
 \left(\frac{Y^p}{G(T)}\right)^{p^{n-1}}=A(T).
\]
Thus $W=Y^p/G(T)$ gives the prescribed quotient for every $G(T)$.

Set $a=u_{n-1}$ and $M=u_n$. At an old point $b$, adding
$p^{n-1}\ord_b G$ to $\ord_b A$ does not change its $p$-adic
order. An old point of index $p^i$ therefore has index $p^{i+1}$
in the new cover. Away from the old points, $b$ is a new branch
point precisely when $p\nmid\ord_b G$, and its index is then $p$.
By \cite[Proposition~6.18]{Obus}, good reduction with last jump
$M$ requires $M+1$ branch points in all. Since $a+1$ of them are
old, we need exactly $M-a$ new points.

Finally, suppose that $m>1$. By \eqref{eq:chi0-eigen}, the
condition $\tau^*\chi=\xi\chi$ amounts to
$\tau^*\kappa_1(G)=\zeta\kappa_1(G)$. Set $B=AG^{p^{n-1}}$ and
choose an integer $h\equiv\xi\pmod{p^n}$. The condition means that there exists
$J(T)\in K_0(T)^\times$ such that
\[
 B(\xi T)=J(T)^{p^n}B(T)^h.
\]
Hence $\tau$ extends by sending $T$ to $\xi T$ and $Y$ to
$J(T)Y^h$. Its restriction to the prescribed quotient differs
from the given action of $\tau$ by a power of $\sigma$. Composing
with the inverse power, we may assume that the two actions agree.
For $\sigma(Y)=\zeta_{p^n}Y$ we have
$\sigma\tau=\tau\sigma^h$, as required by \eqref{eq:conjugation}.
Since $\tau^m$ fixes $T$, it is a power $\sigma^j$ of $\sigma$.
It commutes with $\tau$, so $(\ell-1)j\equiv0\pmod{p^n}$.
As $\ell-1$ is a unit modulo $p$, we have $\tau^m=1$.
Two such extensions agreeing on the quotient differ by an element
of $H_{n-1}$, the subgroup of order $p$.

\subsection{The Cartier operator and the depth on a disk}\label{sec:diff}

The old branch points all reduce to $x=0$. Thus reduction of the
coordinate $T$ alone does not distinguish them. For instance,
if $v(\lambda)>0$, the points $T=\lambda$ and $T=\lambda^2$
both reduce to $0$. In the coordinate $U=T/\lambda$ they reduce
to $1$ and $0$, respectively. More generally, if $b\ne b'$ and
$v(\lambda)=v(b-b')$, the values of $(T-b)/\lambda$ at $b$ and
$b'$ have distinct reductions. We shall use such changes of
variable to study the ramification of the cover on disks of
different sizes. We follow \cite[\S5]{OW}.

Recall that $v(p)=1$. For $r\geq0$, set
\[
 D(r)=\{b\in\overline K_0\mid v(b)>r\}
 \quad\text{and}\quad
 D[r]=\{b\in\overline K_0\mid v(b)\geq r\}.
\]
Thus the larger $r$ is, the smaller the disk. For $s\in\Q$ choose
$\vp_s\in\overline K_0^\times$ (cf.~\cite[\S2.4, Remark~2.5]{Wewers}) with
\[
 v(\vp_s)=s,\quad \vp_s\vp_{s'}=\vp_{s+s'}
 \quad\text{and}\quad \vp_{1/(p-1)}=\zeta_p-1.
\]
Only finitely many of these elements are needed at a time.
We extend $K_0$ to contain them. We shall use the notation
\[
 \alpha=\frac{p}{p-1},\quad r(a)=\frac{1}{(p-1)a}
 \quad\text{and}\quad r_c=r(u_{n-1}).
\]

Fix a rational number $r\geq0$. The substitution $T=\vp_r U$
identifies $D[r]$ with $v(U)\geq0$. Write $t$ for the reduction
of $U$. The \emph{Gauss valuation} $v_r$ of a polynomial is
the smallest valuation of a coefficient after this substitution.
Explicitly,
\[
 v_r\left(\sum_i a_iT^i\right)=\min_i\{v(a_i)+ir\}
 \quad\text{and}\quad v_r(P/Q)=v_r(P)-v_r(Q).
\]
Its residue field is $k(t)$. To reduce $F\in K_0(T)$ with
$v_r(F)\geq0$, write
\[
 F(\vp_r U)=\frac{P(U)}{Q(U)},
\]
where $P,Q\in R[U]$ and $\overline Q\ne0$. This is possible by dividing both polynomials by a coefficient of
the denominator of smallest valuation. We write
$\overline F=\overline P(t)/\overline Q(t)$ when $r$ is understood.
For example, if $v(b)=r$, then
\[
 \overline{1-b/T}=1-\frac{\overline{b/\vp_r}}{t}.
\]
For $z\in k$, the points of $D[r]$ reducing to $z$ form the set
\[
 U(r,z)=\{b\in D[r]\mid\overline{b/\vp_r}=z\}
       =\{b\mid v(b-\vp_r\widetilde z)>r\},
\]
where $\widetilde z$ is any lift of $z$. We call this set the
\emph{direction} $z$. In particular, $U(r,0)=D(r)$. The direction
$\infty$ is the complement of $D[r]$ in the projective line.
For a disk centred at $b$ we replace $T$ by $T-b$.

We next recall the Cartier operator on rational differentials
over $k(t)$, as in \cite[\S3]{Wewers}. A rational differential
has the form $\omega=H(t)\,dt$, with $H\in k(t)$. For $z\in k$,
its order at $z$ is the least exponent of $t-z$ in the Laurent
expansion of $H$, and its residue is the coefficient of
$(t-z)^{-1}$. At infinity we use $u=1/t$. Since $dt=-u^{-2}du$, for $z\in k$ we have
\[
 \ord_z\omega=\ord_z H
 \quad\text{and}\quad \ord_\infty\omega=\ord_\infty H-2.
\]

Since $k$ is perfect, $k(t)^p=k(t^p)$. The elements
$1,t,\ldots,t^{p-1}$ are linearly independent over $k(t^p)$.
Indeed, after clearing denominators in a relation among them,
the powers occurring in the $i$th summand all have exponent
congruent to $i$ modulo $p$. They therefore cannot cancel powers
from another summand. Since $t$ satisfies $X^p-t^p=0$ over
$k(t^p)$, these elements form a basis. Thus we may write uniquely
\[
 H(t)=\sum_{i=0}^{p-1}H_i(t)^p t^i,
\]
where $H_i(t)\in k(t)$. The \emph{Cartier operator} is defined by
\[
 \C(H(t)\,dt)=H_{p-1}(t)\,dt.
\]
It is additive and satisfies $\C(A^p\omega)=A\C(\omega)$.
In particular, for any integer $i$,
\begin{equation}\label{eq:cartier-monomial}
 \C(t^i\,dt)=
 \begin{cases}
  t^{(i+1)/p-1}\,dt&\text{if }p\mid i+1,\\
  0&\text{otherwise}.
 \end{cases}
\end{equation}

A differential is \emph{exact} if it is of the form $dF=F'(t)\,dt$
for some $F\in k(t)$. Differentiating the above decomposition of
$F$ gives $\C(dF)=0$. Conversely, if $\C(H\,dt)=0$, then
$H_{p-1}=0$ and
\[
 H\,dt=d\left(\sum_{i=0}^{p-2}\frac{H_i(t)^p t^{i+1}}{i+1}\right).
\]

Formula~\eqref{eq:cartier-monomial} also holds with $t$ replaced
by $t-z$ or $1/t$. Indeed, for either parameter $u$, it suffices
to check $\C(u^i\,du)$ for $0\leq i<p$. The terms with $i<p-1$
are exact, and direct substitution gives
$\C(u^{p-1}\,du)=du$. Thus at a pole of order $h>1$, the new
pole order is at most $1+\lfloor(h-1)/p\rfloor<h$. A residue
$c$ is replaced by $c^{1/p}$. Consequently,
\[
 \C(\omega)=\omega
 \quad\Longleftrightarrow\quad
 \text{all poles of $\omega$ are simple and all residues lie in $\Fp$}.
\]
For the converse, subtract the sum of the terms
$c_z\,dt/(t-z)$ at the finite poles, where $c_z$ is the residue
at $z$. The difference is a polynomial times $dt$ with at most
a simple pole at infinity, and is therefore zero. Each term is
fixed by $\C$. In particular, factoring $F\in k(t)^\times$ into
linear factors gives $\C(dF/F)=dF/F$.

We now explain which differential occurs in the lifting problem.
Let $\chi$ be a cyclic character of $p$-power order over $K_0(T)$.
After a finite extension of the constants we may assume that the
ramification index at $v_r$ is one, by \cite[\S\S2.2--2.3]{Wewers} and \cite[\S5.3.1]{OW}.
Write $K_r$ for the completion of $K_0(T)$ with respect to $v_r$
and $\chi_r$ for the restriction of $\chi$ to the absolute Galois
group of $K_r$. Following \cite[\S5.3.1]{OW}, we set
\[
 \delta_\chi(r)=\op{sw}(\chi_r),
\]
where $\op{sw}$ denotes the Swan conductor with $v(p)=1$. We call
$\delta_\chi(r)$ the \emph{depth} of $\chi$ at $r$. Having
ramification index one still allows an inseparable extension of
residue fields. The depth is zero precisely when $\chi_r$ is
unramified. In that case $\chi_r$ gives a character of $k(t)$,
called the reduction of $\chi$ at $r$.

For clarity, we give the formula for the depth in the case used
below. Let $N$ be the fixed field of $\ker\chi_r$. Suppose that its
residue field $\kappa_N$ is purely inseparable over $k(t)$ of
full degree. Explicitly, for some $j\geq1$ we have
\[
 [\kappa_N:k(t)]=[N:K_r]=p^j
 \quad\text{and}\quad c^{p^j}\in k(t)
\]
for every $c\in\kappa_N$. Write $\cO_N=\{b\in N\mid v(b)\geq0\}$, where $v$ extends $v_r$,
and let $I=\Gal(N/K_r)$. For $s\geq0$ set
\[
 I_s=\{g\in I\mid v(g(b)-b)\geq s\text{ for all }b\in\cO_N\}
 \quad\text{and}\quad s_0=\max\{s\mid I_s\ne1\}.
\]
Since the character is faithful on $I$, its last upper jump in
the normalization of \cite[\S3.1 and Definition~3.3]{Wewers} is
\[
 \delta_\chi(r)=\int_0^{s_0}|I_s|\,ds.
\]
Here $v(p)=1$ throughout, whereas the valuation used in defining
$P_j$ in Subsection~\ref{sec-local} satisfied $\ord_z(z)=1$.

When $\delta=\delta_\chi(r)>0$, the refined Swan conductor also
gives a nonzero rational differential $\omega_\chi(r)$ over
$k(t)$. We use the convention of
\cite[Definitions~3.7 and~3.9]{Wewers},
\[
 \op{rsw}(\chi_r)=\vp_{-\delta}\otimes\omega_\chi(r).
\]
The following formulas explain how to compute $\delta_\chi(r)$
and $\omega_\chi(r)$ for the twists used in the proof. They follow
from \cite[Proposition~5.17]{OW} and
\cite[Proposition~5.3]{Wewers}. All reductions in these formulas
are taken after the substitution $T=\vp_r U$.

Let $\chi=\kappa_1(A)$, so that $Y^p=A$. We may divide $A$ by a
$p$th power without changing $\chi$. If $v_r(A)=0$ and
$\overline A\notin k(t)^p$, then
\[
 \delta_\chi(r)=\alpha
 \quad\text{and}\quad
 \omega_\chi(r)=\frac{d\overline A}{\overline A}.
\]
Suppose instead that $A=1+\vp_b F$, where $v_r(F)\geq0$ and
$0<b<\alpha$. Then
\[
 \delta_\chi(r)\leq\alpha-b
 \quad\text{and}\quad
 \delta_\chi(r)=\alpha-b\ \Longleftrightarrow\ d\overline F\ne0.
\]
In the case of equality, $\omega_\chi(r)=d\overline F$. When we
specify a depth $d>0$ in advance and the actual depth is less
than $d$, we take the contribution to the differential at depth
$d$ to be zero.

For $b=\alpha$ we obtain an Artin--Schreier equation in the
residue field. Indeed, set $\lambda=\zeta_p-1$, so that
$\vp_\alpha=\lambda^p$. Substituting $Y=1+\lambda Z$ gives
\[
 Z^p+\frac{p}{\lambda^{p-1}}Z+
 \sum_{i=2}^{p-1}\binom pi\lambda^{i-p}Z^i=F.
\]
The coefficients in the sum have valuation $(i-1)/(p-1)>0$.
Since $(1+\lambda)^p=1$, substituting $Z=1$ in the left hand
side gives zero. Thus $p/\lambda^{p-1}$ reduces to $-1$ and the
reduced equation is $Z^p-Z=\overline F$.

To see how a twist changes a cover, let
$\chi=\chi_1+\chi_2$ and set $\delta_i=\delta_{\chi_i}(r)$.
If $\delta_1>\delta_2$, then
\[
 \delta_\chi(r)=\delta_1
 \quad\text{and}\quad \omega_\chi(r)=\omega_{\chi_1}(r).
\]
If $\delta_1=\delta_2=d>0$, then $\delta_\chi(r)\leq d$ and
\[
 \delta_\chi(r)<d
 \quad\Longleftrightarrow\quad
 \omega_{\chi_1}(r)+\omega_{\chi_2}(r)=0.
\]
If the sum of the differentials is nonzero, it equals
$\omega_\chi(r)$. If both depths are zero, the reduction of
$\chi$ is the sum of the reduced characters
\cite[Proposition~5.9]{OW}, \cite[Proposition~6.20]{Obus}.

We finally recall how the differential determines the change in
depth as $r$ varies. The function $\delta_\chi$ is continuous
and piecewise linear. At a rational $r>0$ with $\delta_\chi(r)>0$,
its left and right slopes are given by
\cite[Proposition~5.10 and Corollary~5.11]{OW}
\begin{equation}\label{eq:slopes}
 \begin{aligned}
 L_r=\delta_\chi'(r^-)&=\ord_\infty\omega_\chi(r)+1,\\
 R_r=\delta_\chi'(r^+)&=-\ord_0\omega_\chi(r)-1.
 \end{aligned}
\end{equation}
Let $\mathcal B(\chi)$ be the set of geometric branch points of
the cover. Suppose that $\mathcal B(\chi)\subset D(0)$. For the
same $r$ and every $z\in k$, \cite[Proposition~6.19]{Obus} gives
\begin{equation}\label{eq:branch-ineq}
 \ord_z\omega_\chi(r)\geq
 -\#\big(\mathcal B(\chi)\cap U(r,z)\big).
\end{equation}
In particular, a finite pole of order $j$ requires at least $j$
branch points with that reduction. If all branch points are
nonzero and have valuation greater than $r$, the differential
is regular at infinity. To see this, choose a rational number
$d>\max_{b\in\mathcal B(\chi)}v(b)$ and set $S=\vp_d/T$.
For each branch point $b$ we have
\[
 0<v(\vp_d/b)<d-r
 \quad\text{and}\quad
 \frac{S}{\vp_{d-r}}=\frac{\vp_r}{T}.
\]
Thus the direction $0$ in the new coordinate corresponds to
$\infty$ in the old one and contains no branch point. Apply
\eqref{eq:branch-ineq} to $S$ at $d-r$.

\subsection{Good reduction and the slope bound}
\label{ss:good}\label{ss-kinks}

We shall vary $G(T)$ in the equation
$Y^{p^n}=A(T)G(T)^{p^{n-1}}$, keeping $A(T)$ fixed. Our first
task is to obtain a cover whose reduction is smooth and has the
required jumps. We explain how to check this using the number of
branch points and the slope of the depth. We then recall a result
of Obus and Wewers which allows us to choose the parameters of
$G(T)$ so that a given slope persists on as large an interval as
possible.

Let $Y\to\PP^1_{K_0}$ be a cyclic cover of degree $p^n$. Let
$\mathcal Y$ be the normalization of $\PP^1_R$ in $K_0(Y)$.
Thus on an affine open with ring of functions $B$ we take the
integral closure of $B$ in $K_0(Y)$. We say that the cover has
\emph{good reduction} to a given separable cover of $\PP^1_k$ if
$\mathcal Y$ is smooth over $R$ and its reduction modulo $\pi$
is the given cover. We assume that all geometric branch points
reduce to $x=0$ and that the given cover is branched only at $0$.

Suppose first that the cover has good reduction. So does each
intermediate cover, by applying \eqref{eq:invariants} to the
completed local rings. Let $\chi_n$ be a faithful character of
the full cover. For $1\leq j\leq n$, set
\[
 \chi_j=p^{n-j}\chi_n,\quad
 \mathcal B_j=\mathcal B(\chi_j),\quad
 \delta_j=\delta_{\chi_j}
 \quad\text{and}\quad \omega_j=\omega_{\chi_j}.
\]
Thus $\mathcal B_j$ is the set of branch points of the quotient
of degree $p^j$. Set $u_0=-1$. By \cite[Corollary~5.13(ii)]{OW} and
\cite[Proposition~6.18]{Obus}, for $1\leq i\leq j$ we have
\[
 \#\{b\in\mathcal B_j\mid e_b=p^{j-i+1}\}=u_i-u_{i-1},
\]
where $e_b$ is the ramification index in this quotient. Summing
over $i$ gives the first of the following equalities. The other
two describe the depth at $r=0$.
\[
 \#\mathcal B_j=u_j+1,\quad \delta_j(0)=0
 \quad\text{and}\quad \delta_j'(0^+)=u_j.
\]

For a rational $r>0$ with $\delta_j(r)>0$, good reduction gives
equality in \eqref{eq:branch-ineq}
\cite[Proposition~6.19]{Obus}. In the coordinate
$t=\overline{T/\vp_r}$ this gives the following equality for every $z\in k$.
\begin{equation}\label{eq:ord-omega}
 \ord_z\omega_j(r)
 =-\#\{b\in\mathcal B_j\mid v(b)\geq r,\,
                          \overline{b/\vp_r}=z\}.
\end{equation}
Taking $z=0$ and using \eqref{eq:slopes} gives
\[
 \delta_j'(r^+)=\#\{b\in\mathcal B_j\mid v(b)>r\}-1.
\]
Let $d_j=\min_{b\in\mathcal B_j}v(b)$. For $0<r<d_j$, all
$u_j+1$ branch points reduce to $t=0$. The slope starts at
$u_j>0$ and remains $u_j$ as long as $r<d_j$. Moreover,
$\omega_j(r)$ has order $-u_j-1$ at $0$ and order zero at every
other finite point. Thus for $0\leq r\leq d_j$ we have
\[
 \delta_j(r)=u_jr,
\]
and for $0<r<d_j$ we have
\[
 \omega_j(r)=c_r\,\frac{dt}{t^{u_j+1}},
\]
where $c_r\in k^\times$. Indeed, the rational function
$t^{u_j+1}\omega_j(r)/dt$ has neither a zero nor a pole at any
finite point and is therefore constant.

We explain when the residue extension at $v_r$ is purely
inseparable of full degree. Extend the constants as in
\cite[\S\S2.2--2.3]{Wewers} and \cite[\S5.3.1]{OW} so that the ramification index is
one. Suppose $\delta_1(r)>0$. Choose an extension of $v_r$ to the
cover of degree $p^j$. Its stabilizer, called the decomposition
group, maps onto $C_p$ since the degree-$p$ quotient is ramified
at $v_r$. No proper subgroup of $C_{p^j}$ maps onto its quotient
of order $p$. Thus $v_r$ has a unique extension, and the residue
degree is $p^j$. If the residue extension had a nontrivial
separable part, the corresponding unramified subextension would
contain the unique subextension of degree $p$, contrary to
$\delta_1(r)>0$. We have used here the correspondence between
unramified extensions of a complete discretely valued field and
separable extensions of its residue field
\cite[Tag~04GK]{Stacks}.

Now let $\chi_-=p\chi$ and fix $r$ at which both residue
extensions are purely inseparable of full degree. Write
\[
 \delta_-=\delta_{\chi_-}(r),\quad
 \delta=\delta_\chi(r),\quad
 \omega_-=\omega_{\chi_-}(r)
 \quad\text{and}\quad \omega=\omega_\chi(r).
\]
If $0<\delta_-\leq1/(p-1)$, then
\cite[Theorem~4.3(iii)]{Wewers} gives
\begin{equation}\label{eq:rule-cartier}
 p\delta_-\leq\delta\leq\alpha
 \quad\text{and}\quad
 \C(\omega)=
 \begin{cases}
  \omega_-&\text{if }\delta=p\delta_-<\alpha,\\
  0&\text{if }p\delta_-<\delta<\alpha,\\
  \omega&\text{if }p\delta_-<\delta=\alpha,\\
  \omega+\omega_-&\text{if }p\delta_-=\delta=\alpha.
 \end{cases}
\end{equation}
In particular, suppose all old branch points lie in $D[r_c]$.
Since the prescribed quotient has good reduction and last jump
$a=u_{n-1}$, we obtain
\[
 \delta_{\chi_-}(r_c)=ar_c=\frac{1}{p-1}
 \quad\text{and hence}\quad
 \delta_\chi(r_c)=\frac{p}{p-1}=\alpha.
\]
We call the prescribed lift \emph{concentrated} if all old
points lie in the open disk $D(r_c)$. In this case the last
line of \eqref{eq:rule-cartier} becomes
\[
 \C(\omega)-\omega=\omega_-=
 c\,\frac{dt}{t^{a+1}}
\]
for some $c\in k^\times$. This is the Cartier equation we shall have to solve. For $m>1$
the condition is independent of the choice of $T$ satisfying
$\tau(T)=\xi T$. Indeed, if $T'$ is another such parameter, its
constant term is fixed by $\tau$ and is also multiplied by $\xi$.
It is therefore zero. Thus $T'=TU(T)$ with $U(0)\in R^\times$,
and $v(bU(b))=v(b)$ for every $b\in D(0)$.

\begin{remark}\label{rem:branch}
Suppose $p\chi$ has good reduction with last jump $a$,
$\mathcal B(\chi)\subset D(0)$ and $\delta_\chi(0)=0$.
The reduced character has order $p^n$ since its $p$-multiple
has order $p^{n-1}$. If its last jump at $0$ is $M$, then
\[
 \#\mathcal B(\chi)\leq M+1
 \quad\Longrightarrow\quad \chi\text{ has good reduction}.
\]
Indeed, the right slope at $0$ is $M$ by the proof of
\cite[Proposition~6.18]{Obus}. By \cite[Corollary~5.13(i)]{OW},
$\#\mathcal B(\chi)\geq M+1$, with equality precisely in the
case of good reduction. Thus we may also apply this criterion
when we know the initial slope $M$ but have not yet determined
the last Witt coordinate.
\end{remark}

We shall also need the following elementary restriction on the
poles of an exact differential.

\begin{lemma}\label{lem-small-exact}
Let $1\leq h<p$. An exact differential on $\PP^1_k$ with order
$h-1$ at infinity, no finite zeros and total finite pole order $h+1$
has only one finite pole.
\end{lemma}

\begin{proof}
Write the finite poles as $b_1,\ldots,b_s$ and their orders as
$l_1,\ldots,l_s$. A derivative has zero residue at each pole.
Since the differential is regular at infinity, we may write
\[
 \omega=\sum_{i=1}^s\sum_{\nu=2}^{l_i}
             \frac{c_{i,\nu}\,dt}{(t-b_i)^\nu}.
\]
Each $l_i\leq h+1\leq p$, so the integers $1-\nu$ in the
following expression are nonzero in $k$. Set
\[
 F(t)=\sum_{i=1}^s\sum_{\nu=2}^{l_i}
       \frac{c_{i,\nu}}{1-\nu}(t-b_i)^{1-\nu}.
\]
Then $dF=\omega$, $F(\infty)=0$, and the sum of the pole orders
of $F$ is $\sum_i(l_i-1)=h+1-s$. Write
$F=\sum_{j\geq1}a_j u^j$ in the parameter $u=1/t$. Since
$\ord_\infty dF=h-1$ and $h<p$, we have $a_j=0$ for $j<h$
and $a_h\ne0$. Thus $F$ has a zero of order $h$ at infinity.
The total orders of the zeros and poles of a rational function
are equal. Hence $h\leq h+1-s$, which gives $s=1$.
\end{proof}

It remains to explain how we choose a cover when the coefficients
of $G(T)$ are allowed to vary. A point $b=(b_1,\ldots,b_s)$ of
our parameter space $\mathcal A$ specifies values for these
coefficients or for the parameters which determine them.
Substituting these values gives a single cover, called the
\emph{fibre} at $b$. For example, if $G_b(T)$ denotes the
resulting rational function, the equation of this fibre is
\[
 Y^{p^n}=A(T)G_b(T)^{p^{n-1}}.
\]
The coordinate $T$ and the prescribed quotient are the same for
all $b$.

We recall the terminology needed to state the result for families
of covers \cite[Chapters~2--5]{BoschRigid}. The power series
which we use on the closed polydisk $|X_i|\leq1$ form the ring
\[
 K_0\langle X_1,\ldots,X_s\rangle
 =\left\{\sum_{\nu\in\Z_{\geq0}^s}a_\nu X^\nu
       \ \middle|\ a_\nu\in K_0,\ 
       |a_\nu|\longrightarrow0\text{ as }|\nu|\longrightarrow\infty
   \right\},
\]
where $X^\nu=\prod_i X_i^{\nu_i}$ and $|\nu|=\sum_i\nu_i$.
For an ideal $I$ of this ring, the quotient
$B=K_0\langle X_1,\ldots,X_s\rangle/I$ is called an
\emph{affinoid algebra}. The points of the corresponding
\emph{affinoid space} $\op{Sp}B$ are the common zeros of $I$
in this polydisk over finite extensions of $K_0$, up to
conjugacy. The field $K_0(b)$ generated by the coordinates of
a point $b$ is its residue field. The fibre at $b$ is defined
over $K_0(b)$.

We allow a parameter space obtained by gluing such spaces along
analytic open subsets. This is the meaning of a \emph{rigid
analytic space} here. We use a finite covering by affinoid
subdomains, with a finite affinoid covering of each pairwise
intersection. All coverings are taken in the rigid analytic
topology. These finiteness assumptions are referred to as
quasi-compactness and quasi-separatedness in \cite{Kinks}.

A finite map is \emph{flat of degree $d$} if, locally on the
target, the functions on the source form a free module of rank
$d$ over the functions on the target. It is \emph{finite
\'etale of degree $d$} if, in addition, each geometric fibre
consists of $d$ distinct points. For the branch locus this means
that the branch points vary without any two coming together.
A family of smooth proper curves has nonsingular projective
curves as its geometric fibres. We say that the inverse image
of $D[r]$ is a \emph{closed disk} if, after a finite extension of
the coefficient field, it is analytically isomorphic to
$\{U\mid |U|\leq1\}$.

In the next lemma there are $K+1$ branch points in $D[r]$ for
every $0<r\leq r_0$. The largest possible left slope is $K$.
Starting at $r_0$ and decreasing $r$, we ask how far the slope
remains equal to $K$. It is the left endpoint of this interval
that we minimize.

\begin{lemma}\label{lem-prescribed-minimum}
Let $\mathcal A$ be a nonempty rigid analytic parameter space
with a finite affinoid covering as above. Let
\[
 \mathcal F\colon\mathcal Y\longrightarrow\PP^1_{\mathcal A}
\]
be a finite flat cyclic Galois cover of degree $p^j$, $j\geq1$,
where $\mathcal Y$ is a smooth proper family of geometrically
connected curves over $\mathcal A$. Assume that the branch locus
is finite \'etale of constant degree over $\mathcal A$. Let
$\varphi$ be the cover of degree $p^{j-1}$ obtained by taking
the quotient by the subgroup of order $p$. Use the same
coordinate $T$ in each fibre.

Suppose there exists $r_0\in\Q_{>0}$ such that the following
conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The branch locus in $D(0)$ is finite \'etale of degree
$K+1$ over $\mathcal A$. In each fibre all these points belong
to $D[r_0]$.

\item For every $b\in\mathcal A$ and $0<r<r_0$, the inverse
image $\mathcal F_b^{-1}(D(r))$ is connected.

\item For every $b\in\mathcal A$ and rational $0<r\leq r_0$,
the inverse image $\varphi_b^{-1}(D[r])$ is a closed disk.
After extending constants, $v_r$ has a unique extension $w$ to
the function field of the full cover. Its residue field
$\kappa(w)$ satisfies
\[
 [\kappa(w):k(t)]=p^j
 \quad\text{and}\quad u^{p^j}\in k(t)
\]
for all $u\in\kappa(w)$.
\end{enumerate}
Let $\delta_b$ denote the depth of a faithful character of the
cover $\mathcal F_b$. For rational $0<r\leq r_0$ we have
\[
 \delta_b'(r^-)\leq K
 \quad\text{and}\quad
 \delta_b'(r^-)=K
 \ \Longleftrightarrow\
 \mathcal F_b^{-1}(D[r])\text{ is a closed disk}.
\]
For any rational $0\leq r_*<r_0$, set
\[
 \lambda_*(b)=\max\bigl(\{r_*\}\cup
   \{r\in(r_*,r_0]\cap\Q\mid\delta_b'(r^-)<K\}\bigr).
\]
Then $\lambda_*$ attains its minimum on a nonempty subdomain of
$\mathcal A$. After a finite extension of $K_0$ we may choose a
point at which this minimum is attained. For every $b$ and
$\lambda_*(b)\leq r\leq r_0$, we have
\[
 \delta_b(r)=\delta_b(r_0)-K(r_0-r).
\]
\end{lemma}

\begin{proof}
The given cyclic action makes $\mathcal F$ a relative Galois
cover in the sense of \cite[Definition~4.3]{Kinks}. For the
relative open disk take the same $D(0)$ in every fibre.
Conditions (i) and (ii) allow us to take $s_1=s_2=r_0$ in
\cite[Assumptions~4.10 and~4.12, Proposition~4.13 and
Notation~4.15]{Kinks}.
Condition (iii) says in particular that the residue extension is
purely inseparable of full degree.

By (i), the number of branch points in $D[r]$ is $K+1$.
For a cyclic group the bound in
\cite[Corollary~2.20(ii) and~(iv)]{Kinks} is therefore $(K+1)-1=K$.
Equality holds if the inverse image of $D[r]$ is a closed disk.
For the converse, take $H=C_{p^j}$ and let $H'$ be its subgroup
of order $p$ in \cite[Corollary~2.20(iii)]{Kinks}. The quotient
by $H'$ is precisely $\varphi$, so the closed disk condition
in (iii) gives the converse.

Let $\lambda_0$ denote the function obtained by taking $r_*=0$.
With the same $H$ and $H'$, \cite[Corollary~5.3(ii)]{Kinks}
gives a nonempty subdomain on which $\lambda_0$ is minimal.
Since $\lambda_*(b)=\max\{r_*,\lambda_0(b)\}$, the same holds
for $\lambda_*$. On $(\lambda_*(b),r_0]$ the left slope at
every rational point is $K$. The depth is continuous and
piecewise linear, with rational points of change of slope.
This gives the last equality.
\end{proof}

We conclude by explaining how we verify (ii) and (iii) for the
prescribed quotient. Suppose $j\geq2$, the quotient of degree
$p^{j-1}$ has good reduction and all its branch points lie in
$D[r_0]$. Choose a branch point of its quotient of degree $p$.
The inertia group above this point in the full cover maps onto
$C_p$ and is therefore the whole cyclic group. Thus there is only
one point above it. For $0<r<r_0$ this branch point belongs to
$D(r)$. Each connected component above $D(r)$ maps onto $D(r)$,
since its image is both open and closed by finiteness and
flatness. There can therefore be only one component.

For $0<r\leq r_0$ we have $\delta_1(r)=u_1r>0$. The argument
above shows that the residue extension is purely inseparable
of full degree. For each $1\leq i<j$, the quotient of degree
$p^i$ has $u_i+1$ branch points in $D[r]$ and left slope $u_i$.
Starting with $D[r]$ on the base, apply
\cite[Corollary~2.20(ii)--(iv)]{Kinks} successively to these
quotients. At each step equality in the slope bound shows that
the inverse image is a closed disk. This proves (iii), including
at $r=r_0$, since only the left slope is used.

\section{Differentials and the choice of branch points}\label{sec:auxiliary}

Let $a=u_{n-1}$ and $M=u_n$. We have fixed a lift $\chi_-$ of
the quotient of degree $p^{n-1}$. We seek a lift $\chi$ of degree
$p^n$ with $p\chi=\chi_-$ and good reduction with last jump $M$.
By \cite[Proposition~6.18]{Obus}, the two covers have $a+1$ and
$M+1$ branch points respectively. Thus, in addition to the $a+1$
branch points of $\chi_-$, we must choose $M-a$ new points.
Their number is determined by the jumps. Their positions must
be chosen so that we recover the prescribed last Witt coordinate.

Recall that $m\mid p-1$ and that $\tau(T)=\xi T$, where $\xi$ has
order $m$ and reduces to $\zeta\in\Fp^\times$. We shall first use
the differential of $\chi_-$ to determine where the new points can
reduce on a given disk. We shall then write down the factors in the
Kummer equation which give these points and their translates under
$C_m$.

\subsection{The Cartier equation on a disk}

Let $\mathcal B\subset D(0)$ be the set of branch points of a cyclic
cover with good reduction. For $b\in D(0)$ and $r\in\Q_{>0}$, set
\[
 V(b,r)=\{T\mid v(T-b)\geq r\}
 \quad\text{and}\quad x=\overline{(T-b)/\vp_r}.
\]
Let $a_1,\ldots,a_s$ be the distinct reductions in the coordinate
$x$ of the branch points in $V(b,r)$. Set
\[
 l_i=\#\{b'\in\mathcal B\cap V(b,r)\mid
                  \overline{(b'-b)/\vp_r}=a_i\}.
\]
At positive depth, \eqref{eq:ord-omega} gives
$\ord_{a_i}\omega=-l_i$ and $\ord_z\omega=0$ at every other
finite point $z$. Thus
\begin{equation}\label{eq:tree-diff}
 \omega=\frac{c\,dx}{D(x)},
\end{equation}
where $D(x)=\prod_{i=1}^s(x-a_i)^{l_i}$ and $c\in k^\times$.
Indeed, $D(x)\omega/dx$ has neither zeros nor poles at finite
points and is therefore constant. Taking a branch point above
$a_i$ as centre, we obtain from \eqref{eq:slopes} the left and
right slopes
\[
 d=\ord_\infty\omega+1=\deg D-1
 \quad\text{and}\quad -\ord_{a_i}\omega-1=l_i-1,
\]
respectively \cite[Propositions~6.17 and~6.19]{Obus}.

To record where the branch points separate, we use Dang's tree
of disks \cite[\S\S3.3--3.4]{Dang}.
For $S\subseteq\mathcal B$ with $\#S\geq2$, choose $b\in S$ and set
\[
 r_S=\min_{\substack{b,b'\in S\\b\ne b'}}v(b-b')
 \quad\text{and}\quad D_S=V(b,r_S).
\]
By the ultrametric inequality, $D_S$ is the smallest closed
disk containing $S$ and is independent of $b$. Since intersecting
disks are nested, the distinct $D_S$ together with the root $D[0]$
form a tree. Join each $D_S$ to the smallest vertex strictly
containing it, taking the difference in $r$ as the edge length.
Mark each branch point by its reduction on the smallest vertex
containing it.

Consider an edge from $V(b,r)$ of positive depth to $V(b',r+L)$
in the direction $a_i=\overline{(b'-b)/\vp_r}$. All $l_i$ points
reducing to $a_i$ lie in $V(b',r+L)$, since otherwise they would
separate at an intermediate vertex. Thus the slope along the
edge is $l_i-1$ and the depth increases by $(l_i-1)L$. For $u\in\Q$ with $0<u\leq L$, set
\[
 c_i=\frac{c}{\prod_{j\ne i}(a_i-a_j)^{l_j}}
 \quad\text{and}\quad y_u=\overline{(T-b')/\vp_{r+u}}.
\]
The leading term at $a_i$ is $c_i(x-a_i)^{-l_i}dx$. Following
\cite[\S3.4, Definitions~3.11, 3.14 and~3.15]{Dang}, we require
the leading term at infinity on $V(b',r+L)$ to be
$c_i y_L^{-l_i}\,dy_L$. On each intermediate disk $V(b',r+u)$
we take the differential $c_i\,dy_u/y_u^{l_i}$.

Write $\omega_V$ for the differential on a disk $V$ of positive
depth. The map $\tau$ sends $V=V(b,r)$ to $\tau V=V(\xi b,r)$.
We call the tree \emph{equivariant} if $\tau$ permutes the markings,
preserves edge lengths, depths and degrees of the extensions of
completed fields, and at positive depth satisfies
\[
 \tau_V^*\omega_{\tau V}=\zeta\omega_V.
\]
In the coordinates centred at $b$ and $\xi b$ respectively,
$\tau_V$ sends $x$ to $\zeta x$, so
$\tau_V^*(H(x)\,dx)=\zeta H(\zeta x)\,dx$.
For $\tau^*\chi=\xi\chi$ the identity for the differentials
follows as in \cite[Lemma~6.21]{Obus}.

If $\tau^i\ne1$ fixes $V$, then $v(b)=v(b-\xi^ib)\geq r$ since
$1-\xi^i$ is a unit. Thus $V=V(0,r)$ and the whole group $C_m$ fixes
$V$. Taking $0$ as centre, equivariance in \eqref{eq:tree-diff}
gives $D(\zeta x)=D(x)$. Hence $D\in k[x^m]$ and
$d\equiv-1\pmod m$.

Suppose $\chi_-$ has depth $1/(p-1)$ on $V$ and differential
$\omega$ as in \eqref{eq:tree-diff}. Under the hypotheses of
\eqref{eq:rule-cartier}, Wewers' theorem
\cite[Theorem~4.3(iii)(d)]{Wewers} implies that $\chi$ has depth
$p/(p-1)$ and its differential $\Omega$ satisfies
\begin{equation}\label{eq:cartier-eq}
 \C(\Omega)=\Omega+\omega.
\end{equation}
We seek $\Omega=c^p\,dx/(DQ)$ with $Q$ squarefree and prime to
$D$. By \eqref{eq:tree-diff}, each root of $Q$ then accounts
for one new branch point on $V$. We first treat $D\in k[x^m]$,
as on a fixed disk centred at zero.

\begin{lemma}\label{lem:equivariant-critical}
Let $D\in k[x^m]$ be monic of degree $d+1>1$ and let $c\in k^\times$.
Set $\omega=c\,dx/D$. There exists a monic $Q\in k[x^m]$ of degree
$(p-1)d$ for which $\Omega=c^p\,dx/(DQ)$ satisfies
\[
 \C(\Omega)=\Omega+\omega.
\]
The same equation admits a solution with a nonzero
$Q\in k[x^m]$ of smaller degree, not necessarily monic. For this
choice, $N=d+\deg Q$ satisfies
\[
 d\leq N<pd,\quad N\equiv-1\pmod m
 \quad\text{and}\quad p\nmid N.
\]
In both cases the roots of $Q$ are simple and none is a root of $D$.
\end{lemma}

\begin{proof}
For $m=1$ the first assertion is due to Dang
\cite[Proposition~5.1]{Dang}. We adapt his argument to treat both
choices of $Q$. For $Q\ne0$, set $F=DQ/c$. As in
\cite[proof of Proposition~3.1]{DDKOT}, multiplying
\eqref{eq:cartier-eq} by $F$ and using
$\C(F^p\Omega)=F\C(\Omega)$ gives the equivalent equation
\begin{equation}\label{eq:phi-eq}
 \C\bigl((DQ)^{p-1}\,dx\bigr)=(Q+c^{p-1})\,dx.
\end{equation}
Set $A=(p-1)d/m\in\Z$ and write
\[
 Q+c^{p-1}=\epsilon x^{mA}+\sum_{i=0}^{A-1}u_i x^{mi},
\]
where $\epsilon\in\{0,1\}$. The choices $\epsilon=1,0$ give the two cases respectively.

Write $[x^j]F$ for the coefficient of $x^j$ in $F$. By
\eqref{eq:cartier-monomial}, the coefficient of $x^j\,dx$ on the
left of \eqref{eq:phi-eq} is $([x^{pj+p-1}](DQ)^{p-1})^{1/p}$.
It vanishes unless $m\mid j$, since $pj+p-1\equiv j\pmod m$.
Also $(p-1)(d+1+mA)=pmA+p-1$. Thus the coefficient of
$x^{mA}\,dx$ on both sides is $\epsilon$ and no higher power
occurs. For $0\leq i<A$, set $R_i(u)=[x^{pmi+p-1}](DQ)^{p-1}$. It remains to solve
\[
 u_i^p=R_i(u).
\]

Since $Q$ has degree one in $u_0,\ldots,u_{A-1}$, each $R_i$
has total degree at most $p-1$. Thus on homogenizing
to degree $p$ in a new variable $w$, we obtain for $0\leq i<A$
\[
 u_i^p=w^pR_i(u/w),
\]
where every right hand side is divisible by $w$. These $A$
homogeneous equations in $A+1$ variables have a common nonzero
solution over $k$ by \cite[Tag~03RB]{Stacks}. At such a solution
$w\ne0$, since otherwise every $u_i$ would vanish. Scaling to
$w=1$ gives the desired solution of \eqref{eq:phi-eq}, and
$c\ne0$ rules out $Q=0$.

At a multiple root of $Q$ or a common root of $Q$ and $D$,
$\Omega$ has pole order $h>1$ strictly greater than that of
$\omega$. Hence $\Omega+\omega$ has pole order $h$, whereas
$\C(\Omega)$ has pole order at most $1+(h-1)/p<h$ by
\eqref{eq:cartier-monomial}, contrary to \eqref{eq:cartier-eq}.

For $\epsilon=0$, we have $\deg Q<(p-1)d$ and $m\mid\deg Q$.
Since $m\mid d+1$, this gives $d\leq N<pd$ and
$N\equiv-1\pmod m$. Now $\ord_\infty\Omega=N-1$. If $p\mid N$,
applying \eqref{eq:cartier-monomial} in the parameter $1/x$ gives
\[
 \ord_\infty\C(\Omega)=N/p-1<d-1
 \leq\ord_\infty(\Omega+\omega),
\]
contrary to \eqref{eq:cartier-eq}.
\end{proof}

On a disk with trivial stabilizer we may choose the differential
and extend it to the translates by equivariance. We shall need
one fewer new pole than in the monic case of
Lemma~\ref{lem:equivariant-critical}.

\begin{lemma}\label{lem:free-drop}
Suppose that $p$ is odd. Let $D\in k[t]$ be monic of degree
$d+1>1$ and let $c\in k^\times$. There exists a squarefree
$Q\in k[t]$ of degree $(p-1)d-1$, relatively prime to $D$, such that
$\Omega=c^p\,dt/(DQ)$ satisfies
\[
 \C(\Omega)=\Omega+\frac{c\,dt}{D}.
\]
If $D$ has at least two distinct roots, we may take the residue of
$\Omega$ at every root of $Q$ to be $1$. If $D$ has only one root,
we may take these residues to be $1$ except for one which is $-1$.
\end{lemma}

\begin{proof}
Set $\omega=c\,dt/D$. Dang assumes in \cite[Lemma~5.2]{Dang}
that $\C^N(\omega)=0$ for some $N$. We adapt his proof to allow
nonzero residues and to prescribe $\deg Q$. Since $\C$ fixes logarithmic
differentials, it suffices to find $R\in k(t)$ and $Q$ with
\begin{equation}\label{eq:free-drop-target}
 \C(R\,dt)=R\,dt+\omega
 \quad\text{and}\quad
 \frac{c^p\,dt}{DQ}=R\,dt+\frac{d(DQ)}{DQ}.
\end{equation}
The second equality is equivalent to
\begin{equation}\label{eq:Q-ode}
 (DQ)'+R(DQ)=c^p.
\end{equation}
To obtain the required degree of $Q$, we shall choose $R$ so that
$R=ut^{-2}+O(t^{-3})$ at infinity with $u\ne0$.

Suppose first that $D$ has at least two distinct roots. Set
\[
 \omega_0=\omega-\sum_a\Res_a(\omega)\frac{dt}{t-a},
\]
where $a$ runs over the distinct roots of $D$. Only partial
fractions of order at least two remain, so
$\C^N(\omega_0)=0$ for some $N$ by \eqref{eq:cartier-monomial}.
Choose $r_a\in k$ with $r_a^{1/p}-r_a=\Res_a(\omega)$. Since
$\omega$ is regular at infinity, its residues sum to zero.
Hence $\sum_a r_a\in\Fp$ and we may subtract this sum from
one $r_a$ to arrange that $\sum_a r_a=0$. Set
\[
 R\,dt=-\sum_{i=0}^{N-1}\C^i(\omega_0)+\sum_a r_a\frac{dt}{t-a}.
\]
Then $(\C-1)(R\,dt)=\omega$, $DR$ is a polynomial and
$R=O(t^{-2})$ at infinity. For distinct roots $a,b$, adding
$\lambda((t-a)^{-1}-(t-b)^{-1})$ to $R$ with $\lambda\in\Fp$
preserves these properties and changes $u$ by $\lambda(a-b)$.
We may thus take $u\ne0$.

If $D$ has only one root, translate $t$ so that $D=t^{d+1}$.
Let $v$ be the largest integer such that $p^v\mid d$. Set
$d_i=d/p^i$ and $c_i=c^{1/p^i}$ for $0\leq i\leq v$.
We allow an extra pole at $z\ne0$ with $\sum_{i=0}^v c_i z^{-d_i}=2$ and set
\[
 R=\frac2t-\sum_{i=0}^v c_i t^{-1-d_i}-\frac2{t-z}.
\]
By \eqref{eq:cartier-monomial}, $\C(R\,dt)-R\,dt=\omega$.
The condition on $z$ makes $R+2/(t-z)$ vanish at $z$. We shall
use this to show that $Q$ is regular there. In $X=1/z$ the equation
has degree $d$, constant term $-2$ and derivative
$d_vc_vX^{d_v-1}$. Thus it has $d$ distinct nonzero roots.
Expanding at infinity gives
\[
 u=\begin{cases}
 -2z&\text{if }d_v>1,\\
 -2z-c_v&\text{if }d_v=1.
 \end{cases}
\]
If $d>1$, at most one of the $d$ choices gives $u=0$. If $d=1$,
the unique choice $z=c/2$ gives $u=-2c\ne0$.

To solve \eqref{eq:Q-ode}, set $\partial=d/dt$ and
$\nabla(F)=F'+RF$ for $F\in k(t)$. By Jacobson's formula
\cite[pp.~223--224, (29) and the identity following (33)]{Jacobson},
\begin{equation}\label{eq:nabla-p}
 \nabla^p(1)=R^p+\partial^{p-1}R
            =R^p-(R+c/D)^p=-c^p/D^p.
\end{equation}
Indeed, writing $R=\sum_{i=0}^{p-1}R_i^pt^i$, we have
$\partial^{p-1}R=(p-1)!R_{p-1}^p=-R_{p-1}^p$ and
$R_{p-1}\,dt=\C(R\,dt)=(R+c/D)\,dt$.
Since $(D^p)'=0$, we have
$\nabla(-D^p\nabla^{p-1}(1))=-D^p\nabla^p(1)=c^p$.
Thus $Q=-D^{p-1}\nabla^{p-1}(1)$ solves \eqref{eq:Q-ode}.

At a root of $D$ of multiplicity $e$, each application of $\nabla$
increases the pole order by at most $e$. Hence $Q$ is regular there.
The only other possible finite pole is $z$ in the second case.
Set $s=t-z$.
Since $R=-2/s+O(s)$, induction gives
\[
 \nabla^i(1)=(-1)^i(i+1)!\,s^{-i}+O(s^{2-i}).
\]
For $i=p-1$ the first term vanishes. A pole of $DQ$ at $z$
would therefore have leading term $w s^{-h}$ with
$1\leq h\leq p-3$. But then the left hand side of
\eqref{eq:Q-ode} has leading term $-(h+2)w s^{-h-1}$, a
contradiction. Since $D(z)\ne0$, $Q$ is regular at $z$ as well.
Thus $Q$ is a polynomial in either case.

At infinity $\nabla(1)=ut^{-2}+O(t^{-3})$. In the next $p-2$
steps differentiation determines the leading term, since the
factors $-2,\ldots,-(p-1)$ are nonzero and multiplication by
$R$ raises the order by two. Thus $\ord_\infty\nabla^{p-1}(1)=p$
and $\deg Q=(p-1)(d+1)-p=(p-1)d-1$.

At a root of $D$ of multiplicity $e$, the right hand side of
the second equality in \eqref{eq:free-drop-target} has pole
order at most $e$. Hence $Q$ does not vanish there. Elsewhere
the poles are at most simple, so all roots of $Q$ are simple.
At each such root $d(DQ)/(DQ)$ has residue $1$. In the second
case $Q(z)=0$, since otherwise only the right hand side would
have a pole at $z$. Thus the residue at $z$ is $-2+1=-1$.
\end{proof}

\subsection{An auxiliary differential}\label{ss:hub}\label{sec:four}

Suppose $K+1$ of the $M+1$ branch points reduce to $t=0$.
We shall use an exact differential $\eta=dP$ with prescribed
leading coefficient at zero to choose the remaining $M-K$ points.
By \eqref{eq:slopes}, the left and right slopes are $M$ and $K$,
respectively, if
\[
 \ord_\infty\eta=M-1
 \quad\text{and}\quad \ord_0\eta=-K-1.
\]
In Subsection~\ref{sec:move} each pole of $P$ of order $b$ in
$k^\times$ will give $b+1$ branch points. We adapt the construction
of Obus \cite[(7.15) and Lemmas~7.26--7.27]{Obus} to allow several
orbits of such poles under $t\mapsto\zeta t$.

Suppose $a\equiv-1\pmod m$ and write
\[
 K=pa-mj>0
 \quad\text{and}\quad M=pa+me,
\]
where $1\leq j<p$, $e>0$ and $p\nmid e$. Write $e=e_0+lp$
with $1\leq e_0<p$ and $l\geq0$. Set
\[
 B_0=j+e_0
 \quad\text{and}\quad B=j+e=B_0+lp.
\]
Thus $M-K=mB$.

For $P\in k(t)$ satisfying $P(\zeta t)=\zeta P(t)$, choose
one pole $z_i$ in each orbit of nonzero finite poles. Set
$b_i=-\ord_{z_i}P$. The \emph{principal part} at $z_i$ is the
sum of negative powers in the expansion at $z_i$
\[
 P(t)=\sum_{\nu=1}^{b_i}\frac{A_{i,\nu}}{(t-z_i)^\nu}+O(1),
\]
where $A_{i,b_i}\ne0$. Set
\[
 A(t)=\sum_i\sum_{\nu=1}^{b_i}\frac{A_{i,\nu}}{(t-z_i)^\nu}
 \quad\text{and}\quad
 P_{\rm aux}(t)=\sum_{h=0}^{m-1}\zeta^{-h}A(\zeta^h t).
\]
The $h$th summand gives the principal parts at $\zeta^{-h}z_i$.
Thus $P-P_{\rm aux}$ has no poles in $k^\times$.

Keeping the principal part at zero fixed, we shall vary
$P_{\rm aux}$ to prescribe coefficients of $dP$ at infinity.
Write $[t^{-q}]F$ for the coefficient of $t^{-q}$ there.
Since $P(\zeta t)=\zeta P(t)$, we have $[t^{-q}]P=0$ unless
$q\equiv-1\pmod m$. Moreover, $d(t^{-q})=-qt^{-q-1}dt$.
Thus the coefficients $[t^{-q}]P_{\rm aux}$ we need to vary
in the range $K\leq q<M$ are indexed by
\[
 \mathcal I=\{q\mid K\leq q<M,\ q\equiv-1\pmod m,\ p\nmid q\}.
\]
Writing $q=K+mh=pa+m(h-j)$ with $0\leq h<B$, we omit precisely
$h=j+ps$ for $0\leq s\leq l$. Set $E=\#\mathcal I=B-l-1$.

\begin{lemma}\label{lem:hub}
For each $C\in k^\times$ there exist a monic polynomial
$D\in k[z]$ of degree $B$ with $D(0)\ne0$ and a rational
function $P\in k(t)$ such that
\[
 \eta=\frac{CD(0)\,dt}{t^{K+1}D(t^m)}=dP
 \quad\text{and}\quad P(\zeta t)=\zeta P(t).
\]
The leading term of $\eta$ at zero is $Ct^{-K-1}dt$ and
$\ord_\infty\eta=M-1$. The multiplicities of the roots of $D$
are
\[
 \begin{cases}
 B_0,\ \underbrace{p,\ldots,p}_{l}&\text{if }B_0\leq p,\\
 p-1,\ B_0-p+1,\ \underbrace{p,\ldots,p}_{l}&\text{if }B_0>p.
 \end{cases}
\]
Each root of multiplicity $d$ gives a pole of $P$ of order
$d-1$ at each of its $m$th roots. These are all the nonzero
finite poles of $P$.

Let $\mathbf y$ consist of the coefficients $A_{i,\nu}$.
If $B_0>p$, choose $z_1$ so that $z_1^m$ is the first root in
the above list and include $z_1$ in $\mathbf y$. The $E\times E$
matrix
\[
 \left(\frac{\partial [t^{-q}]P_{\rm aux}}{\partial y}
       \right)_{q\in\mathcal I,\,y\in\mathbf y}
\]
is invertible at the chosen values of the parameters. All these
assertions still hold if we multiply the roots of $D$ by the
same $\rho\in k^\times$. With $C$ fixed, this multiplies the
numerator of $\eta$ by $\rho^B$.
\end{lemma}

\begin{proof}
To arrange exactness, set $z=t^m$. Then
\begin{equation}\label{eq:eta-hub}
 \eta=\frac{CD(0)}{m}\,t^{-pa}\frac{z^{j-1}dz}{D(z)}.
\end{equation}
Write $D(z)=D_0(z)\prod_{i=1}^l(z-c_i)^p$, where the $c_i$
are distinct nonzero elements of $k$ away from the roots of
$D_0$. Since $H^p\,dF=d(H^pF)$ in characteristic $p$, it
suffices to make $z^{j-1}dz/D_0(z)$ exact. This leaves us free
to choose the $c_i$ to make the matrix invertible.

If $B_0\leq p$, choose $b\in k^\times$ and set
$D_0(z)=(z-b)^{B_0}$. Expanding $z^{j-1}$ in powers of $z-b$
gives terms $(z-b)^{-i}dz$ with $e_0+1\leq i\leq B_0\leq p$.
Each is the derivative of $(z-b)^{1-i}/(1-i)$.

Suppose that $B_0>p$. Set $w=B_0-p+1$, so $2\leq w\leq j<p$.
Choose $c\in k^\times$. For $D_0(z)=(z-b)^{p-1}(z-c)^w$ we have
\[
 \frac{z^{j-1}dz}{D_0(z)}
 =\frac1{(z-b)^p}\frac{z^j-bz^{j-1}}{(z-c)^w}\,dz.
\]
In powers of $v=z-c$, the exponents in the second factor
range from $-w$ to $j-w$. Only $v^{-1}dv$ can fail to be
exact, and its coefficient is
\[
 \binom{j}{w-1}c^{j-w+1}-b\binom{j-1}{w-1}c^{j-w}
 =\binom{j-1}{w-1}c^{j-w}\left(\frac{jc}{j-w+1}-b\right).
\]
We therefore set $b=jc/(j-w+1)$. Since $j-w+1=p-e_0$ and
$2\leq w\leq j<p$, this gives $b\ne0$ and $b\ne c$.
We take $z_1^m=b$.

In both cases $\eta$ is exact with leading term $Ct^{-K-1}dt$
at zero. Since $K+1+mB=M+1$, we have $\ord_\infty\eta=M-1$.
As in the proof of Lemma~\ref{lem-small-exact}, we integrate
the partial fractions of $\eta$. There is no polynomial part,
and exactness excludes terms $a_{\theta,\nu}\,dt/(t-\theta)^\nu$
with $p\mid(\nu-1)$ at any finite pole $\theta$. Replacing each
remaining term by $a_{\theta,\nu}(t-\theta)^{1-\nu}/(1-\nu)$ gives the
unique primitive $P$ vanishing at infinity with no term of
order divisible by $p$ in any principal part. Since
$\zeta^{-K}=\zeta$, the primitive $\zeta^{-1}P(\zeta t)$
satisfies the same conditions. Hence $P(\zeta t)=\zeta P(t)$.

Since $p\nmid m$, each root of $D$ of multiplicity $d$ gives
$m$ poles of $\eta$ of order $d$ and hence of $P$ of order
$d-1$, as $2\leq d\leq p$. Thus $m\sum_i(b_i+1)=mB=M-K$.
There are $l+1$ orbits if $B_0\leq p$ and $l+2$ otherwise.
In the latter case we also vary $z_1$, giving $E=B-l-1$
parameters in either case.

We now prove that the matrix of partial derivatives is invertible.
For the case of one orbit of poles, compare
\cite[proof of Proposition~9.16]{Obus}. Let $\lambda_y\in k$ and set
\[
 F(t)=\sum_{y\in\mathbf y}\lambda_y
        \frac{\partial P_{\rm aux}(t)}{\partial y}.
\]
Suppose that $[t^{-q}]F=0$ for all $q\in\mathcal I$.
It suffices to prove $F=0$. Indeed, at the representatives
$z_i$ the derivative with respect to $A_{i,\nu}$ contributes
only the principal part $(t-z_i)^{-\nu}$. If $B_0>p$, then
$b_1=p-2$ and only the derivative with respect to $z_1$ has
a pole of order $p-1$ there, with leading coefficient
$(p-2)A_{1,p-2}\ne0$. Comparing principal parts then gives
$\lambda_y=0$ for every $y$.

Set
\[
 L_0(z)=
 \begin{cases}
 (z-b)^{B_0-1}&\text{if }B_0\leq p,\\
 (z-b)^{p-1}(z-c)^{w-1}&\text{if }B_0>p,
 \end{cases}
 \quad\text{and}\quad
 L(z)=L_0(z)\prod_{i=1}^l(z-c_i)^{p-1}.
\]
Thus $\deg L=E$ and $L(t^m)$ cancels the poles of $F$ at the
$z_i$ and their translates. Since $F$ vanishes at infinity and
has the same symmetry as $P_{\rm aux}$, we have
\begin{equation}\label{eq:variation-space}
 F(t)=\frac{V(t)}{L(t^m)},
\end{equation}
where $V\in k[t]$, $\deg V<mE$ and $V(\zeta t)=\zeta V(t)$.

Write $L(z)=\sum_{i=0}^E d_i z^i$ and set
$u_h=[t^{-K-mh}]F$ for $h\geq0$. Since $K>0$, the coefficient
of $t^{-K-mr}$ in $L(t^m)F(t)=V(t)$ is zero. Hence for $r\geq0$ we have
\begin{equation}\label{eq:recurrence-u}
 \sum_{i=0}^E d_i u_{r+i}=0.
\end{equation}
By the definition of $\mathcal I$, among $u_0,\ldots,u_{B-1}$
only $u_{j+ps}$ for $0\leq s\leq l$ may be nonzero. Since
$E+l=B-1$, the first $l+1$ equations of \eqref{eq:recurrence-u}
involve only these unknowns, with matrix
\begin{equation}\label{eq:Al}
 A_l=\bigl([z^{j+ps-r}]L(z)\bigr)_{0\leq r,s\leq l},
\end{equation}
where a coefficient of negative degree is zero.
If $\det A_l\ne0$, all $u_0,\ldots,u_{B-1}$ vanish. Since
$d_E=1$, the recurrence gives $u_h=0$ for every $h\geq0$.
The identity $F(\zeta t)=\zeta F(t)$ allows only powers $t^{-q}$
with $q\equiv K\pmod m$. All such coefficients with $q\geq K$
vanish, so $F$ is a polynomial in $t^{-1}$.
It is regular at zero since $L(0)\ne0$, and vanishes at infinity.
Hence $F=0$.

We choose the $c_i$ by induction on $l$. If $l=0$, we have
\[
 \det A_0=[z^j]L_0(z)=
 \begin{cases}
 \binom{B_0-1}{j}(-b)^{e_0-1}&\text{if }B_0\leq p,\\
 b^{p-1-j}(b-c)^{w-1}&\text{if }B_0>p.
 \end{cases}
\]
Here we used $w\leq j<p$ and
$(z-b)^{p-1}=\sum_{i=0}^{p-1}b^{p-1-i}z^i$ in the second case.
Both values are nonzero, since $j\leq B_0-1<p$ in the first case
and $b\ne c$ in the second.

Suppose $l>0$ and write $L(z)=J(z)(z-c_l)^{p-1}$ with $J$
chosen for $l-1$. By the same expansion, the entry $[z^{j-r}]L$
in row $r$ of the first column is divisible by $c_l^{p-1-j+r}$. Hence
only the top entry contributes to $[c_l^{p-1-j}]\det A_l$.
Its coefficient is $J(0)$, and at $c_l=0$ the complementary
minor is $\det A_{l-1}$ since for $r,s\geq1$ we have
\[
 [z^{j+ps-r}]z^{p-1}J(z)=[z^{j+p(s-1)-(r-1)}]J(z).
\]
Consequently,
\[
 [c_l^{p-1-j}]\det A_l=J(0)\det A_{l-1}\ne0.
\]
Since $k$ is infinite, we may choose $c_l\ne0$ distinct from the
roots of $J$ and with $\det A_l\ne0$.

Finally, scaling all roots by $\rho$ replaces $L(z)$ by
$\rho^E L(z/\rho)$. This multiplies row $r$ of $A_l$ by
$\rho^{E-j+r}$ and column $s$ by $\rho^{-ps}$, preserving
invertibility. The relation $b=jc/(j-w+1)$ when $B_0>p$ is
preserved, and $D(0)$ is multiplied by $\rho^B$.
\end{proof}

\subsection{The Kummer factors and the leading coefficient}\label{sec:move}\label{sec:five}\label{sec:realize}

Let $P$ be as in Lemma~\ref{lem:hub}. For each pole of $P$
of order $b$ in $k^\times$, we shall construct a rational
function with a pole of order $b$ and $b$ simple zeros nearby.
All $b+1$ points will be branch points of the new cover.

Recall from Subsection~\ref{sec:Kummer} that $W=Y^p/G(T)$ gives the
prescribed quotient of $Y^{p^n}=A(T)G(T)^{p^{n-1}}$. For $\tau$
to extend we require
\begin{equation}\label{eq:G-weight}
 \frac{G(\xi T)}{G(T)^h}\in K_0(T)^{\times p},
\end{equation}
where $h\in\Z$ and $h\bmod p=\zeta$. For $m=2$ we may take $G(T)=F(T)/F(-T)$. In general we use
a product over the $C_m$-orbit, as in
\cite[Proposition~7.3]{Obus}. Choose integers $h_d$ such that
$mh_d\equiv\xi^{-d}\pmod p$ and, for $F\in K_0(T)^\times$, set
\[
 \mathcal P_{\Z}(F)=\prod_{d=0}^{m-1}F(\xi^dT)^{h_d}.
\]
Substituting $\xi T$ for $T$ replaces $h_d$ by
$h_{d-1}\equiv hh_d\pmod p$, with indices taken modulo $m$.
Thus $G=\mathcal P_{\Z}(F)$ satisfies \eqref{eq:G-weight}.

To compute the coefficients at infinity we use the following
expression for $F\in1+T^{-1}R[[T^{-1}]]$.
\[
 \mathcal P(F)=\prod_{d=0}^{m-1}F(\xi^dT)^{\xi^{-d}/m}.
\]
For $\beta\in\Z_p$ set
$(1+X)^\beta=\sum_{i\geq0}\binom{\beta}{i}X^i$.
Approximating $\beta$ by nonnegative integers gives
$\binom{\beta}{i}\in\Z_p$ and the usual laws of exponents.
Thus $\mathcal P$ is multiplicative, and shifting indices gives
$J(\xi T)=J(T)^\xi$ for $J=\mathcal P(F)$.
Writing $J=1+\sum_{q>0}c_qT^{-q}$, we obtain
\[
 (\xi^{-q}-\xi)c_q
 =[T^{-q}]\left(1+\sum_{0<i<q}c_iT^{-i}\right)^\xi.
\]
Unless $q\equiv-1\pmod m$, the factor on the left is a unit, so
$c_q$ is determined by the preceding coefficients. If
$q\equiv-1\pmod m$, the coefficient of $[T^{-q}]F$ in $c_q$ is
$m^{-1}\sum_{d=0}^{m-1}\xi^{-d(q+1)}=1$.

If $F$ is rational with $v_r(F-1)>0$, the same binomial
series converge in $K_r$. We have
\[
 \frac{\mathcal P_{\Z}(F)}{\mathcal P(F)}
 =\left(\prod_{d=0}^{m-1}F(\xi^dT)^{(h_d-\xi^{-d}/m)/p}\right)^p,
\]
since $(h_d-\xi^{-d}/m)/p\in\Z_p$. Thus the two products give
the same character over $K_r$.

We apply this construction to the principal parts in
Lemma~\ref{lem:hub}, as in \cite[Definition~7.29 and
Proposition~7.33]{Obus}. Fix rational numbers $r_h>0$ and
$0<s<\alpha$. Suppose we have chosen $\chi_c$ with
\[
 p\chi_c=\chi_-,\quad
 \mathcal B(\chi_c)\subset D(r_h)
 \quad\text{and}\quad \#\mathcal B(\chi_c)=K+1.
\]
Choose lifts
$\widehat z_i,\widehat A_{i,\nu}\in R$ of $z_i,A_{i,\nu}$ and set
\[
 U=T/\vp_{r_h}
 \quad\text{and}\quad
 \widehat A(U)=\sum_i\sum_{\nu=1}^{b_i}
 \frac{\widehat A_{i,\nu}}{(U-\widehat z_i)^\nu}.
\]
Set
\begin{equation}\label{eq:Gh}
 U_h=(1+\vp_s\widehat A(U))^m,\quad
 G_h=\mathcal P_{\Z}(U_h)
 \quad\text{and}\quad \chi=\chi_c+\kappa_1(G_h).
\end{equation}
Since $mh_d$ reduces to $\zeta^{-d}$, expanding the product up to
the linear term in $\vp_s$ gives, with $t=\overline U$,
\[
 \overline{\left(\frac{G_h(\vp_{r_h}U)-1}{\vp_s}\right)}
 =\sum_{d=0}^{m-1}\zeta^{-d}A(\zeta^dt)=P_{\rm aux}(t).
\]
Since $P_{\rm aux}$ has a pole of order $b_i$ at $z_i$ and
$1\leq b_i<p$, we have $dP_{\rm aux}\ne0$. By
Subsection~\ref{sec:diff}, at $r_h$ the character $\kappa_1(G_h)$
has depth $\alpha-s$ and differential $dP_{\rm aux}$.

Since $P(\infty)=0$, $P_0=P-P_{\rm aux}$ is the principal
part at zero. If $\chi_c$ has depth $\alpha-s$ and differential
$dP_0$ at $r_h$, then $\chi$ has the same depth and differential
$dP_0+dP_{\rm aux}=\eta\ne0$ by \cite[Proposition~6.20]{Obus}.

To count the new branch points, fix $i$ and set $b=b_i$.
Substituting $U=\widehat z_i+\vp_{s/b}X$ and clearing the pole gives
\[
 \overline{X^b\bigl(1+\vp_s\widehat A(\widehat z_i+\vp_{s/b}X)\bigr)}
 =X^b+A_{i,b}.
\]
Since $1\leq b<p$ and $A_{i,b}\ne0$, the polynomial on the
right has $b$ distinct nonzero roots. The remaining denominators
are units there, so these roots lift by Hensel's lemma
\cite[Tags~04GM and~04GG]{Stacks}. As $i$ varies, this accounts for all
zeros, since $1+\vp_s\widehat A(U)$
has total pole order $\sum_i b_i$ and value $1$ at infinity.

In the $d$th factor of $G_h$ the translated zeros and pole have
orders $mh_d$ and $-bmh_d$, both prime to $p$. Their reductions
$\zeta^{-d}z_i$ are distinct for different pairs $(i,d)$, so the
factors have disjoint zeros and poles. All these points have
valuation $r_h$, strictly less than that of any branch point of
$\chi_c$. Thus the number of new branch points is
\[
 m\sum_i(b_i+1)=mB=M-K.
\]

We now use the differential at $r_h$ to prescribe the leading
coefficient of the last Witt coordinate. We prove the case of the root formula
\cite[Theorem~3.13]{Dang} that we need. Dang attributes the
mixed characteristic case to joint work with Obus. See also \cite[Lemma~7.42]{Obus}.

\begin{lemma}\label{lem:leader}
Suppose $M>pa$ and $0<Mr_h<\alpha$. Let $\chi_\gamma$ satisfy
$p\chi_\gamma=\chi_-$ and have good reduction with last jump
$M$ and all branch points in $D[r_h]$. Let $g_\gamma$ denote the
standard last Witt coordinate of its reduction. If at infinity we have
\[
 \omega_{\chi_\gamma}(r_h)
 =\bigl(\gamma t^{-M-1}+O(t^{-M-2})\bigr)\,dt
\]
with $\gamma\in k^\times$, then $[x^{-M}]g_\gamma=-\gamma/M$.
\end{lemma}

\begin{proof}
By \eqref{eq:jumps}, $\deg_{x^{-1}}g_\gamma=M$ and $p\nmid M$.
Set $a_0=-\gamma/M$, choose a lift $\widehat a_0\in R$ and set
\[
 \theta=\kappa_1(1+\vp_\alpha\widehat a_0T^{-M})
 \quad\text{and}\quad \psi=\chi_\gamma-\theta.
\]
Then $p\psi=\chi_-$. At $r=0$, $\theta$ reduces to
$Z^p-Z=a_0x^{-M}$. Thus $\delta_\psi(0)=0$ and the last Witt
coordinate of the reduction of $\psi$ is $g_\gamma-a_0x^{-M}$
\cite[Lemma~7.41]{Obus}.

By good reduction and the location of the branch points,
$\delta_{\chi_\gamma}(r_h)=Mr_h$. Since
$\vp_\alpha T^{-M}=\vp_{\alpha-Mr_h}U^{-M}$, Subsection~\ref{sec:diff}
gives
\[
 \delta_\theta(r_h)=Mr_h
 \quad\text{and}\quad
 \omega_\theta(r_h)=d(a_0t^{-M})=\gamma t^{-M-1}dt.
\]
Hence $\delta_\psi(r_h)\leq Mr_h$. In case of equality,
$\omega_\psi(r_h)=\omega_{\chi_\gamma}(r_h)-\omega_\theta(r_h)$
by \cite[Proposition~6.20]{Obus}. The leading terms at infinity
cancel, so $\ord_\infty\omega_\psi(r_h)>M-1$ and
$\delta_\psi'(r_h^-)>M$ by \eqref{eq:slopes}.

Suppose $[x^{-M}]g_\gamma\ne a_0$. Then the last jump of the
reduction of $\psi$ is still $M$, and $\delta_\psi'(0^+)=M$
by the proof of \cite[Proposition~6.18]{Obus}. All branch points
of $\psi$ lie in $D[r_h]$, since the zeros of the function defining
$\theta$ have valuation $\alpha/M>r_h$ and its only pole is $0$.
For $0<r<r_h$ they all reduce to $t=0$. At positive depth,
\eqref{eq:branch-ineq} therefore gives $\ord_z\omega_\psi(r)\geq0$
for $z\in k^\times$. Since the orders of a rational differential
sum to $-2$, \eqref{eq:slopes} gives
\[
 \delta_\psi'(r^+)-\delta_\psi'(r^-)
 =\sum_{z\in k^\times}\ord_z\omega_\psi(r)\geq0.
\]
The slope starts at $M>0$ and cannot decrease while the depth
is positive. Thus $\delta_\psi(r)\geq Mr$ on $[0,r_h]$. Since
$\delta_\psi(r_h)\leq Mr_h$, the slope must be $M$ throughout,
contrary to $\delta_\psi'(r_h^-)>M$.
\end{proof}

Let $f_n$ be the given standard last Witt coordinate. If $M>pa$,
set $\gamma=-M[x^{-M}]f_n$. In Lemma~\ref{lem:hub} the leading
coefficient of $\eta$ at infinity is $CD(0)$. Since $k$ is
algebraically closed, we may scale the roots of $D$ by $\rho$
with $\rho^B CD(0)=\gamma$. For a cover as in
Lemma~\ref{lem:leader} with this differential, the last coordinate
$g$ then satisfies $\deg_{x^{-1}}(f_n-g)<M$. For $M=pa$ this
holds automatically since $p\mid M$ and both coordinates are
standard.

Set $d=f_n-g$. Since the cover we construct is equivariant,
\eqref{eq:eigen} applies to $g$ as well as to $f_n$. Thus
\[
 d\in\sum_{\substack{0<q<M\\q\equiv-1\bmod m\\p\nmid q}}kx^{-q}.
\]
We shall apply Lemma~\ref{lem:compact} with slope $M$ and
depth zero at the outer endpoint. Its last assertion allows
us to make a change represented by $Q$ with
\[
 v_0(Q-1)\geq\alpha
 \quad\text{and}\quad \overline{(Q-1)/\vp_\alpha}=d.
\]
The reduction of the twist is $Z^p-Z=d$. It adds
$(0,\ldots,0,d)$ to the Witt vector, replacing $g$ by $f_n$.
Remark~\ref{rem:branch} gives good reduction provided all
branch points remain in $D(0)$ and their number is at most
$M+1$.

Finally, every rotation of the quotient lifts since $P\to P/H_{n-1}$
is surjective. Once the identifications agree on the quotient, two
lifts of $\tau$ differ by an element of $H_{n-1}$. For $m>1$ set
$\sigma_0=\sigma^{p^{n-1}}$. By \eqref{eq:conjugation},
\[
 \sigma_0^i\tau\sigma_0^{-i}=\sigma_0^{(1-\ell)i}\tau.
\]
Since $1-\ell$ is invertible modulo $p$, conjugating by a suitable
$\sigma_0^i$ makes the two lifts agree without changing the quotient.

\section{Extending the lift along a tree of disks}\label{sec:split}

Set $s=n-1$. We call $\chi_s=\chi_-$ the \emph{lower character}
and a character $\chi$ with $p\chi=\chi_s$ an \emph{upper character}.
Write $\delta_s=\delta_{\chi_s}$. By the lower and upper slopes we
mean the slopes of $\delta_s$ and $\delta_\chi$, respectively.
We adapt the construction used by Dang in equal characteristic
\cite[\S1.1, Steps~3--4, and \S5]{DangTowers}. We start at the
disks about the old branch points and work towards the root,
adding the characters where paths meet. On each edge we use
the mixed characteristic method of Obus and Wewers
\cite[\S6]{OW}, which goes back to Green and Matignon
\cite[Part~II, \S5]{GM}.

On each path to an old branch point we stop at the first disk
where $\delta_s$ reaches $b=1/(p-1)$. We call this a
\emph{terminal disk}. We retain the root, the terminal disks
and the disks on which old branch points first have distinct
reductions before depth $b$. We call the latter disks \emph{splits}. We shall see from
Lemma~\ref{lem:old-direction} that every path reaches a terminal
disk and the tree is finite.

Let $m_v$ be the order of the stabilizer of a vertex $v$ in $C_m$.
If $m_v>1$, then $m_v=m$ and we take zero as centre. Otherwise
we choose a centre on one disk in the orbit and translate it by
the tame action. At a terminal disk $v$, \eqref{eq:tree-diff} gives
\[
 \omega=\frac{c\,dt}{D(t)},
\]
where $c\in k^\times$ and $D\in k[t^{m_v}]$ is monic.
The lower slope on the edge ending at $v$ is $d=\deg D-1$.
Every pole of $\omega$ has order at least two, as we shall see
in the proof of Theorem~\ref{thm:treecriterion}.

On an edge of lower slope $d$, let $N$ be the prescribed upper
slope at the \emph{outer endpoint}, the endpoint nearer the root.
The step is \emph{minimal} if $N=pd$ and \emph{strict} if $N>pd$.
At a terminal disk the upper depth is $pb=\alpha$ by
\eqref{eq:rule-cartier}. For a strict step we seek a polynomial
$Q\in k[t^{m_v}]$ and an integer $1\leq j<p$ such that
\begin{equation}\label{eq:terminal}
 \begin{gathered}
 \deg Q=(p-1)d-m_vj,\\
 \C\left(\frac{c^p\,dt}{DQ}\right)
 =\frac{c^p\,dt}{DQ}+\frac{c\,dt}{D}.
 \end{gathered}
\end{equation}
The order at infinity of $c^p\,dt/(DQ)$ is $pd-m_vj-1$,
so the upper left slope is $pd-m_vj$. For a minimal step
we take $j=0$ and the monic solution of
Lemma~\ref{lem:equivariant-critical}.

\begin{theorem}\label{thm:treecriterion}
In the setting of Theorem~\ref{main:new}, suppose that $m=1$, or $M=pa$,
or the old branch points first separate at lower depth strictly less
than $1/(p-1)$. Then, after a finite extension of the coefficient ring,
the prescribed quotient lift extends to a lift with the given last Witt
coordinate.
\end{theorem}

The initial lower slope is $a$, so the third condition says
that the first separation occurs at distance less than $r_c=b/a$
from the root. At equality the initial edge already ends at a
terminal disk. When $m>1$, we shall make the step in the fixed
direction at each split minimal. Thus a strict step can end at
a terminal disk only if $m_v=1$, in which case
Lemma~\ref{lem:free-drop} gives \eqref{eq:terminal} with $j=1$.

\subsection{Isolating the branch points and varying the cover}\label{ss:chart}

At a split we shall isolate the old branch points in each
direction. This may lower the order of the character, but it
preserves the depth and differential on the smaller disks we
need.

\begin{lemma}\label{lem:old-direction}
Let $v$ be a rational closed disk strictly inside the original open disk,
with a coordinate $X$ identifying $v$ with the closed unit disk and
$x=\bar X$. Suppose $0<\delta_s(v)<\alpha$. Let $z$ be a finite direction
containing an old branch point and let $i$ be the least index for which
$\mathcal B_i$ meets this direction.

There is a character of order $p^{s-i+1}$ branched exactly at the old
branch points in the direction $z$, with a Kummer representative regular
and equal to one at infinity. For $i\leq j\leq s$ its quotient of order
$p^{j-i+1}$ has depth $\delta_j(v)$ and differential equal to the
principal part of $\omega_j(v)$ at $z$. On every strictly smaller rational
closed disk in this direction meeting $\mathcal B_j$, the depth and
differential agree with those of the prescribed character of level $j$.
If the smaller disk meets $\mathcal B_i$, its inverse image at every level
is a closed disk.
\end{lemma}

\begin{proof}
Choose integer representatives $e_b$ of the Kummer exponents
of $\chi_s$. Summing over the finite directions $y$ containing
an old branch point, set
\[
 F_y=\prod_{b\mapsto y}(X-X(b))^{e_b}
 \quad\text{and}\quad
 \psi_j=\chi_j-\sum_y\kappa_j(F_y).
\]
Thus $\psi_j$ has no branch point in a finite direction,
and $\kappa_j(F_y)$ can branch only in the direction $y$
and at $X=\infty$.

We claim that each summand of
$\chi_j=\psi_j+\sum_y\kappa_j(F_y)$ has depth at most
$\delta_j(v)$. To apply \eqref{eq:branch-ineq} in a finite
direction take $U=X$, and at infinity take $U=1/X$. Choose
$\epsilon$ of positive valuation so that the pole of
\[
 T'=\frac{\vp_H U}{1+\epsilon U}
\]
is not a branch point of any summand. For $H$ large all branch
points lie in the open unit disk in $T'$, and
$\overline{T'/\vp_H}=\bar U$ at $v$.

At positive depth the differential of $\psi_j$ is therefore
regular at all finite points. That of $\kappa_j(F_y)$ is
regular away from $y$ and infinity, with at most a simple
pole at infinity. Since it has degree $-2$, it has a pole
at $y$. If some $\kappa_j(F_y)$ has maximal positive depth, no
other summand of that depth can cancel this pole. Otherwise
either $\psi_j$ alone has maximal depth or all depths vanish.
The claim follows from the addition rule of Subsection~\ref{sec:diff}.

We next show that $p^s$ divides $E=\sum_{b\mapsto z}e_b$.
Otherwise choose $1\leq j\leq s$ such that $E=p^{j-1}E'$
and $p\nmid E'$. For a point $b_0$ in this direction write
\[
 F_z=(X-X(b_0))^E U_z,
\]
where $U_z(\infty)=1$.
At level $j$ the first factor gives
$\kappa_1((X-X(b_0))^{E'})$, of depth $\alpha$ and differential
$\overline{E'}\,dx/(x-z)$. All branch points of $U_z$ lie in
the direction $z$. Hence at equal depths its differential
cannot cancel the simple pole at infinity, and at unequal
depths the larger survives.
Consequently
\[
 \alpha\leq\delta_{\kappa_j(F_z)}(v)
 \leq\delta_j(v)\leq\delta_s(v)<\alpha,
\]
a contradiction.

Subtracting $E$ from one exponent leaves the character
unchanged and makes the exponents in $z$ \emph{balanced},
i.e., their sum is zero. By the choice of $i$ they are all divisible by $p^{i-1}$
and at least one is not divisible by $p^i$. Set
\[
 G_z=\prod_{b\mapsto z}(X-X(b))^{e_b/p^{i-1}}.
\]
Then $G_z(\infty)=1$ and $\kappa_{s-i+1}(G_z)$ has the asserted
order and branch locus. Its quotient of order $p^{j-i+1}$ is
$\kappa_j(F_z)$ for $i\leq j\leq s$.

Follow the path to any point of $\mathcal B_j$ in the
direction $z$. The initial slope of $\delta_j$ is $u_j>0$.
At positive depth the outgoing slope is the number of
points of $\mathcal B_j$ in the chosen direction minus one,
by \eqref{eq:ord-omega} and \eqref{eq:slopes}. Thus $\delta_j$
is positive and nondecreasing after leaving the root.
At $v$ only $\kappa_j(F_z)$ can contribute the pole of
$\omega_j(v)$ at $z$. This summand thus has depth
$\delta_j(v)$. Its differential is regular away from $z$,
including at infinity, so it equals the principal part of $\omega_j(v)$
at $z$. In particular this principal part has zero residue.

Let $\theta=\chi_j-\kappa_j(F_z)$. It has no branch point
in the direction $z$. Along the path beyond $v$, its outgoing
slope is at most $-1$ wherever its depth is positive, by
\eqref{eq:branch-ineq} and \eqref{eq:slopes}. Hence at a disk
$w$ at distance $h>0$ from $v$ on this path,
\[
 \delta_\theta(w)\leq\max\{0,\delta_j(v)-h\}
 <\delta_j(v)\leq\delta_j(w).
\]
This proves the agreement of depths and differentials on $w$.

If $w$ meets $\mathcal B_i$, the first quotient of the
isolated character has positive depth there. Thus the residue
extensions at all levels are purely inseparable of full degree
by Subsection~\ref{ss:good}. At each level the depths also agree
just to the left of $w$, so the left slope equals the number
of enclosed branch points minus one. Starting with $w$ on
the base, we apply \cite[Corollary~2.20(ii)--(iv)]{Kinks}
successively to obtain a closed disk at every level.
\end{proof}

We now vary the upper character with its $p$-multiple fixed.
The difference of two choices has order dividing $p$. For
instance, if $v(b)=r$ and $v(\epsilon)>r$, moving $b$ to
$b+\epsilon$ preserves its reduction after scaling by $\vp_r$
and gives, for $v(T)<r$,
\[
 \frac{T-b-\epsilon}{T-b}
 =1-\epsilon\sum_{j\geq0}b^jT^{-j-1}.
\]
Moving several points will allow us to prescribe the first
few coefficients. On a given disk we write $m$ for $m_v$,
with $\xi$ and $\zeta$ the corresponding roots of unity.
We call $q>0$ \emph{allowed} if $q\equiv-1\pmod m$ and
\emph{primitive} if also $p\nmid q$. For $m=1$ all positive
degrees are allowed and $\mathcal P$ is the identity.

Let $A$ be a complete Noetherian local $R$-algebra with maximal
ideal $\fr_A$ and residue field $k$. A \emph{section} is a local
$R$-homomorphism $a\colon A\to R'$, where $R'$ is the valuation
ring of a finite extension $K'$ of $K_0$. Fix a section $o$ as
origin. We compare sections over a common finite extension.

Let $Y$ be a coordinate on the disk and let $\alpha-S$,
$0\leq S<\alpha$, be the desired depth. By a \emph{family of
changes at precision $S$} we mean a family of upper characters
and a series
\begin{equation}\label{eq:family}
 \begin{gathered}
 J=1+\vp_S\sum_{q>0}c_qY^{-q},\\
 J(\xi Y)=J(Y)^\xi\quad\text{and}\quad J(o)=1
 \end{gathered}
\end{equation}
with $c_q\in\fr_A$, such that at each section $a$ the upper character
$\chi_a$ satisfies
\[
 \chi_a-\chi_o=\kappa_1(J(a)).
\]
We take this equality in the completions of $K'(Y)$ for the Gauss
valuations with $|Y|\geq1$. At $|Y|=1$ the residue field is
$k(\bar Y)$. We explain below how to interpret the series there.
Thus $J(a)$ is determined only up to $p$th powers. To keep track of
the branch points we use the integer projection of
Subsection~\ref{sec:move}.

The coefficients are \emph{independent below $K$} if
\begin{equation}\label{eq:indep}
 R[[u_q\mid 0<q<K,\ q\equiv-1\pmod m]]\longrightarrow A,\quad
 u_q\longmapsto c_q
\end{equation}
makes $A$ finite free of positive rank over the source. We say
\emph{independent through $K$} if we use $q\leq K$ instead.
We include the allowed multiples of $p$. In particular, we do not require
the equations for the coefficients to have simple roots modulo $\pi$.

We recall a criterion for independence. A Noetherian local
ring is \emph{Artinian} if and only if its maximal ideal is
nilpotent, or equivalently if its dimension is zero. In dimension
$d$, a \emph{system of parameters} consists of $d$ elements of
the maximal ideal generating an ideal with Artinian quotient.
The ring is \emph{Cohen--Macaulay} if one, hence every,
system of parameters is a regular sequence, i.e., each element is
a nonzerodivisor modulo its predecessors
\cite[Tags~00N7 and~02JN]{Stacks}.

Let $a_1,\ldots,a_l\in\fr_A$ be the coefficients in question.
Suppose $A$ is Cohen--Macaulay of dimension $l+1$. Then they are
independent if and only if
\[
 B=A/(\pi,a_1,\ldots,a_l)
\]
is Artinian, or equivalently, if $B_{\rm red}=k$.
Here $B_{\rm red}$ denotes the quotient of $B$ by its nilpotent
elements. Indeed, if $A$ is finite free over $R[[u_1,\ldots,u_l]]$ via
$u_i\mapsto a_i$, then $B$ is finite dimensional over $k$.
Conversely, if $B$ is Artinian, $\pi,a_1,\ldots,a_l$ form a
system of parameters. Lifting a $k$-basis of $B$ gives generators
of $A$ over the power series ring by successive approximation
in powers of $(\pi,a_1,\ldots,a_l)$. The source is regular of
dimension $l+1$ and the closed fibre has dimension zero. Thus
$A$ is flat and hence finite free of rank $\dim_k B>0$
by \cite[Tags~00R4 and~00NZ]{Stacks}.

In our applications $A$ is already finite free of positive rank
over a power series ring in $l$ other variables over $R$. Thus
$\dim A=l+1$ and $\pi$ followed by these variables is a system
of parameters. It is a regular sequence by freeness, so $A$ is
Cohen--Macaulay. To check independence we need only show that
the equations $\bar a_i=0$ in $A/\pi A$
force every element of $\fr_A$ to vanish in $B_{\rm red}$. We may
test this in the algebraic closure of $\Frac(B/\mathfrak p)$
for each prime $\mathfrak p$ of $B$.

To evaluate \eqref{eq:family} at $|Y|=1$, set $Z=Y^{-1}$ and
fix a section $a\colon A\to R'$. For $P,Q\in R'[Z]$
with $Q(0)$ a unit we have
\begin{equation}\label{eq:gauss-norm}
 \|P/Q\|_{\rm Gauss}=\sup_{j\geq0}|[Z^j](P/Q)|.
\end{equation}
Indeed, $\|Q\|_{\rm Gauss}=1$ and multiplication by $Q$ or
its formal inverse does not increase the supremum. The identity
extends to the completion of this ring in the Gauss norm.
Translation by an integral $\widetilde b_i$ replaces $Z$ by
$Z/(1-\widetilde b_i Z)$ and preserves the denominator condition.
If $\|H\|_{\rm Gauss}<1$ in this completion, then
$(1+H)^\beta$ belongs to it for every $\beta\in\Z_p$ by
convergence of the binomial series.

In our families $\mathcal P$ is applied to ratios obtained
by moving a zero or pole within its residue class, or to factors
$1+\vp_s H$ with $s>0$ and $H$ integral at the Gauss valuation.
Thus the formal and integer projections give the same character
by Subsection~\ref{sec:move}. The series converge for $|Y|>1$.
At $|Y|=1$ the $c_q(a)$ lie in the maximal ideal of $R'$, so
their valuations have a common positive lower bound. For
sections $a,b$ over a common finite extension,
\eqref{eq:gauss-norm} gives
\begin{equation}\label{eq:gauss-bounds}
 v_{\rm Gauss}(J(a)-1)>S\quad\text{and}\quad
 v_{\rm Gauss}(J(b)/J(a)-1)>S.
\end{equation}
These inequalities hold after specialization. Over $A$, the
coefficients of $J-1$ need not be divisible by $\pi\vp_S$.

\subsection{Prescribing the depth along an edge}

Let $X$ be a coordinate at the outer endpoint of an edge of
length $L>0$ and set $X_r=X/\vp_r$. The cover may have the
smaller order of Lemma~\ref{lem:old-direction}.

Following Obus and Wewers \cite[Propositions~6.13 and~6.15]{OW}
and Obus \cite[Propositions~7.20--7.22]{Obus}, we choose a
section for which the depth has slope $K$ on the longest
possible interval ending at $L$. If the left endpoint is
positive, we shall extend the interval by varying the coefficients
of $X_L^{-q}$ for $q<K$ to cancel the exact terms there.

\begin{lemma}\label{lem:compact}
Let $K\geq1$ be an integer and let $S\geq0$ and $L>0$ be rational.
For $0\leq r\leq L$, set
\[
 D(r)=\alpha-S-K(L-r)
\]
and assume that $D(0)\geq0$.
Let a family of changes at precision $S$ in $X_L$ have independent
coefficients below $K$, and suppose the character at the origin $o$ has
depth $D(L)$ and left slope $K$ at $L$.

On the closed parameter domains used below suppose the family gives
a finite flat cyclic cover of $p$-power degree of the projective
$X$-line by a smooth proper family of geometrically connected curves.
Assume the quotient by the subgroup of order $p$ is fixed and the
branch locus is finite \'etale over the parameters, with exactly
$K+1$ branch points in the open unit disk in each fibre, all in
$v(X)\geq L$. Suppose the inverse image of $v(X)>r$ is connected for
$0<r<L$. For rational $0<r\leq L$ assume that the residue extension
at $v_r$ is purely inseparable of full degree and that the inverse
image of $v(X)\geq r$ in the fixed quotient is a closed disk.

Let $I=\{q\mid 0<q<K,\ q\equiv-1\pmod m\}$. Suppose that whenever the depth
of a section agrees with $D$ on $[r,L]$ for rational $0<r<L$, its
differential at $r$ in $t=\overline{X_r}$ has the form
\[
 Ct^{-K-1}dt+df,
\]
where $C\in k^\times$ and $f\in\sum_{q\in I}kt^{-q}$.
Then after a finite extension there is a section of depth $D$ on $[0,L]$.
For any $F\in\sum_{q\in I}kt^{-q}$ we may further change this section at
precision $S+KL$ at the outer endpoint, preserving the depth on $[0,L]$.
The change adds $dF$ to the differential if $D(0)>0$ and the
Artin--Schreier class of $F$ to the reduction if $D(0)=0$.
\end{lemma}

\begin{proof}
Write $u_q=c_q$ for $q\in I$. Since the depth at $o$ is
piecewise linear with left slope $K$ at $L$, it agrees with $D$
on $[L-\epsilon,L]$ for some rational $0<\epsilon<L$. Extend
$R$ to contain $\vp_\epsilon$ and set
\[
 A_\epsilon=A\otimes_{R[[u_q\mid q\in I]]}
             R\langle V_q\mid q\in I\rangle,
 \quad u_q\longmapsto\vp_\epsilon V_q.
\]
By independence, the generic fibre is affinoid and maps
finitely, flatly and surjectively to the closed unit polydisk.
Moreover,
\[
 A_\epsilon/\pi A_\epsilon\simeq
 \bigl(A/(\pi,(u_q)_{q\in I})\bigr)\otimes_k k[V_q\mid q\in I].
\]
The first factor is local Artinian, so the image of each
element of $\fr_A$ in $A_\epsilon/\pi A_\epsilon$ is nilpotent.
Thus a point over a finite extension $K'$ of $K_0$ gives a local
section $A\to R'$, where $R'$ is the valuation ring of $K'$.
The origin $o$ lies over $V=0$. By \eqref{eq:gauss-bounds}, all these
sections have the same depth and differential at $L$ as $o$.

For a point $a$ of this affinoid let $\delta_a$ denote its
depth function. Apply Lemma~\ref{lem-prescribed-minimum} to
the reduced affinoid with $r_0=L$ and $r_*=0$. We have
$\delta_a'(r^-)\leq K$ for $0<r\leq L$, and the function
\[
 \lambda(a)=\max\bigl(\{0\}\cup
 \{r\in(0,L]\cap\Q\mid\delta_a'(r^-)<K\}\bigr)
\]
attains its minimum, say $\lambda$. After a finite extension
choose a minimizing point $a$. For $\lambda\leq r\leq L$, we have
\[
 \lambda\leq\lambda(o)\leq L-\epsilon
 \quad\text{and}\quad
 \delta_a(r)=D(r).
\]
For every section $b$ in this domain, $\delta_b-D$ is
nonincreasing and vanishes at $L$. Hence if $\delta_b(r)=D(r)$
at one point, equality holds throughout $[r,L]$.

We now prescribe the change at $r=\lambda$, including the
case $\lambda=0$. Set
\[
 d=L-r\geq\epsilon
 \quad\text{and}\quad \beta=S+Kd=\alpha-D(r).
\]
Given $F=\sum_{q\in I}F_qt^{-q}$, choose lifts $\widehat F_q$
and set
\[
 H=\mathcal P\Bigl(1+\vp_\beta\sum_{q\in I}
                      \widehat F_qX_r^{-q}\Bigr).
\]
We claim that there exists a section $b$ in our domain with
\begin{equation}\label{eq:congruence-J}
 J(b)\equiv J(a)H\pmod{X_L^{-K}}.
\end{equation}
Indeed, $X_r=\vp_dX_L$. Thus for $q\in I$, before projection
the coefficient of $X_L^{-q}$ has valuation at least
\[
 \beta-qd=S+(K-q)d\geq S+\epsilon.
\]
The binomial coefficients are integral, so the projection
preserves the bound $S+\epsilon$ in all positive degrees.
Since $v(u_q(a))\geq\epsilon$, the values defined for $q\in I$ by
\[
 u_q(b)=\vp_{-S}[X_L^{-q}](J(a)H)
\]
have valuation at least $\epsilon$. Thus $V_q=u_q(b)/\vp_\epsilon$
defines a point of the polydisk, which lifts to a section $b$
after a finite extension. Equivariance determines the remaining
coefficients below $K$ by the recursion of Subsection~\ref{sec:move},
proving \eqref{eq:congruence-J}.

The coefficients of $J(b)/J(a)-1$ in $X_L^{-1}$ have
valuation $>S$ by \eqref{eq:gauss-norm} and
\eqref{eq:gauss-bounds}. In $X_r^{-1}$ those of degree
$q\geq K$ therefore have valuation $>S+qd\geq\beta$,
uniformly by discreteness. In the lower degrees we may use
$H$ by \eqref{eq:congruence-J}. The linear term of the
projection preserves each allowed monomial and the nonlinear
terms have valuation at least $2\beta>\beta$. Thus
\begin{equation}\label{eq:linear-part}
 v_r\Bigl(\frac{J(b)}{J(a)}-1\Bigr)\geq\beta
 \quad\text{and}\quad
 \overline{\vp_{-\beta}\Bigl(\frac{J(b)}{J(a)}-1\Bigr)}=F.
\end{equation}

Suppose $\lambda>0$. The differential at $\lambda$ is
$Ct^{-K-1}dt+df$ by hypothesis. Since $0<\beta<\alpha$, taking
$F=-f$ in \eqref{eq:linear-part} adds $-df$ at depth $D(\lambda)$
by Subsection~\ref{sec:diff}. The remaining term $Ct^{-K-1}dt$
is nonzero of order $K-1$ at infinity. Thus
$\delta_b(\lambda)=D(\lambda)$ and the left slope is $K$. By the slope bound
$\delta_b=D$ on $[\lambda,L]$, and by piecewise linearity
also just to the left of $\lambda$, contrary to minimality.

We conclude that $\lambda=0$. Now take $r=0$ and the prescribed
$F$ in \eqref{eq:linear-part}. If $D(0)>0$, the right slope
$K$ gives a pole of order $K+1$ at zero. Adding $dF$ preserves
its leading term. If $D(0)=0$, we have $\beta=\alpha$, so
the reduction changes by the Artin--Schreier class of $F$.
In both cases $\delta_b(0)=D(0)$, whence $\delta_b=D$ on
$[0,L]$ by the slope bound.
\end{proof}

We shall use the section just constructed as the origin for
the next edge. After extending constants assume that $b$ is
defined over $R$ and write
\begin{equation}\label{eq:new-origin}
 J/J(b)=1+\vp_S\sum_{q>0}c'_qX_L^{-q}.
\end{equation}
For $q\in I$, comparing coefficients gives
\[
 c'_q=u_q-u_q(b)-\vp_S\sum_{i=1}^{q-1}c_i(b)c'_{q-i}.
\]
For a degree $i$ which is not allowed, the recursion of
Subsection~\ref{sec:move} determines $c'_i$ integrally from lower
coefficients, since $\xi^{-i}-\xi$ is a unit. As $u_q(b)\in\fr_R$,
this gives a triangular change of variables over $R$ with diagonal
entries $1$. In particular the $c'_q$ remain independent below $K$.

To write the family in the outer coordinate $X$ we make the
base change
\begin{equation}\label{eq:base-change-w}
 A[[w_q\mid q\in I]]/(c'_q-\vp_{(K-q)L}w_q\mid q\in I).
\end{equation}
The resulting ring is finite free of positive rank over
$R[[w_q\mid q\in I]]$. The coefficient of $X^{-q}$ in
\eqref{eq:new-origin} is $\vp_{S+qL}c'_q$, which equals
$\vp_{S+KL}w_q$ for $q\in I$. In the other degrees below $K$,
equivariance again gives divisibility by $\vp_{S+KL}$.
After division of $J/J(b)-1$ by $\vp_{S+KL}$, the coefficients
above degree $K$ vanish modulo $\pi$. The coefficient of
degree $K$ is $c'_K$. It need only be nilpotent modulo $\pi$,
since the reduction of \eqref{eq:base-change-w} is
\[
 \bigl(A/(\pi,(c'_q)_{q\in I})\bigr)[[w_q\mid q\in I]]
\]
and $c'_K$ belongs to the maximal ideal of the local Artinian
coefficient ring. We retain this term in the equations.

\begin{remark}\label{rem:through}
If $K$ is allowed and we have independence through $K$,
we may apply Lemma~\ref{lem:compact} on $u_K=c_K=0$.
Indeed, the restriction is finite free over the remaining
variables, and the proof only uses \eqref{eq:gauss-bounds}
in degree $K$. In the full family the
change of origin \eqref{eq:new-origin} is triangular through
degree $K$.

Suppose we have independence only below $K$, where $K$ is
allowed and $p\mid K$. Since $p\equiv1\pmod m$, $K/p$ is
allowed. Set $Y=X_L$, adjoin a variable $z$ and multiply
$J$ by the $p$th power
\[
 \mathcal P\bigl((1+\vp_{S/p}zY^{-K/p})^p\bigr).
\]
This preserves the character. The mixed terms of the $p$th
power have valuation at least $1+S/p>S$, since $S<\alpha$.
Since $\vp_{S/p}^p=\vp_S$ and $K$ is allowed, reduction modulo
$\pi$ leaves the lower normalized coefficients unchanged and
replaces $\bar c_K$ by $\bar c_K+z^p$. Modulo the lower
coefficients, $\bar c_K$ is nilpotent, so imposing
$\bar c_K+z^p=0$ makes $z$ nilpotent as well. The quotient remains Artinian.
We added one variable and one coefficient, so the criterion
of Subsection~\ref{ss:chart} gives independence through $K$.

Finally suppose we have independence through $K$ and set
$W=S+KL<\alpha$. We want a family at the next split in which
only primitive degrees occur after reduction. For new variables
$u_q$ indexed by the primitive $q\leq K$, set
\begin{equation}\label{eq:next-split}
 H=\mathcal P\Bigl(1+\vp_W
        \sum_{\substack{1\leq q\leq K\\q\ \mathrm{primitive}}}
                         u_qX^{-q}\Bigr).
\end{equation}
For every allowed $q\leq K$ prescribe
$c'_q=\vp_{-S}[X_L^{-q}]H$. These values lie in the maximal
ideal of $R[[u_q]]$ since $W-qL\geq S$ and $H=1$ at $u=0$.
The base change is finite free, and equivariance gives
agreement with $H$ through degree $K$. In $X^{-1}$, the
nonlinear terms of the projection are divisible by
$\pi\vp_W$ since $W>0$. For $q>K$ the factor
$\vp_{S+qL}=\vp_W\vp_{(q-K)L}$ gives the same divisibility.
Thus in every degree we have
\[
 J/J(b)\equiv1+\vp_W
       \sum_{\substack{1\leq q\leq K\\q\ \mathrm{primitive}}}
         u_qX^{-q}\pmod{\pi\vp_W}.
\]
We use this congruence in Lemma~\ref{lem:combine}.
\end{remark}

\subsection{Terminal disks and splits}

To apply Lemma~\ref{lem:compact} we vary the new branch points
at a terminal disk and combine the resulting families at a split.

Let $p^l$ be the order of the isolated lower character at a
terminal disk. Its Kummer exponents are balanced. We first
lift them modulo $p^{l+1}$ without adding any branch points.
For $m>1$, lift one exponent on each orbit and extend by the
tame character. As in \eqref{eq:chi0-eigen}, the sum on each
orbit vanishes modulo $p^{l+1}$, so we may choose integer
representatives with sum zero. For $m=1$, we obtain sum zero
by adjusting one lift by a multiple of $p^l$. In either
case the upper character is unramified at infinity.

The first quotient has positive depth. Hence after extending
constants the residue extension is purely inseparable of full
degree, as in Subsection~\ref{ss:good}. The lower depth is $1/(p-1)$,
so \cite[Theorem~4.3(iii)(d)]{Wewers} gives upper depth $\alpha$
and a differential $W$ satisfying $\C(W)=W+\omega$.
By \eqref{eq:branch-ineq}, $W$ is regular away from the old
directions, including at infinity.

\begin{lemma}\label{lem:terminal-chart}
Let $m\mid p-1$, allowing $m=1$, and write $\omega=c\,dx/D$ with
$c\in k^\times$, $D\in k[x^m]$ monic of degree $d+1>1$ with roots in the
old directions. Suppose an initial lift supported on the old branch points
has depth $\alpha$ and differential $W$, regular off these directions,
with $\tau^*W=\zeta W$ and $\mathcal CW=W+\omega$.

For a minimal step take $j=0$ and the monic solution $Q$ of
Lemma~\ref{lem:equivariant-critical}. For a strict step take a solution
$(j,Q)$ of \eqref{eq:terminal}. Set $K=pd-mj$ and $h=(K-d)/m$. By a twist
of order dividing $p$ we can realize the differential $\Omega=c^p\,dx/(DQ)$,
adding $h$ free orbits of branch points. About the lift so obtained there
is a family of changes at precision $S=0$ with independent coefficients
below $K$.
\end{lemma}

\begin{proof}
The Cartier equations give $\C(\Omega-W)=\Omega-W$. Thus
$\Omega-W$ has only simple poles with residues $r_b\in\Fp$
by Subsection~\ref{sec:diff}. Since both forms are regular at infinity,
\[
 \Omega-W=\sum_b r_b\frac{dx}{x-b}
 \quad\text{and}\quad \sum_b r_b=0.
\]
Indeed, subtracting the sum leaves a regular differential
on $\PP^1_k$.

As in the proof of Lemma~\ref{lem:equivariant-critical},
the roots of $Q$ are simple and disjoint from those of $D$.
Each gives a nonzero residue of $\Omega-W$, since $W$ is
regular there. For $m>1$, a root at zero of a polynomial in
$x^m$ would be multiple. Thus the $K-d$ roots of $Q$ form
$h$ free orbits.

For each $b$ with $r_b\ne0$ choose a lift $a_b$, using an
old branch point whenever $D(b)=0$. We choose the lifts by
orbits, since $\tau^*(\Omega-W)=\zeta(\Omega-W)$ gives
$r_{\zeta b}=\zeta r_b$, hence $r_0=0$ if $m>1$. Choose integer
lifts $\widetilde r_b$ of the residues with sum zero. In a
coordinate $Y$ with $\bar Y=x$, set
\[
 G=\prod_b(Y-a_b)^{\widetilde r_b}.
\]
Then $d\overline G/\overline G=\Omega-W$. For $e\in\Z$ reducing
to $\zeta$, the order of $G(\xi Y)/G(Y)^e$ at $a_b$ is
$\widetilde r_{\zeta b}-e\widetilde r_b\equiv0\pmod p$.
Thus \eqref{eq:G-weight} holds after extending constants.
Twisting by $\kappa_1(G)$ gives differential $\Omega\ne0$ at
depth $\alpha$. Each old point remains ramified since the
quotient is unchanged.

It remains to vary the new points. Set $X=1/Y$, choose one
lift $a_i$ of a root of $Q$ in each orbit and let
$\widetilde r_i$ lift its residue $r_i$. Move $a_i$ to
$a_i+u_i$ and move its translates accordingly. For each
allowed $\ell>0$ with $p\ell<K$ adjoin a variable $z_\ell$.
We take
\begin{equation}\label{eq:J-terminal}
 J=\mathcal P\Bigl(
 \prod_{i=1}^h\Bigl(\frac{1-(a_i+u_i)X}{1-a_iX}\Bigr)^{m\widetilde r_i}
 \bigl(1+\sum_\ell z_\ell X^\ell\bigr)^p\Bigr).
\end{equation}
Here the tame generator sends $X$ to $\xi^{-1}X$. The factor
$m$ cancels $1/m$ in the projection at each representative,
and the factor involving the $z_\ell$ is a $p$th power.
Thus $J$ represents the change of character and its positive
coefficients belong to $(u_i,z_\ell)$.

We verify independence below $K$. Since $0\leq j<p$,
\[
 p(d-m)<K\leq pd.
\]
Both $d$ and $K$ are allowed. The allowed multiples of $p$
below $K$ are precisely the $p\ell$ for allowed $0<\ell<d$.
The number of remaining allowed degrees below $K$ is
$(K-d)/m=h$. Thus we have as many variables as coefficients.

By the criterion of Subsection~\ref{ss:chart} it suffices to
show that the quotient of $R[[u_i,z_\ell]]$ by $\pi$ and the
allowed coefficients below $K$ is Artinian. Denote this quotient
by $B$. For each prime $\mathfrak p$ of $B$, let $k'$ be an
algebraic closure of $\Frac(B/\mathfrak p)$. We shall show that
all the $u_i$ and $z_\ell$ vanish in $k'$.

Write $J$ also for its image in $k'[[x^{-1}]]$, where $x=\bar Y$.
By the recursion of Subsection~\ref{sec:move}, $J\equiv1\bmod x^{-K}$,
so $dJ/J$ has order at least $K-1$ at infinity. Set $b_i=\bar a_i$
and $b_i'=b_i+u_i$. Taking the logarithmic derivative over $k'$
in \eqref{eq:J-terminal} kills the $p$th power and gives
\[
 \frac{dJ}{J}=\sum_{i=1}^h\sum_{\nu=0}^{m-1}\zeta^\nu r_i
 \Bigl(\frac{dx}{x-\zeta^\nu b_i'}-
       \frac{dx}{x-\zeta^\nu b_i}\Bigr).
\]
Indeed the translate at $\zeta^\nu b_i$ has projection
exponent reducing to $\zeta^\nu/m$.

Consequently $\Omega_*=\Omega+dJ/J$ has the new poles at the
moved points with their original residues. The moved points
remain distinct and disjoint from the roots of $D$, since
the corresponding differences are units in the local ring.
Set
\[
 Q_*=\prod_{i=1}^h\prod_{\nu=0}^{m-1}
                  (x-\zeta^\nu b_i')\in k'[x^m].
\]
The denominator $DQ_*$ has degree $K+1$, while
$\ord_\infty\Omega_*\geq K-1$. Hence the numerator is
constant. It is nonzero since the moved residues are nonzero
if $h>0$, and $\Omega_*=\Omega$ otherwise. Scaling $Q_*$ gives
$\Omega_*=c^p\,dx/(DQ')$ with $Q'\in k'[x^m]$.
Since $\C(dJ/J)=dJ/J$, we have
$\C(\Omega_*)=\Omega_*+\omega$.

To see that the moved roots are in $k$, write
$Q'+c^{p-1}=\sum_{i=0}^h v_i x^{mi}$. By \eqref{eq:phi-eq}, for $0\leq i\leq h$ we have
\[
 v_i^p=[x^{pmi+p-1}](DQ')^{p-1}.
\]
These equations include the leading coefficient. Each right
side has total degree at most $p-1$ in the $v_i$. Replacing
$v_i^p$ by this expression lowers total degree, so the
$k$-algebra generated by the $v_i$ is spanned by the finitely
many monomials with all exponents less than $p$. Since $k$
is algebraically closed, all $v_i$ and all roots of $Q'$
belong to $k$. Thus $u_i=b_i'-b_i\in k$. As $u_i$ lies in
the maximal ideal of $B/\mathfrak p$ and every nonzero
element of $k$ is a unit there, $u_i=0$.

Now take the $\ell$ in increasing order. Once the earlier
variables vanish, the coefficient of $x^{-p\ell}$ in $J$ is
$z_\ell^p$ since $p\ell$ is allowed. Hence $z_\ell=0$ for
every $\ell$. The quotient has only its maximal ideal as a
prime, so it is Artinian. This proves independence.
\end{proof}

At a split we control the coefficients of the principal parts
in each direction. We shall choose the pole orders so that we
can prescribe instead the coefficients at infinity.

Let $b_i$ be the distinct poles of the lower differential
$c\,dx/D$ at the split. Write
\[
 D=\prod_i(x-b_i)^{d_i+1}
 \quad\text{and}\quad B=\prod_i(x-b_i)^{k_i},
\]
where $d_i\geq0$, $0\leq k_i<p$ and both divisors are invariant
under $x\mapsto\zeta x$. Suppose $\deg D=d+1$,
$\deg B=p-1+t$ with $0\leq t<p$, and $A=[x^{p-1}]B\ne0$.
Set
\begin{equation}\label{eq:F-N}
 \begin{gathered}
 F=\frac{D^p}{B}=\prod_i(x-b_i)^{N_i+1},\\
 N_i=pd_i+p-1-k_i\quad\text{and}\quad K=\deg F-1=pd-t>0.
 \end{gathered}
\end{equation}
We shall choose $B$ explicitly in the proof of
Theorem~\ref{thm:treecriterion}.

\begin{lemma}\label{lem:combine}
Let $0<S<\alpha$ and choose scales with $\vp_{S/p}^p=\vp_S$. Choose
lifts $\widetilde b_i$ compatible with the tame action and set
$Y_i=X-\widetilde b_i$. Take one representative of each orbit. For a free
orbit set $I_i=\{j\mid 1\leq j\leq N_i,\ p\nmid j\}$, and at a fixed centre
with $m>1$ restrict to the allowed degrees. For each representative let
$C_i$ be a complete local $R$-algebra with residue field $k$, finite free
of positive rank over $R[[u_{ij}\mid j\in I_i]]$, and suppose we have
\[
 V_i=1+\vp_S\sum_{j\in I_i}u_{ij}Y_i^{-j}+E_i,
\]
where $E_i\in\pi\vp_SY_i^{-1}C_i[[Y_i^{-1}]]$.
Let $m_i$ be the size of the orbit of $b_i$. Form the completed tensor
product of the $C_i$ over $R$ and adjoin variables $z_\ell$ for the
allowed $\ell>0$ with $p\ell<K$. Over the resulting ring set
\[
 J=\prod_i\mathcal P(V_i^{m_i})\cdot
 \mathcal P\Bigl(\Bigl(1+\vp_{S/p}\sum_\ell z_\ell X^{-\ell}\Bigr)^p\Bigr),
\]
the product over the representatives. Then $J=1+\vp_S\sum_{q>0}c_qX^{-q}$
with integral $c_q$, and the enlarged ring is finite free of positive rank
over the power series ring in the $c_q$ for all allowed $0<q<K$.
\end{lemma}

\begin{proof}
We first work over $k$ and include all the poles. Consider
the linear map
\[
 f=\sum_i\sum_{\substack{1\leq j\leq N_i\\p\nmid j}}
      a_{ij}(x-b_i)^{-j}
 \longmapsto \bigl([x^{-q}]f\bigr)_{0<q<K,\ p\nmid q}.
\]
Since $\lfloor N_i/p\rfloor=d_i$ and
$\lfloor(K-1)/p\rfloor=d-1$, the dimensions agree. Indeed,
\[
 \sum_i(N_i-d_i)=\deg F-\deg D=K-d=(K-1)-(d-1).
\]

If $f$ is in the kernel, only powers of $x^{-p}$ occur
below degree $K$ in $x^{-1}$. Thus $df/dx=O(x^{-K-1})$,
so $F\,df/dx$ is regular at infinity. At $b_i$ the zero of
$F$ of order $N_i+1$ cancels any pole of $df/dx$. Hence
$F\,df/dx$ is constant, say $\lambda$. Since $\deg B<2p-1$, we obtain
\[
 df=\lambda\frac{B\,dx}{D^p}
 \quad\text{and}\quad
 0=\C(df)=(\lambda A)^{1/p}\frac{dx}{D}.
\]
As $A\ne0$, we have $\lambda=0$. Comparing principal parts
in $df=0$ gives $a_{ij}=0$ since $p\nmid j$. This proves
bijectivity.

The map commutes with $x\mapsto\zeta x$. On the
$\zeta$-eigenspace the principal part at a free representative
determines its translates. At a fixed centre and at infinity
only allowed degrees occur. Restriction therefore gives an
isomorphism from the space with coordinates indexed by the
$I_i$ to the primitive coefficients below $K$.

Denote the enlarged ring by $A'$. Since each $C_i$ is finite
free of positive rank over its parameter ring, tensoring bases
and adjoining the $z_\ell$ shows that $A'$ is finite free of
positive rank over $R[[u_{ij},z_\ell]]$. Expand $J$ using
$Y_i^{-1}=X^{-1}/(1-\widetilde b_iX^{-1})$. All coefficients
are integral. The products of two terms divisible by $\vp_S$
and the mixed terms of the $p$th power are divisible by
$\pi\vp_S$, since $2S>S$ and $1+S/p>S$. Consequently $J-1$
is divisible by $\vp_S$. In $(A'/\pi A')[[x^{-1}]]$ we have
\[
 \overline{\frac{J-1}{\vp_S}}=
 f(x)+\sum_\ell z_\ell^p x^{-p\ell},
\]
where $f$ is the eigenfunction with representative coefficients
$\bar u_{ij}$. Indeed, on a free orbit the factor $m_i=m$
cancels $1/m$ in the projection. At a fixed centre the linear
part of the projection fixes every allowed term.

Setting $\bar c_q=0$ for primitive $q<K$ gives $\bar u_{ij}=0$
by the isomorphism over $k$. The remaining equations
$\bar c_{p\ell}=0$ give $z_\ell^p=0$. The quotient is therefore
finite over $k[[z_\ell]]/(z_\ell^p\mid p\ell<K)$, hence Artinian.
There are as many $u_{ij}$ as primitive
degrees below $K$, and $p\equiv1\pmod m$ gives one $z_\ell$
per allowed multiple of $p$ below $K$. Thus the criterion of
Subsection~\ref{ss:chart} applies. For $p\nmid K$ this argument
gives no independent coefficient of degree $K$.
\end{proof}

We next add $M-K$ branch points at an intermediate radius.
The smaller disk supplies the coefficients below degree $K$.
To vary the coefficient of degree $M$, we dilate the new
centres together while keeping the coefficient of degree $K$
fixed.

\begin{lemma}\label{lem:hub-chart}
With the notation of Lemma~\ref{lem:hub}, we have
\[
 K=pa-mj,\quad M=pa+me,\quad B=j+e
 \quad\text{and}\quad E=B-l-1.
\]
Let $\Delta>0$ and $0\leq S<s=S+K\Delta<\alpha$. After a finite
extension we may assume that the elements $\vp_r$ used below lie
in the coefficient field. In the coordinate $Y$ let
\[
 J_0(Y)=1+\vp_S\sum_{q>0}c_qY^{-q}
 \quad\text{and}\quad J_0(\xi Y)=J_0(Y)^\xi
\]
be a family of changes over $A$ with $c_q\in\fr_A$ and independent
coefficients below $K$ as in Subsection~\ref{ss:chart}.

Set $U=\vp_\Delta Y$. By varying the auxiliary factor \eqref{eq:Gh},
dilating its centres and adjoining a projected $p$th power, we obtain a
series $J=1+\sum_{q>0}b_qU^{-q}$ over an extension $A'$ of $A$.
For $q>0$, we have
\[
 s_q=\min\{S+q\Delta,s\}
 \quad\text{and}\quad b_q\in\vp_{s_q}A'.
\]
Then $A'$ is finite free of positive rank over the power series ring in
$b_q/\vp_{s_q}$ for all allowed $0<q\leq M$.

Let $h>0$, $W=s+Mh\leq\alpha$ and $X=\vp_hU$. There is a base change
to a ring $A''$, finite free of positive rank over the power series ring
in the variables $u_q$ below, such that
\[
 J-1-\vp_W\sum_{\substack{0<q\leq M,\ q\ {\rm allowed}\\p\nmid q}}u_qX^{-q}
 \in\pi\vp_WX^{-1}A''[[X^{-1}]].
\]
At every section of $A''$ the Gauss valuation of $J-1$ in $U$ is
strictly greater than $s$.
\end{lemma}

\begin{proof}
Let $y$ denote the $E$ parameter increments of Lemma~\ref{lem:hub}
and $\widehat A_y$ the sum of the lifted principal parts at the
representatives. To vary the coefficient of degree $M$ while fixing
that of degree $K$, we use the dilation
\[
 [U^{-q}]\bigl(u^{-K}\widehat A_y(U/u)\bigr)
 =u^{q-K}[U^{-q}]\widehat A_y(U).
\]
Adjoin $z_\ell$ for each allowed $\ell$ with $K\leq p\ell<M$.
Over $A'=A[[y,u-1,z]]$ set
\begin{equation}\label{eq:J-hub}
 \begin{aligned}
 H&=1+\vp_{s/p}\sum_{\substack{K\leq p\ell<M\\\ell\ {\rm allowed}}}z_\ell U^{-\ell},\\
 J&=J_0(U/\vp_\Delta)\,
 \mathcal P\Bigl(\Bigl(\frac{1+\vp_su^{-K}\widehat A_y(U/u)}
 {1+\vp_s\widehat A_0(U)}\Bigr)^mH^p\Bigr).
 \end{aligned}
\end{equation}
The ratio is $1$ at $y=0$, $u=1$, and the mixed terms of $H^p$
have valuation at least $1+s/p>s$. Thus the projected factor has
all its nonconstant coefficients in $\vp_s\fr_{A'}$. Since
$[U^{-q}]J_0(U/\vp_\Delta)=\vp_{S+q\Delta}c_q$, we obtain
$b'_q=b_q/\vp_{s_q}\in\fr_{A'}$.

We apply the criterion of Subsection~\ref{ss:chart}. Since $A$ is
finite free over a power series ring, $A'$ is Cohen--Macaulay.
We have added $E+1$ variables $y,u-1$ for the primitive degrees
in $[K,M]$ and one $z_\ell$ for each allowed multiple of $p$ in
this interval. Thus it suffices to show that
\[
 A'/(\pi,b'_q\mid 0<q\leq M,\ q\ {\rm allowed})
\]
is Artinian. We work in its reduction. For $q<K$ we have $S+q\Delta<s$,
so $b'_q\equiv c_q\bmod\pi$. By independence below $K$, the
quotient of $A$ by $\pi$ and these allowed $c_q$ is local
Artinian. Its image is therefore $k$. In particular $c_K=0$.

Let $P_{{\rm aux},y}$ be the sum of the principal parts over $k$ at all
nonzero poles, obtained from the representatives by symmetry. Set
$P_q(y)=[t^{-q}]P_{{\rm aux},y}$ at infinity. For each allowed $q$ in
$[K,M]$ we obtain
\[
 0=u^{q-K}P_q(y)-P_q(0)+
 \begin{cases}
 z_{q/p}^p&\text{if }p\mid q,\\
 0&\text{if }p\nmid q.
 \end{cases}
\]
Indeed, after division by $\vp_s$ the contribution of $J_0-1$
is $c_K=0$ in degree $K$ and vanishes modulo $\pi$ above $K$.
Products of $J_0-1$ with nonconstant terms of the projected
factor vanish since $S+\Delta>0$. As $s>0$, only the linear
part of the projection remains. The exponent $m$ cancels the
factor $1/m$ for the principal parts, and $H^p$ contributes the $p$th powers of the $z_\ell$.

Write $P=P_0+P_{{\rm aux},0}$ as in Subsection~\ref{sec:move}. Since
$P_0$ has degree $K$ in $t^{-1}$ and $dP$ has leading term
$CD(0)t^{-M-1}dt$ at infinity, we have $P_q(0)=0$ for
$K<q<M$ with $p\nmid q$ and
\[
 P_M(0)=-CD(0)/M\ne0.
\]
Thus the equations for $q\in\mathcal I$ reduce to $P_q(y)=P_q(0)$,
since $u$ is a unit and the dilation fixes degree $K$.
By Lemma~\ref{lem:hub} the linear terms of these differences form
a basis of $(y)/(y)^2$. Hence the differences generate $(y)$ in
$k[[y]]$ by Nakayama's lemma. This gives $y=0$, so the equation
at $M$ becomes $u^{M-K}=u^{mB}=1$. To include the case $p\mid B$,
write $mB=p^\nu b$ with $p\nmid b$. Then
\[
 u^{mB}-1=(u-1)^{p^\nu}(1+u+\cdots+u^{b-1})^{p^\nu}.
\]
The sum in the second factor reduces to $b\ne0$ at $u=1$.
Thus $u=1$ in the reduced quotient. The remaining equations give
$z_\ell^p=0$, hence $z_\ell=0$. This proves the claim.

For the base change set
\[
 H_X=\mathcal P\Bigl(1+\vp_W
       \sum_{\substack{0<q\leq M,\ q\ {\rm allowed}\\p\nmid q}}
            u_qX^{-q}\Bigr).
\]
Since $U^{-q}=\vp_{qh}X^{-q}$, for every allowed $q\leq M$ prescribe
\[
 b'_q\longmapsto\frac{[X^{-q}]H_X}{\vp_{s_q+qh}}.
\]
These values are integral since $s_q+qh\leq W$ and vanish when
all the $u_q$ vanish. Thus the base change $A''$ is finite
free of positive rank over $R[[u_q]]$. In the remaining degrees
through $M$ the recursion of Subsection~\ref{sec:move} gives agreement
with $H_X$. Since $W>0$, only the linear part of the projection
contributes modulo $\pi\vp_W$. For $q>M$ we have $s_q+qh=s+qh>W$,
proving the congruence.

For $q<K$ we now have $b_q\in\vp_{W-qh}A''$ with $W-qh>s$, while for
$q\geq K$ we have $b_q\in\vp_s\fr_{A''}$. At a section these bounds
are uniform by discreteness. Since $\Delta>0$, the series
$J_0(U/\vp_\Delta)$ converges on $|U|=1$. The strict bound follows
from \eqref{eq:gauss-norm}.
\end{proof}

\subsection{Induction on the number of splits}\label{ss:induction}

At each split we shall choose a differential whose principal parts
give the required differentials on the outgoing edges. We shall
then add the corresponding characters and extend the sum towards
the root.

\begin{proof}[Proof of Theorem~\ref{thm:treecriterion}]
First we show that the tree is finite. At lower depth in
$(0,1/(p-1)]$, the exponents in each occupied direction sum to
zero modulo the order of the prescribed character, by
Lemma~\ref{lem:old-direction}. Hence each such direction contains
at least two old branch points. By \eqref{eq:ord-omega} the
outgoing slope is at least one. Since the initial slope is $a>0$,
each path reaches a terminal disk at a finite radius, and no pole
there is simple. There are only finitely many splits since the set
of old branch points is finite.

We use the prescribed lower character on the initial edge. At each
split we apply Lemma~\ref{lem:old-direction} to the original cover
in each outgoing direction. This agrees with successive isolation.
Indeed, for nested sets of old points $\mathcal D'\subset\mathcal D$
with first levels $i'\geq i$, the exponent at $b\in\mathcal D'$
satisfies
\[
 \frac{e_b/p^{i-1}}{p^{i'-i}}=\frac{e_b}{p^{i'-1}}.
\]
Balancing on $\mathcal D$ changes the result only by a multiple of
the order on $\mathcal D'$. Thus only the original cover needs to
have good reduction.

Fix an edge of length $L>0$ with stabilizer of order $m$ and
corresponding roots of unity $\xi,\zeta$. Choose a coordinate $X$
at the outer endpoint with the selected direction at zero and
inner disk $v(X)\geq L$. For $m>1$ we centre at zero. On a free
orbit we choose one centre and translate it by the tame action.
Any translation on the initial edge has positive valuation and
preserves the marked coordinate on reduction.

Let $d+1$ be the number of old points in this direction. By good
reduction and Lemma~\ref{lem:old-direction}, the lower depth for
$0\leq r\leq L$ is
\[
 \delta(r)=\beta+dr,
\]
where $0\leq\beta<\beta+dL\leq 1/(p-1)$.
We have $\beta=0$ precisely on the initial edge. Otherwise the lower
differential at $r=0$ is the principal part in the chosen direction.
For $0<r<L$ it is a monomial since all $d+1$ points reduce to zero.
At $L$, let $d_i+1$ count the old points reducing to $b_i$ in
$x=\overline{X/\vp_L}$. By \eqref{eq:tree-diff},
\begin{equation}\label{eq:lower-monomial}
 \omega=\frac{c\,dx}{D(x)},\quad
 D(x)=\prod_i(x-b_i)^{d_i+1}\in k[x^m],
\end{equation}
where $d_i\geq1$.
In particular, $\deg D=d+1$ and $d$ is allowed.

At the outer endpoint we prescribe upper depth $p\beta$ and right
slope $N=pd$ or $N=pd+me$ with $e>0$ and $p\nmid e$. For $m>1$
we require every strict step to end at a split. On the initial
edge $d=a$ and $N=M$, so the hypotheses give this condition.
For $\beta=0$ we prescribe the given Witt character of last jump
$N$. For $\beta>0$ we prescribe a principal part $\Psi$ at zero of
order $N+1$ and residue zero satisfying
\[
 \C(\Psi)=\omega_{\rm lower}(0)
 \quad\text{and}\quad \tau^*\Psi=\zeta\Psi,
\]
where $\omega_{\rm lower}(0)$ is the lower differential at this
endpoint. It suffices to do so at one representative of each orbit.

We argue by induction on the number of remaining splits. We seek
a balanced upper character with the prescribed data and $p$-multiple,
having $N+1$ branch points in this direction. Each old inertia
order must increase by a factor of $p$, and each new point must
have inertia order $p$. For $\beta>0$ we also require a family as
in Lemma~\ref{lem:combine} at precision $\alpha-p\beta$. Its ring
must be finite free of positive rank over the power series ring
in one variable for each primitive $q\leq N$.

Let $\epsilon=0$ in a minimal step and $\epsilon=1$ in a strict
step. Set
\[
 S=\alpha-p(\beta+dL)\quad\text{and}\quad K=pd-m\epsilon.
\]
At $L$ we seek depth $\alpha-S$, left slope $K$, and $K+1$ branch
points in the inner disk. We also need independent coefficients below
$K$ at precision $S$.

If $S=0$, the disk is terminal. In a minimal step we take the monic
solution of Lemma~\ref{lem:equivariant-critical}. In a strict step we
have $m=1$ by our requirement on the edge, so
Lemma~\ref{lem:free-drop} gives \eqref{eq:terminal} with $j=1$.
Lemma~\ref{lem:terminal-chart} now gives the character and the family.

Suppose $S>0$, so the inner disk is a split. We shall take
$t=m\epsilon$ in \eqref{eq:F-N}. The degree of $B$ determines
the left slope, and its multiplicities determine the slopes in
the outgoing directions. We need $[x^{p-1}]B\ne0$ to obtain
Cartier image $\omega$. If $m>1$ we also require a minimal step
in the fixed direction.

For $m=1$ take two distinct poles $b_1,b_2$
and set $B=(x-b_1)^{p-1}(x-b_2)^\epsilon$. For $m>1$ choose a nonzero
orbit of poles $x^m=u$, set $r_0=(p-1)/m$ and take
\[
 B(x)=\begin{cases}
 x^{p-1}(x^m-u)^\epsilon&\text{if }D(0)=0,\\
 (x^m-u)^{r_0+\epsilon}&\text{if }D(0)\ne0 .
 \end{cases}
\]
Thus $B$ is invariant of degree $p-1+t$, and its multiplicities $k_i$
at the poles satisfy $0\leq k_i\leq p-1$. Set $A=[x^{p-1}]B$. If
$\epsilon=0$ then $A=1$. If $\epsilon=1$ the three choices give
$b_1-b_2$, $-u$ and $-(r_0+1)u$, respectively. Each is nonzero since
$b_1\ne b_2$, $u\ne0$ and $r_0+1\leq p-1$.

Set
\[
 \Omega=\frac{c^pB(x)}{A D(x)^p}\,dx .
\]
Since $\deg B<2p-1$, we have $\C(B\,dx)=A^{1/p}dx$. Thus
$\C(\Omega)=c\,dx/D=\omega$. Invariance of $B$ and $D$ gives
$\tau^*\Omega=\zeta\Omega$. By \eqref{eq:F-N} we have
\[
 \ord_\infty\Omega=K-1
 \quad\text{and}\quad
 -\ord_{b_i}\Omega-1=N_i=pd_i+p-1-k_i.
\]
Thus $N_i=pd_i$ or $N_i>pd_i$ with $p\nmid N_i$.
By Lemma~\ref{lem:old-direction} the principal part of $\omega$
at $b_i$ is the differential of the isolated character and has
zero residue. Since Cartier commutes with taking principal parts
and takes $p$th roots of residues, the principal part of $\Omega$
at $b_i$ has zero residue and the required Cartier image. Also,
some iterate of Cartier kills $\omega$, since Cartier lowers pole
orders greater than one.

Suppose $m>1$. Every nonzero direction and all its descendants have
trivial stabilizer. If zero is occupied, write $D=x^{d_0+1}D_*$, where
$D_*(0)\ne0$. Then $d_0\equiv-1\pmod m$ and $(B/x^{p-1})(0)=A$.
Hence the leading term of $\Omega$ at zero is
\begin{equation}\label{eq:leading-zero}
 (c/D_*(0))^px^{-pd_0-1}dx .
\end{equation}
Thus $N_0=pd_0$, so the fixed direction gives a minimal step.

Apply the induction hypothesis with the principal part of $\Omega$
at one representative of each orbit. On a free orbit we send each
point to its $\xi^j$-translate and multiply its exponent by $\xi^j$
modulo the order. Since $\tau^*\Omega=\zeta\Omega$, this gives the
required principal parts at the translates.

The sum of these $\Q/\Z$-valued characters is balanced and has the
required inertia orders. By compatibility of isolation, its
$p$-multiple has the same exponents as the lower character. Any
constant discrepancy becomes a power after a finite extension.
The summands have depth $\alpha-S$ and their differentials sum to
$\Omega$, since they give its principal parts and $\PP^1_k$ has no
nonzero regular differential. Thus the depth remains $\alpha-S$
by \cite[Proposition~6.20]{Obus}, the left slope is $K$ and the
number of branch points is
\[
 \sum_i(N_i+1)=p\deg D-\deg B=K+1 .
\]
For each representative the induction hypothesis gives a family
at precision $\alpha-p(\beta+dL)=S$. Taking the product in
Lemma~\ref{lem:combine} gives independent coefficients below $K$
at this precision.

We verify the geometric hypotheses of Lemma~\ref{lem:compact} for
all the intervals below. Since we took the first level meeting
this direction and there is no intervening split, the disk
$v(X)\geq L$ contains a branch point of the first quotient of the
lower character. It has full inertia in every upper cover. Thus the
inverse image of $v(X)>r$ is connected for $0<r<L$, since every
component maps onto the disk.

For rational $0<r\leq L$ the first quotient has positive depth and
the inverse image of $v(X)\geq r$ in the lower cover is a closed
disk, including at $r=L$. On the initial edge
this follows from good reduction, as explained after
Lemma~\ref{lem-prescribed-minimum}. On the other edges we use
Lemma~\ref{lem:old-direction}, which also gives positive depth
for the first quotient at $r=0$. Thus the residue extension is purely inseparable
of full degree at these radii by Subsection~\ref{ss:good}.

Over each affinoid of Lemma~\ref{lem:compact} the branch divisor
is finite \'etale with constant inertia orders. Distinct directions
at a split stay disjoint. On a terminal disk the moving points
have distinct reductions away from the old ones. For the factor
\eqref{eq:Gh} the calculation in Subsection~\ref{sec:move} applies
at every section, since the parameters vary in the maximal ideal.
Thus its zeros and poles stay disjoint and the zeros of
$1+\vp_s\widehat A(U)$ remain simple.

For the cyclic cover algebra over a field, see Esnault and Viehweg
\cite[\S3, (3.5)--(3.11)]{EV}. We verify the construction over
our varying base. Let $D'$ be the order of the upper character.
Let $F_0$ represent the fixed quotient and $G$ the twist of order
dividing $p$. Using the rational factors with integer exponents,
write
\[
 y^{D'}=F_0G^{D'/p}=F
 \quad\text{and}\quad \Delta_F=\operatorname{div}(F).
\]
By balancing and removing $D'$th powers we may take $\Delta_F$
supported on disjoint finite \'etale divisors. On the relative
projective line take the algebra
\[
 \bigoplus_{i=0}^{D'-1}
       \mathcal O(\lfloor i\Delta_F/D'\rfloor)y^i.
\]
It is locally free and is \'etale off $\Delta_F$. Near a branch
section write $F=t^aV$ with $V$ a unit. Since $D'$ is invertible
on the base, we may absorb a $D'$th root of $V$ into $y$ \'etale
locally. Write $a=gb$, $D'=ge$ with $(b,e)=1$. The relation
$(y^e/t^b)^g=1$ splits the algebra into $g$ factors. In the
factor $y^e/t^b=\eta^e$ for a root of unity $\eta$, write
$t=z^e$ and $y=\eta z^b$. The basis elements indexed by $0\leq i<e$
\[
 t^{-\lfloor ib/e\rfloor}y^i=\eta^i z^{ib-e\lfloor ib/e\rfloor}
\]
give $1,z,\ldots,z^{e-1}$ up to units and permutation, since
$ib-e\lfloor ib/e\rfloor$ runs through the residues modulo $e$.
Thus $z$ is a relative parameter in each factor, proving smoothness.
The construction commutes with base change. Finiteness over the
projective line gives properness, and full inertia gives geometrically
connected fibres.

The subgroup of order $p$ fixes precisely the sum of the summands
indexed by multiples of $p$. With $w=y^p/G$ we have $w^{D'/p}=F_0$
and
\[
 \Bigl\lfloor\frac{pi\Delta_F}{D'}\Bigr\rfloor
 =\Bigl\lfloor\frac{i\operatorname{div}(F_0)}{D'/p}\Bigr\rfloor
       +i\operatorname{div}(G).
\]
Thus the quotient is the fixed cover. This verifies the hypotheses
on the relative cover in \cite[Corollary~5.3(ii)]{Kinks}. We take
the minimum on the reduced affinoid and retain the full algebra when
prescribing coefficients.

For the remaining hypothesis of Lemma~\ref{lem:compact}, suppose
that a section has the prescribed depth of slope $H$ from an
interior radius $r$ to the inner endpoint. In $t=\overline{X/\vp_r}$
the right slope gives a pole of order $H+1$ at zero. All branch
points reduce to zero, so the differential is regular elsewhere
by \eqref{eq:branch-ineq}. For inversion at infinity we may first
translate the origin away from the branch points by an element
of arbitrarily large valuation. The same argument applies at an
outer endpoint of positive depth. Indeed, replacing $X$ by $\vp_\rho X$
with $\rho>0$ places this endpoint at radius $\rho$ without changing the
reduced coordinate or the slopes.

Suppose Cartier kills the differential or its leading term alone
gives its Cartier image. As in \cite[Lemma~7.19]{Obus}, we may
write the differential as
\[
 Ct^{-H-1}dt+df,
\]
where $C\in k^\times$ and
$f\in\sum_{\substack{0<q<H\\q\ {\rm allowed}}}kt^{-q}$.
Indeed, after subtracting the leading term, the coefficient of
$t^{-q-1}dt$ vanishes if $p\mid q$ by \eqref{eq:cartier-monomial}.
Every remaining term $a_qt^{-q-1}dt$ integrates to
$-(a_q/q)t^{-q}$, and equivariance makes $q$ allowed.

For a minimal step $N=K=pd$. Since $d$ is allowed,
Remark~\ref{rem:through} gives independence through $K$ by adjoining
a $p$th power. At the desired depth $p(\beta+dr)<\alpha$ for
$0<r<L$, the Cartier image is the
lower monomial of pole order $d+1$ by \eqref{eq:rule-cartier}.
Only the term of pole order $pd+1$ contributes to it. Applying
Lemma~\ref{lem:compact} on $c_K=0$ gives depth $p(\beta+dr)$ on $[0,L]$.

Suppose $N=pd+me>pd$, so $j=(pd-K)/m=1$. We shall add $N-K$
branch points where the line of slope $K$ through $(L,\alpha-S)$
meets the line of slope $N$ through $(0,p\beta)$. At the radius
$h$ of intersection we have $(N-K)h=(pd-K)L$, so we set
\[
 h=\frac{jL}{j+e},\quad \Delta=L-h
 \quad\text{and}\quad s=S+K\Delta .
\]
Then $0<h<L$, $0<s<\alpha$ and $\alpha-s=p\beta+Nh$.
We first use the coordinate $U=X/\vp_h$ on $[h,L]$. For $h\leq r<L$,
\[
 \alpha-S-K(L-r)-p(\beta+dr)=mj(L-r)>0 .
\]
The desired depth is also less than $\alpha$, so Cartier kills the
differential by \eqref{eq:rule-cartier}. Lemma~\ref{lem:compact}
gives this depth on $[h,L]$.

At $h$ the differential is exact with a single pole at zero and
leading term $Ct^{-K-1}dt$ in $t=\bar U$. Given $\gamma\in k^\times$,
apply Lemma~\ref{lem:hub} with $a=d$, $M=N$ and this $C$, scaling the
roots of the auxiliary polynomial $D$ so that $CD(0)=\gamma$.
For the principal part $P_0$ of $P$ at zero, $dP_0$ has the same
leading term. Thus the difference has a primitive in allowed inverse
degrees below $K$. By Lemma~\ref{lem:compact} we may prescribe $dP_0$
at $h$. Taking this section as origin in \eqref{eq:new-origin}
preserves independence below $K$ at $L$.

Adjoining the factor \eqref{eq:Gh} at $h$ adds $N-K$ branch points and
contributes $dP_{\rm aux}$ to the differential. Thus we have $N+1$
branch points in $v(X)\geq h$, and at $h$ the differential is
$\eta=dP_0+dP_{\rm aux}$. Its leading term at infinity is
$\gamma t^{-N-1}dt$, so the left slope is $N$.

We now need all the allowed coefficients through $N$ at the same
precision $s$. Apply Lemma~\ref{lem:hub-chart} with $Y=X/\vp_L$
and $M=N$. Since $s_q\leq s$, for each allowed $0<q\leq N$ we may
make the base change
\[
 b_q/\vp_{s_q}\longmapsto\vp_{s-s_q}u_q .
\]
The resulting algebra is finite free of positive rank over
$R[[u_q]]$, with $b_q=\vp_su_q$ in the allowed degrees through
$N$. In the other degrees $b_q/\vp_s$ belongs to the maximal
ideal by the recursion of Subsection~\ref{sec:move} below $N$ and
by \eqref{eq:J-hub} above $N$. Thus we have independence through
$N$ at precision $s$, and every section preserves $\eta$ at $h$
by \eqref{eq:gauss-bounds}. Since
\[
 p(\beta+dr)<p\beta+Nr<\alpha
\]
for $0<r\leq h$, Cartier again kills the differential at the prescribed depth.
Applying Lemma~\ref{lem:compact} on $u_N=0$ gives depth $p\beta+Nr$
on $[0,h]$.

It remains to prescribe the outer data. Let $\beta>0$. At $r=0$
the upper differential has only one pole, of order $N+1$ at zero.
At depth $p\beta<\alpha$ its Cartier image is $\omega_{\rm lower}(0)$.
For $N=pd$ this forces its leading coefficient to be that of $\Psi$.

For $N>pd$ take $\gamma$ equal to the leading coefficient of $\Psi$.
We show that the character $\chi_\gamma$ constructed above gives
this same coefficient at $r=0$. As in Lemma~\ref{lem:leader}, set
\[
 b=-\gamma/N,\quad
 \theta=\kappa_1(1+\vp_{\alpha-p\beta}\widehat bX^{-N})
 \quad\text{and}\quad \psi=\chi_\gamma-\theta,
\]
where $\widehat b$ lifts $b$. Then $p\psi=p\chi_\gamma$. Since
\[
 \vp_{\alpha-p\beta}X^{-N}
 =\vp_{\alpha-p\beta-Nr}(X/\vp_r)^{-N}
 \quad\text{and}\quad 0<p\beta+Nr<\alpha
\]
on $[0,h]$, the character $\theta$ has depth $p\beta+Nr$ and
differential
\[
 d(bt^{-N})=\gamma t^{-N-1}dt,
\]
where $t=\overline{X/\vp_r}$.
At $h$ the leading terms at infinity cancel. Hence
$\delta_\psi(h)\leq p\beta+Nh$. If equality holds, the difference
of the differentials is nonzero of order greater than $N-1$ at
infinity, so $\delta_\psi'(h^-)>N$ by \eqref{eq:slopes}.

If the leading terms at zero did not cancel at $r=0$, we would
have $\delta_\psi(0)=p\beta$ and $\delta_\psi'(0^+)=N$. All branch
points of $\psi$ lie in $v(X)\geq h$, since the zeros of the
function defining $\theta$ have valuation $(\alpha-p\beta)/N>h$.
As in Lemma~\ref{lem:leader}, at positive depth for $0<r<h$ we have
\[
 \delta_\psi'(r^+)-\delta_\psi'(r^-)
 =\sum_{z\in k^\times}\ord_z\omega_\psi(r)\geq0 .
\]
Thus the slope cannot fall below $N$ while the depth is positive.
Since $\delta_\psi(0)=p\beta>0$, we have $\delta_\psi(r)\geq p\beta+Nr$
on $[0,h]$. The upper bound at $h$ forces equality throughout,
contrary to $\delta_\psi'(h^-)>N$. Hence the leading coefficient
at $r=0$ is $\gamma$.

In both cases the leading terms agree and Cartier kills the
difference. Hence $\Psi$ differs from our differential by $df$
with $f$ a sum of allowed inverse powers below $N$.
Lemma~\ref{lem:compact} gives $\Psi$ without changing the depth.
We take this section as origin in the full family. By
\eqref{eq:new-origin} and Remark~\ref{rem:through} the coefficients
are still independent through $N$, at $L$ in the minimal case and
at $h$ in the strict case. The precision at the outer endpoint is
\[
 \alpha-p\beta=
 \begin{cases}
 S+NL&\text{if }N=pd,\\
 s+Nh&\text{if }N>pd.
 \end{cases}
\]
Thus \eqref{eq:next-split} gives the family of Lemma~\ref{lem:combine}.
Its ring is finite free of positive rank over the power series ring
in the primitive parameters. This completes the induction for $\beta>0$.

Finally let $\beta=0$. At the root the depth is zero and the right
slope is $N$. The reduction has full order since its $p$-multiple is
the prescribed lower character on reduction. There are $N+1$ branch
points with the prescribed inertia orders. Hence the cover has good
reduction by \cite[Proposition~6.18]{Obus} and Remark~\ref{rem:branch}.
Let $g$ be the standard last Witt coordinate of this reduction.
If $N>pd$,
take $\gamma=-N[x^{-N}]f_n$. Lemma~\ref{lem:leader} with $M=N$ and
$r_h=h$ gives $[x^{-N}]g=[x^{-N}]f_n$. If $N=pd$, neither standard
coordinate has a term of degree $N$. Thus $f_n-g$ is a sum of allowed
inverse powers below $N$. Applying Lemma~\ref{lem:compact} at precision
$\alpha$ adds its Artin--Schreier class to the reduction. This gives
the prescribed Witt character with the marked quotient and tame action
as in Subsection~\ref{sec:realize}.
\end{proof}

\section{Counting lifts by varying the last coefficient}\label{sec:count}

Suppose that $1<m\mid p-1$, $a=u_{n-1}\equiv-1\pmod m$ and that the
$a+1$ old branch points lie in $D[r_c]$, where $r_c=1/((p-1)a)$.
We shall extend the given lift when the last jump is
\[
 M=pa+me,
\]
where $0\leq e<p$.
Fix a lift for $e=0$ as in Theorem~\ref{thm:treecriterion}.
Keeping its Kummer exponents at the old points, we shall determine
the $M-a$ new points by prescribing the last Witt coordinate.

For fixed $M$ the number of solutions, counted with multiplicity,
is independent of the last coordinate giving this jump. To prove
positivity for $e>0$, we vary the coefficient of degree $M$.
Setting one orbit representative equal to zero relates the count
to that for $M-m$. Grouping the solutions by the number of
representatives of least valuation gives a second way to compute
the valuation of the norm of their product. Comparing the two
expressions gives the recurrence of Lemma~\ref{lem:rec}.

\subsection{The fixed character and the coefficient equations}

Set
\[
 \alpha=\frac{p}{p-1}=pa r_c
 \quad\text{and}\quad A=\frac{(p-1)a}{m}.
\]
Let $\chi_*$ be the character of the lift just chosen. Thus
$p\chi_*=\chi_-$ and $\chi_*$ has good reduction with last jump $pa$.
By Subsection~\ref{ss:good}, $\delta_{\chi_-}(r)=ar$ on $[0,r_c]$.
For any $\chi$ with $p\chi=\chi_-$, \eqref{eq:rule-cartier} and
continuity give, for $0\leq r\leq r_c$,
\begin{equation}\label{eq:depth-bound}
 pa r\leq\delta_\chi(r)\leq\alpha
 \quad\text{and}\quad \delta_\chi(r_c)=\alpha.
\end{equation}
If $r>0$ and both inequalities are strict, then
$\C(\omega_\chi(r))=0$, so $\omega_\chi(r)$ is exact
\cite[Theorem~2.9(3)(b)]{Dang}.

We claim that all $pa-a=mA$ new branch points of $\chi_*$ have
valuation $r_c$. The $pa+1$ branch points bound the right slope
by $pa$. Since $\delta_{\chi_*}(0)=0$, equality holds in the
lower bound of \eqref{eq:depth-bound} throughout $[0,r_c]$.
By \eqref{eq:ord-omega} all $pa+1$ points have valuation at least
$r_c$, and for $0\leq r\leq r_c$ we have
\[
 \delta_{\chi_*}(r)=pa r.
\]
For $0<r<r_c$, we have
\[
 \omega_{\chi_*}(r)=c_r\frac{dt}{t^{pa+1}},
\]
where $c_r\ne0$.

The $mA$ new points form free tame orbits, since only zero
can have orbit size less than $m$. Suppose one orbit has
valuation greater than $r_c$. Subtract the character of order $p$
represented by $\prod_b(1-b/T)^{h_b}$, where $b$ runs over this
orbit and the $h_b$ cancel the ramification there. The exponents
are proportional modulo $p$ to the $m$th roots of unity, so
$\sum_b h_b\equiv0\pmod p$ and no branch point is introduced at zero.
The product reduces to one at $r_c$, so the character subtracted
has depth less than $\alpha$ there. Thus $\omega_{\chi_*}(r_c)$
is unchanged. Its order at infinity is $pa-1$ by the left slope
in \eqref{eq:slopes}. Its finite poles therefore have total order
at least $pa+1$, contrary to \eqref{eq:branch-ineq} since fewer
than $pa+1$ branch points remain.

We use the variable $X=1/T$. For a rational radius $d$ set
\[
 Y=\vp_d X,\quad t=\overline{T/\vp_d}
 \quad\text{and}\quad y=\bar Y=1/t.
\]
We extend the coefficient field when necessary and denote its
valuation ring and maximal ideal by $\mathcal O$ and $\fr$,
respectively. Write $[X^q]F$ for the coefficient of $X^q$ in $F$.
Since $[Y^q]F=\vp_{-qd}[X^q]F$, we have $F\in\mathcal O[[Y]]$
if and only if
\[
 v([X^q]F)\geq qd
\]
for all $q$.
We take $v(0)=+\infty$. If $F$ is integral in $\vp_dX$, it
converges for $v_r$ whenever $0\leq r<d$, since then
$v_r(([X^q]F)X^q)\geq q(d-r)$.

For a series $F$ with constant term one, the map
\[
 \mathcal P(F)=\prod_{j=0}^{m-1}F(\xi^{-j}X)^{\xi^{-j}/m}
\]
of Subsection~\ref{sec:move} is a projection onto the \emph{equivariant}
series, i.e., those satisfying $F(\xi^{-1}X)=F(X)^\xi$. Call $q>0$
\emph{allowed} if $q\equiv-1\pmod m$ and \emph{primitive} if in
addition $p\nmid q$. The coefficient of $[X^q]F$ in
$[X^q]\mathcal P(F)$ is
\begin{equation}\label{eq:projection-coeff}
 \frac1m\sum_{j=0}^{m-1}\xi^{-j(q+1)}
 =\begin{cases}1&\text{if }q\text{ is allowed},\\
                 0&\text{otherwise}.\end{cases}
\end{equation}
Every other term is a product of at least two lower coefficients
times an element of $\Z_p$. Since $\mathcal P(F)=F$ for equivariant
$F$, its allowed coefficients determine the rest.

For rational $F$ with $F(0)=1$ in the variable $X$, let
$\kappa_1(\mathcal P(F))$ denote the character of $\mathcal P_{\Z}(F)$.
We choose the integer exponents to sum to zero, as $m>1$. If
$v_d(F-1)>0$, the binomial product defining $\mathcal P(F)$
converges in the completed Gauss field and differs from
$\mathcal P_{\Z}(F)$ by a $p$th power. Otherwise we use
$\mathcal P(F)$ only as a formal series.

There are $n_e=(M-a)/m=A+e$ orbits of new branch points to
choose. For $e\geq1$ set $N=M-m$. For each orbit choose a
representative $b_i$ and a weight $r_i\in\mathbb F_p^\times$.
Write $\mathbf r=(r_1,\ldots,r_{n_e})$ and use the same letters
for the lifts of the weights to $\{1,\ldots,p-1\}$. Set
\[
 G=\mathcal P\Bigl(\prod_{i=1}^{n_e}(1-b_i X)^{r_i}\Bigr).
\]
For $b_i\ne0$ the $i$th factor contributes the exponent
$\xi^jr_i/m$ modulo $p$ at $\xi^j b_i$. Taking the $A$ new orbits
of $\chi_*$ with weights giving their exponents, we obtain a
product $G_*$. Set
\[
 \chi_{\rm base}=\chi_*-\kappa_1(G_*)
 \quad\text{and}\quad
 \chi=\chi_{\rm base}+\kappa_1(G)=\chi_*+\kappa_1(G/G_*).
\]
Thus $\chi_{\rm base}$ has precisely the old branch points with
the exponents of $\chi_*$, and $p\chi=\chi_-$. In our equations we
allow orbits to coincide and representatives to vanish. A zero
representative contributes the factor one, and the integer exponents
on each nonzero orbit sum to zero. In particular,
\[
 \#\mathcal B(\chi)\leq a+1+mn_e=M+1.
\]

We specify the change in the last Witt coordinate by an equivariant
series $U$ with constant term one, called the \emph{target}.
At the root we take
\[
 U=\mathcal P(1+\vp_\alpha F)
 \quad\text{and}\quad
 F=\sum_{\substack{q\leq M\\q\ {\rm primitive}}}u_qX^q,
\]
where $u_q\in\mathcal O$.
By \eqref{eq:projection-coeff},
$\overline{\vp_{-\alpha}(U-1)}=\bar F$. Thus $\kappa_1(U)$ adds
the Artin--Schreier class of $\bar F$ to the last Witt coordinate.
It suffices to find the $b_i$ of positive valuation and an
equivariant series $B$ with constant term one, convergent at the
root, such that
\begin{equation}\label{eq:target-condition}
 v_0\Bigl(\frac{G}{G_*B^pU}-1\Bigr)>\alpha.
\end{equation}
Indeed, the quotient is then a $p$th power in the completed Gauss
field by the binomial expansion.

We shall use the primitive coefficients through degree $M$ to
determine the $b_i$. Since $p\equiv1\pmod m$, the other allowed
degrees are $pi$ with $i$ allowed. These give equations for $B$,
some of which we need beyond degree $M$. Indeed,
\[
 [X^{pi}]B^p=([X^i]B)^p+pR_i,
\]
where $R_i$ is an integral polynomial in the coefficients of $B$
through degree $pi$. Thus each time we use a bound on $B^p$ to
improve a bound on $B$, we divide the range of degrees by $p$.

We choose this range once for all $0\leq e<p$, since we shall
compare systems obtained by deleting representatives. Set
\[
 M_{\max}=pa+m(p-1),\quad
 \sigma=\frac{\min\{1,mr_c\}}{40pM_{\max}}
 \quad\text{and}\quad \rho=\sigma/10.
\]
Let $k_0$ be the least positive integer with
$p^{-k_0}/(p-1)<pa\rho$, and set
\[
 L=p^{k_0}M_{\max}+p\lceil\alpha/\rho\rceil
 \quad\text{and}\quad J=\lfloor L/p\rfloor.
\]
We shall use the inequalities
\begin{equation}\label{eq:L-bounds}
 20pM\sigma<\min\{1,mr_c\},\quad L>p\alpha/\rho
 \quad\text{and}\quad L/p^{k_0}\geq M.
\end{equation}

For each allowed $i\leq J$ introduce a variable $z_i$. Set
\[
 B=B(z)=\mathcal P\Bigl(1+\sum_{\substack{i\leq J\\i\ {\rm allowed}}}z_iX^i\Bigr)
 \quad\text{and}\quad W=\frac{G}{G_*B^pU}.
\]
On the closed polydisk given by $v(b_i)\geq\rho$ and
$v(z_j)\geq j\rho$ we impose the equations
\begin{equation}\label{eq:count-rows}
 \begin{aligned}
 {}[X^q](W-1)&=0,\\
 {}[X^{pi}](W-1)&=0.
 \end{aligned}
\end{equation}
The first equation is imposed for each primitive $q\leq M$
and the second for each allowed $i\leq J$.
We call the first set of equations the \emph{primitive equations}.
Since $a\leq\lfloor M/p\rfloor<a+m$, their number is
\[
 \frac{M+1}{m}-\frac{a+1}{m}=n_e.
\]
The second set has one equation for each $z_i$. Thus we have as
many equations as unknowns. They are polynomial in the variables
and finitely many coefficients of $U$. For the targets at the root,
Lemma~\ref{lem:recognize} shows that \eqref{eq:count-rows} implies
\eqref{eq:target-condition}.

When rotating representatives we may have to divide $G$ by $D^p$.
To keep $W$ fixed we then divide $B$ by $D$. Suppose $D$ is
equivariant with constant term one and integral in $\vp_dX$ for
some $d\geq\rho$. Write
\begin{equation}\label{eq:count-gauge}
 B(z_{\rm old})/D=B(z)E,
\end{equation}
where $E=1+O(X^{J+1})$.
For allowed $i\leq J$, \eqref{eq:projection-coeff} gives $[X^i]B(z)$
as $z_i$ plus an integral polynomial in the preceding variables.
Matching these coefficients gives a triangular change of variables
with diagonal entries one. Equivariance gives agreement in every
degree through $J$. For $\rho\leq r\leq d$, the same argument in
$\vp_rX$ with variables $z_i/\vp_{ir}$ shows that the change and
its inverse preserve $v(z_i)\geq ir$. On these balls $E$ is
equivariant and integral in $\vp_rX$. We retain $E$ in the
equations in degrees divisible by $p$.

For a finite fibre let $Q$ be its coordinate algebra over an
algebraic closure $\Omega$ of the field of definition. Its
\emph{length} is
\[
 \dim_\Omega Q=\sum_x\dim_\Omega Q_x,
\]
where $x$ runs over the geometric solutions. We count a subset
by the corresponding partial sum. In a finite flat family over
a connected base the length is constant, since it equals the
rank of the finite locally free algebra.

We call \eqref{eq:count-rows} the \emph{unit system} at $e$ if
\[
 U=\begin{cases}
 1&\text{if }e=0,\\
 \mathcal P(1+\vp_\alpha X^M)&\text{if }e>0.
 \end{cases}
\]
For each ordered list of weights $\mathbf r$, let $\ell_e(\mathbf r)$
be the length of this system. Its finiteness will follow from
Lemma~\ref{lem:gap}. Set
\begin{equation}\label{eq:Ce}
 C_e=\frac{1}{n_e!\,m^{n_e}}
       \sum_{\mathbf r\in(\mathbb F_p^\times)^{n_e}}\ell_e(\mathbf r).
\end{equation}
When the orbits are distinct and nonzero, there are $n_e!$ ways to
order them and $m$ choices of a representative in each. For any
target or part of a fibre we define the \emph{normalized length}
by the same sum over the weight lists divided by $n_e!\,m^{n_e}$,
even when some orbits coincide.

For $1\leq e<p$ and $v(\gamma)\geq m\sigma$ we call
\eqref{eq:count-rows} with target
\begin{equation}\label{eq:deforming}
 U_\gamma=\mathcal P\Bigl(1+\vp_\alpha
                 \bigl(\epsilon_eX^N+\gamma X^M\bigr)\Bigr),
 \quad \epsilon_e=\begin{cases}0&\text{if }e=1,\\1&\text{if }e>1\end{cases}
\end{equation}
the \emph{deforming system}. At $\gamma=0$ the target is the unit
target at $e-1$. If we impose $b_i=0$, one factor of $G$ disappears
and the equation in degree $M$ determines $\gamma$. We shall compare
the remaining equations with the unit system at $e-1$.

For the second count we take $v(\gamma)=md$, where
$\sigma\leq d\leq2\sigma$. Before projection we have
\[
 \vp_\alpha(\epsilon_eX^N+\gamma X^M)
 =\vp_{\alpha-Nd}\bigl(\epsilon_eY^N+(\gamma/\vp_{md})Y^M\bigr).
\]
The coefficient of $Y^M$ has valuation $\alpha-Nd$, so we shall
compare differentials at depth $Nd$. Let $H$ be the number of
representatives of valuation $d$. We shall see that all
others have valuation greater than $d$ and that, if $H>0$, these
$H$ orbits reduce to a single orbit. Removing them leaves $n_f$
representatives and the primitive equations through $K=M-mH$,
where $f=e-H$.

\subsection{Comparison of coefficients, finiteness and the gap lemma}

If $v(b_i)=d$, the expansion of $(1-b_iX)^{-1}$ in $Y=\vp_dX$
is integral but does not converge on $|Y|=1$. We shall recover
the differential of the rational character at $d$ from formal
coefficients at $Y=0$. At the root we use the slope bound to
deduce \eqref{eq:target-condition}.

\begin{lemma}\label{lem:recognize}
Let $\rho>0$ be rational and $k_0,L,P$ be any positive integers with
\[
 \frac{p^{-k_0}}{p-1}<pa\rho,\quad L>p\alpha/\rho
 \quad\text{and}\quad p^{k_0}P\leq L.
\]
For equivariant formal series $B,U$ with constant term one, set
\[
 \theta=\kappa_1(G/G_*)
 \quad\text{and}\quad W=\frac{G}{G_*B^pU}.
\]
Here $B$ need not be of the form $B(z)$.

Let $d>0$ be a rational radius at which the representatives of
$G$ and $G_*$ have valuation at least $d$. Set $Y=\vp_dX$ and
$y=\bar Y=1/t$. Suppose $s$ is rational, $0<s\leq\alpha-pa\rho$ and
$\delta_\theta(d)\leq\alpha-s$. Let $\omega$ denote the differential
of $\theta$ at depth $\alpha-s$, zero if $\delta_\theta(d)<\alpha-s$.
Suppose $B,U\in1+Y\mathcal O[[Y]]$ and that
\[
 \begin{aligned}
 v([Y^q]U)&\geq s,\\
 v([Y^{pi}]W)&\geq s.
 \end{aligned}
\]
Here the first inequality holds for all $q>0$ and the second
for all allowed $i$ with $pi\leq L$.
Then $v([Y^q]W)\geq s$ for $1\leq q\leq P$. In the expansion at
$y=0$, for every primitive $q\leq P$ we have
\begin{equation}\label{eq:recognize}
 [y^{q-1}dy]\omega=q\,\overline{\vp_{-s}[Y^q](W+U)}.
\end{equation}

At the root suppose instead that the representatives have valuation
at least $\rho$ and that $G,G_*,B,U$ are integral in $\vp_\rho X$.
Assume $\chi_*+\theta$ has at most $P+1$ branch points and
$\delta_{\chi_*+\kappa_1(U)}(r)\leq Pr$ for all sufficiently small
$r>0$. Suppose that
\[
 \begin{aligned}
 v([X^q]W)&>\alpha,\\
 v([X^{pi}]W)&>\alpha,
 \end{aligned}
\]
where the first inequality holds for all primitive $q\leq P$
and the second for all allowed $i$ with $pi\leq L$.
Then $v_0(W-1)>\alpha$. In particular $\chi_*+\theta$ and
$\chi_*+\kappa_1(U)$ agree at the root.

The depth bound at small $r$ holds if $P\geq pa$ and
$U=\mathcal P(1+\vp_\alpha F)$ with $F\in\mathcal O[X]$,
$\deg F\leq P$ and $F(0)=0$. It also holds if we change $U$ by
a series of valuation $>\alpha$ at the root whose coefficient of
$X^i$ has valuation at least $i\rho$.
\end{lemma}

\begin{proof}
Suppose first that $d>0$. We shall construct equivariant series
$F,V\in1+Y\mathcal O[[Y]]$ such that
\begin{equation}\label{eq:factorization}
 \frac{G}{G_*}=F^pV,\quad V-1\in\vp_sY\mathcal O[[Y]]
 \quad\text{and}\quad
 \mathrm d\overline{\vp_{-s}(V-1)}=\omega,
\end{equation}
where we expand at $y=0$. We shall then compare $F$ with $B$.

Let $D$ be the rational product representing $\theta$, formed
with integer exponents. It is a quotient of polynomials in
$\mathcal O[Y]$ with constant terms one. We work with fractions
of integral polynomials whose denominators have unit constant
term. For such a fraction $v_d$ is the infimum of the valuations
of its coefficients at zero, since both the denominator and its
formal inverse are integral.

Since $\delta_\theta(d)<\alpha$, Subsection~\ref{sec:diff} gives
$\overline D\in k(y)^p$. Its $p$th root is regular at zero and
has value one there. Lift its numerator and denominator with
constant terms one. Dividing $D$ by the $p$th power of their
quotient gives $D'$ with $D'(0)=1$ and $v_d(D'-1)>0$.

Suppose $v_d(D'-1)\geq u$ with $0<u<s$. We shall raise this
bound to $w=\min\{s,1+u/p\}$ by dividing by a $p$th power.
For finitely many $b\in[u,w)$ and integral fractions $h_b$
vanishing at zero, we have
\begin{equation}\label{eq:congruence-p}
 \Bigl(1+\sum_b\vp_{b/p}h_b\Bigr)^p
 \equiv1+\sum_b\vp_bh_b^p\pmod{\vp_w}.
\end{equation}
Indeed, each mixed term has valuation at least $1+u/p$.
Starting with the empty sum, set
\[
 R=D'-1-\sum_{b'}\vp_{b'}h_{b'}^p.
\]
If $b=v_d(R)<w$, then \eqref{eq:congruence-p} gives
\[
 \overline{\vp_{-b}R}=
 \overline{\vp_{-b}\left(
 \frac{D'}{(1+\sum_{b'}\vp_{b'/p}h_{b'})^p}-1\right)}.
\]
The quotient represents $\theta$, and
$\delta_\theta(d)\leq\alpha-s<\alpha-b$. Thus the reduction
has zero differential and is a $p$th power in $k(y)$. Lift its
root to a fraction $h_b$ vanishing at zero. Subtracting
$\vp_bh_b^p$ from $R$ strictly increases $v_d(R)$.

For this step fix a discretely valued field of definition of $D'$
with uniformizer $\pi$. In each subtraction use $\pi^{b/v(\pi)}$
in place of $\vp_b$. This changes the reduction by a nonzero
scalar, which has a $p$th root in $k$. Thus we can lift each
$h_b$ over the fixed field. Since $v_d(R)$ increases in a
discrete group, we reach $v_d(R)\geq w$ after finitely many
subtractions. Only now do we adjoin $\pi^{1/p}$ and divide $D'$
by the left side of \eqref{eq:congruence-p}, using the corresponding
$p$th roots. This gives the bound $w$.
Repeating gives the bound $s$ in finitely many steps, since the
iterates of $u\mapsto1+u/p$ increase to $\alpha>s$.

We now have $D=F_0^pV_0$ with $F_0(0)=V_0(0)=1$ and
$v_d(V_0-1)\geq s$. The Kummer formula gives
$\mathrm d\overline{\vp_{-s}(V_0-1)}=\omega$. Set $V=\mathcal P(V_0)$.
Only the linear terms of the projection contribute to
$\overline{\vp_{-s}(V-1)}$. Its differential is again $\omega$,
since $\omega$ transforms by the tame character of $\theta$
\cite[Lemma~6.21]{Obus}. If $h_j\equiv\xi^{-j}/m\pmod p$ are the
integer exponents of $\mathcal P_{\Z}$, equivariance gives
\[
 \mathcal P(D)=(G/G_*)^{\sum_{j=0}^{m-1}\xi^jh_j}
              =(G/G_*)^{1+p\lambda},
\]
where $\lambda\in\Z_p$.
Thus $F=\mathcal P(F_0)/(G/G_*)^\lambda$ gives
\eqref{eq:factorization}.

Set $I=F/B$. Since $I^p=WU/V$ and $U/V\equiv1\bmod\vp_s$, we have
$v([Y^{pi}]I^p)\geq s$ for every allowed $i$ with $pi\leq L$.
Define
\begin{equation}\label{eq:tj}
 t_0=0
 \quad\text{and}\quad t_{j+1}=\frac{\min\{s,1+t_j\}}p.
\end{equation}
We claim that for $1\leq i\leq L/p^j$ we have
\[
 v([Y^i]I)\geq t_j.
\]
This holds for $j=0$ by integrality. Suppose it holds for $j$,
and let $i\leq L/p^{j+1}$ be allowed. Each mixed term in
$[Y^{pi}]I^p$ is divisible by $p$ and involves a coefficient
of positive degree at most $L/p^j$. Hence
\[
 p\,v([Y^i]I)\geq\min\{s,1+t_j\}=pt_{j+1}.
\]
For the other $i$ the bound follows in increasing order from
$I=\mathcal P(I)$ and \eqref{eq:projection-coeff}.

By \eqref{eq:tj},
\[
 t_{k_0}=\min\left\{\frac{s}{p},\frac{1-p^{-k_0}}{p-1}\right\}>s-1,
\]
since $s<\alpha$ and $p^{-k_0}/(p-1)<pa\rho\leq\alpha-s$.
As $P\leq L/p^{k_0}$, the mixed terms of $I^p$ through degree
$P$ have valuation at least $1+t_{k_0}>s$. For $0<pi\leq P$
we have $i\leq L/p^{k_0+1}$, so the pure power $([Y^i]I)^p$
has valuation at least $pt_{k_0+1}=s$. Thus
$W=I^pV/U$ gives $v([Y^q]W)\geq s$ for $1\leq q\leq P$.
In primitive degrees there is no pure power. Products of positive
degree terms of $W$ and $U$ have valuation at least $2s$ through
degree $P$. Thus for every primitive $q\leq P$, the identity
$WU=I^pV$ gives
\[
 \overline{\vp_{-s}[Y^q](W+U)}=\overline{\vp_{-s}[Y^q]V}.
\]
Now \eqref{eq:recognize} follows from \eqref{eq:factorization}.

At the root suppose $b=v_0(W-1)\leq\alpha$. Since
$v([X^i]W)\geq i\rho$, we have $b>0$ and
$\overline{\vp_{-b}(W-1)}$ is a nonzero polynomial of degree
$q\leq\alpha/\rho<L$. Only the linear terms of $\mathcal P(W)=W$
survive at this precision. By \eqref{eq:projection-coeff} all
degrees in the polynomial are allowed. The hypotheses exclude
every allowed multiple of $p$ through $L$ and every primitive
degree through $P$. Thus $q>P$ and $p\nmid q$.

For small $r>0$ the term of degree $q$ alone has least valuation
$b-qr$ in $W-1$. Indeed, for $r<\rho/2$ the term of degree $i$
has valuation at least $i\rho/2$, so we need only compare finitely
many terms. Of those of valuation $b$ at the root, the one of
highest degree decreases fastest. Its reduction after division by
$\vp_{b-qr}$ is a nonzero multiple of $t^{-q}$. Since
$0<b-qr<\alpha$ and $p\nmid q$, the Kummer formula gives
\[
 \delta_{\kappa_1(W)}(r)=\alpha-b+qr>Pr.
\]
At these radii the series converge and
$\chi_*+\theta=\chi_*+\kappa_1(U)+\kappa_1(W)$. By hypothesis
the first two summands together have depth at most $Pr$.
Hence $\delta_{\chi_*+\theta}(r)=\alpha-b+qr$ for all sufficiently
small $r>0$. Its slope $q>P$ would require at least $q+1$
branch points by \eqref{eq:slopes} and \eqref{eq:branch-ineq}.
This proves $v_0(W-1)>\alpha$, so $W$ is a $p$th power at the root.

Finally, for $U=\mathcal P(1+\vp_\alpha F)$ as in the statement,
$v_r(\vp_\alpha F)\geq\alpha-Pr$ and $\delta_{\chi_*}(r)=pa r\leq Pr$
give the required depth bound. A change of valuation $>\alpha$ at
the root still has valuation $>\alpha$ for small $r>0$ by the same
estimate $i(\rho-r)$ in large degrees.
\end{proof}

We shall compare lengths by varying the target over a connected
affinoid. The next lemma reduces this to excluding solutions on
the boundary and gives the bounds we need on the $z_i$.

\begin{lemma}\label{lem:finiteball}
Let $S$ be a smooth connected affinoid and let $D$ be the closed
unit polydisk in $x_1,\ldots,x_h$. Impose $h$ analytic equations
on $S\times D$, or on a finite flat space over $S\times D$.
If every geometric solution satisfies $|x_j|<1$ for all $j$, the
space of solutions is finite flat over $S$ and the geometric fibre
length is constant, possibly zero.

For the auxiliary variables let $d\geq\rho>0$ be rational,
$Y=\vp_dX$ and $J=\lfloor L/p\rfloor$ for any positive integer $L$.
Suppose that at a solution the equation in degree $pi$ for each
allowed $i\leq J$ has the form
\[
 [X^{pi}]\frac{V_i}{(B(z)E_i)^p}=\eta_i,
\]
where $V_i\in1+Y\mathcal O[[Y]]$ and $v(\eta_i)\geq pid$.
Suppose that $E_i=1+O(X^{J+1})$ is integral in $Y_r=\vp_rX$ whenever
$\rho\leq r\leq d$ and $v(z_j)\geq jr$ for all $j$.
If $v(z_j)\geq j\rho$ for all $j$, then
\[
 v(z_j)\geq jd
\]
for all $j$.
The latter inequalities are strict if every $V_i$ reduces to one
in $Y$ and $v(\eta_i)>pid$ for all $i$.
\end{lemma}

\begin{proof}
Write $S=\op{Sp}R$ and let $Q$ be the algebra of the zero locus.
It is finite over $R\langle x_1,\ldots,x_h\rangle$. Suppose $Q\ne0$.
The maximum principle gives $\sup_{\op{Sp}Q}|x_j|<1$ for each $j$, so
$x_j^n\to0$ in $Q$, even if $Q$ is nonreduced
\cite[\S3.1, Theorem~15 and Corollary~18]{BoschRigid}.

Give $R$ a quotient norm from a Tate presentation and write $R_0$
for its closed unit ball. Choose generators $q_1,\ldots,q_l$ of $Q$
over $R\langle x_1,\ldots,x_h\rangle$ and set
\[
 Q_0=\sum_{\nu=1}^l R_0\langle x_1,\ldots,x_h\rangle q_\nu.
\]
This is an open bounded $R_0$-submodule of $Q$, by the open mapping
theorem applied to the surjection defined by the generators.
For a uniformizer $\pi$, choose $n$ large enough that
$x_j^n Q_0\subset\pi Q_0$ for all $j$. The finitely many elements
\[
 x_1^{i_1}\cdots x_h^{i_h}q_\nu
\]
with $0\leq i_j<n$ and $1\leq\nu\leq l$
generate $Q_0/\pi Q_0$ over $R_0/\pi R_0$. Lifting successively
modulo $\pi^2,\pi^3,\ldots$ and using completeness, we see that
they generate $Q_0$ over $R_0$. Hence $Q$ is finite over $R$.

Let $s$ be a closed point of $S$ of local dimension $b$. At any
solution over $s$ the ambient local ring is Cohen--Macaulay of
dimension $b+h$, by flatness with zero dimensional fibre over
the regular local ring of $S\times D$. By finiteness the $h$
equations followed by $b$ regular parameters at $s$ form a
system of parameters. Thus the quotient by the equations is
Cohen--Macaulay of dimension $b$ \cite[Tag~02JN]{Stacks}.
Its fibre over $s$ has dimension zero, so it is flat over
$\mathcal O_{S,s}$ by \cite[Tag~00R4]{Stacks}. This proves
finite flatness and constancy of the length.

To bound the $z_j$, set
\[
 r=\min\bigl(\{d\}\cup\{v(z_j)/j\mid j\leq J\text{ allowed}\}\bigr).
\]
Suppose $r<d$, or $r=d$ under the strict hypotheses. In $Y_r$
each $V_i$ reduces to one and $\vp_{-pir}\eta_i$ reduces to zero.
In characteristic $p$ the first possible nonconstant term of
$\overline E_i^p$ has degree $p(J+1)>L$. Dividing the equation
of degree $pi$ by $\vp_{pir}$ and reducing in $y_r=\overline{Y_r}$
therefore gives, for each allowed $i\leq J$,
\[
 0=[y_r^{pi}]\overline B^{-p}
   =\bigl([y_r^i]\overline B^{-1}\bigr)^p.
\]
In increasing order of $i$, the coefficient inside the last power
is $-\overline{z_i/\vp_{ir}}$ once the preceding coordinates vanish.
Thus $v(z_i)>ir$ for all $i$. This excludes $r<d$ and proves
strictness at $d$ under the stated hypotheses.
\end{proof}

Removing $e-f$ orbits changes the bound on the primitive degrees
from $M$ to $K=pa+mf$ but leaves $L$ unchanged. We shall need
the following estimates for each such system.

\begin{lemma}\label{lem:gap}
Let $0\leq f\leq e<p$ and set $K=pa+mf$. In \eqref{eq:count-rows}
take $n_f$ representatives, the primitive equations through $K$ and
the same equations in degrees divisible by $p$ through $L$.
All sums in the targets below are over primitive degrees.

The unit system at $f$ is finite and $C_0>0$. For each target
\[
 U=\mathcal P\Bigl(1+\vp_\alpha\sum_{q\leq K}u_qX^q\Bigr)
\]
with $v(u_q)\geq0$ for all $q$ and, if $f>0$, $v(u_K)=0$,
we have $v(b_i)>8\sigma$ for all $i$, and the length for each
ordered list of weights $\mathbf r$ is $\ell_f(\mathbf r)$.

Now let $d,D$ be rational with $\rho\leq d\leq4\sigma$ and
$pa d\leq D\leq Md$.
Set $s=\alpha-D$ and $Y=\vp_dX$. For the target
\[
 U=\mathcal P\Bigl(1+\vp_s\sum_{q\leq K}w_qY^q\Bigr)
\]
with $v(w_q)\geq0$ for all $q$ and, if $f>0$, $v(w_K)=0$,
the solutions with all $v(b_i)>d$ have length $\ell_f(\mathbf r)$
and satisfy $v(b_i)>2d$ for all $i$. In particular, for $e\geq1$
and $v(\gamma)=md\geq m\sigma$ this part of the deforming system
has normalized length $C_e$. Here $K=M$, $D=Nd$, $w_M=\gamma/\vp_{md}$,
$w_N=1$ if $e>1$, and all other coefficients are zero.

More generally, keep the second target and suppose $v(b_i)>d$
for all $i$. Let $B\in1+Y\mathcal O[[Y]]$ be any equivariant series.
Set $W=G/(G_*B^pU)$ and suppose
\[
 \begin{aligned}
 v([Y^q]W)&>s,\\
 v([Y^{pi}]W)&\geq s,
 \end{aligned}
\]
where the first inequality holds for all primitive $q\leq K$
and the second for all allowed $i$ with $pi\leq L$.
Then $v(b_i)>2d$ for all $i$ and $v([Y^q]W)\geq s$ for
$1\leq q\leq M$, with strict inequality for primitive $q$.
At $d$ the depth of $\kappa_1(G/G_*)-\kappa_1(U)$ is strictly
less than $D$, and the depth of $\chi_{\rm base}+\kappa_1(G)$
is at most $D$. If $f>0$, the latter depth equals $D$ and its
right slope is $K$.
\end{lemma}

\begin{proof}
Set $\theta=\kappa_1(G/G_*)$, $\chi=\chi_*+\theta$ and
$\delta=\delta_\chi$. Since $\chi$ has at most $a+1+mn_f=K+1$
branch points, \eqref{eq:depth-bound} and \eqref{eq:branch-ineq}
give, for $0<r<r_c$,
\[
 \delta(r)\geq pa r,\quad R_r\leq K
 \quad\text{and}\quad \delta(r_c)=\alpha.
\]
When no representative has valuation $r$, the differential has
no finite pole away from zero. Since its divisor has degree $-2$,
\eqref{eq:slopes} then gives $L_r\leq R_r$.

Take the second target and suppose all $v(b_i)>d$. Then
$G/(G_*U)$ reduces to one in $Y$, so Lemma~\ref{lem:finiteball}
gives $v(z_i)>id$ at any solution. Thus $B(z)$ satisfies the
integrality condition of the last assertion, which we now prove.

Since $G$ and $G_*$ reduce to one, $\delta_\theta(d)<\alpha$.
If $\delta_\theta(d)\geq D$, its differential is exact. As the
branch points of $\theta$ are nonzero and have valuation $>d$,
its only possible pole is at $t=0$ by Subsection~\ref{sec:diff}.
This pole has order at most $K+1$. Indeed,
$\delta_{\chi_*}(d)=pa d\leq D$ and $\omega_{\chi_*}(d)$ has
pole order $pa+1\leq K+1$. A pole of higher order would persist
in $\omega_\chi(d)$, contrary to \eqref{eq:branch-ineq}.
Exactness and equivariance therefore give
\[
 \omega_\theta(d)=\sum_{\substack{q\leq K\\q\ {\rm primitive}}}c_qy^{q-1}dy.
\]
If $\delta_\theta(d)>D$, Lemma~\ref{lem:recognize} with $P=K$
and $\alpha-\delta_\theta(d)<s$ in place of $s$ gives $c_q=0$
for every $q$, a contradiction. Thus $\delta_\theta(d)\leq D$.

Now $pa\rho\leq pa d\leq D\leq Md<\alpha$, so we may apply
Lemma~\ref{lem:recognize} with $P=M$ and $s=\alpha-D$. We obtain
$v([Y^q]W)\geq s$ for $1\leq q\leq M$. By \eqref{eq:recognize}
the differential of $\theta$ at depth $D$ agrees through degree
$K-1$ with
\[
 \mathrm d\overline{\vp_{-s}(U-1)}
   =\sum_{\substack{q\leq K\\q\ {\rm primitive}}}q\bar w_qy^{q-1}dy.
\]
Both differentials vanish in higher degrees, and the latter is
the differential of $\kappa_1(U)$ at depth $D$. Consequently
$\delta_{\theta-\kappa_1(U)}(d)<D$, and \eqref{eq:recognize}
gives $v([Y^q]W)>s$ also for primitive $K<q\leq M$.
In particular $\delta(d)\leq D$. If $f>0$, then $p\nmid K$ and
$\bar w_K\ne0$. The pole of order $K+1>pa+1$ cannot cancel
against $\omega_{\chi_*}(d)$, so $\delta(d)=D$ and $R_d=K$.

For the first target set $d=D=0$. The series $G,G_*,B(z)$ are
integral in $\vp_\rho X$ by construction, as is $U$ since
$K\rho<\alpha$. Lemma~\ref{lem:recognize} at the root with $P=K$
gives $v_0(W-1)>\alpha$. Thus the reductions of $\chi$ and $\chi_*$
differ by the prescribed Artin--Schreier class in the last coordinate.
The last jump is $K$, since the highest term has degree $K>pa$
for $f>0$ and all added terms have degree less than $pa$ for $f=0$.
As $\#\mathcal B(\chi)\leq K+1$, Remark~\ref{rem:branch} gives good
reduction and $\delta(r)=Kr$ for small $r>0$.

We now treat the two targets together. Suppose
$r=\min_i v(b_i)\leq8\sigma$ and let $h$ representatives have
valuation $r$. We have $r>d$. For $r\leq r'<r_c$, at most
$K+1-mh$ branch points reduce to zero at $r'$. Integrating the
bounds on the right slope, we obtain
\[
 \alpha=\delta(r_c)\leq D+K(r-d)+(K-mh)(r_c-r).
\]
Since $D\leq Md$ and $K\leq M$, we have
$D+K(r-d)\leq Mr$. Also $(M+m)r\leq16M\sigma<mr_c$
by \eqref{eq:L-bounds}, so $Mr<m(r_c-r)$. If $h\geq f+1$, then
$K-mh\leq pa-m$, so the right hand side is less than
$pa(r_c-r)<\alpha$. Hence $1\leq h\leq f$, ruling out $f=0$.

For $f>0$ the right slope at $d$ is $K$. There is no representative
of valuation in $(d,r)$, so the slope cannot decrease there.
Since it is at most $K$, we obtain
\[
 L_r=K
 \quad\text{and}\quad
 pa r<\delta(r)=D+K(r-d)\leq Mr<\alpha.
\]
Thus $\omega_\chi(r)$ is exact and has order $K-1$ at infinity.
Its finite poles have total order at least $K+1$. By
\eqref{eq:branch-ineq}, equality holds in each direction and
there are no finite zeros. Let $t^m=b'_\nu$ be the distinct
nonzero reduced orbits, with $h_\nu$ representatives reducing to
the $\nu$th orbit. We have
\[
 \omega_\chi(r)=
 \frac{C\,dt}{t^{K+1-mh}\prod_\nu(t^m-b'_\nu)^{h_\nu}},
\]
where $C\ne0$ and $\sum_\nu h_\nu=h$.
Multiplication by the $p$th power $t^{pa}$ preserves exactness.
Setting $z=t^m$ gives
\[
 t^{pa}\omega_\chi(r)=
 \frac{C}{m}\frac{z^{h-f-1}\,dz}{\prod_\nu(z-b'_\nu)^{h_\nu}}.
\]
The differential on the right is exact in $k(z)$, since we may
average a primitive in $k(t)$ over $\mu_m$. It has a pole at
zero since $h\leq f$ and at least one other pole since $h>0$.
It has no finite zeros, total finite pole order $f+1$ and order
$f-1$ at infinity. This contradicts Lemma~\ref{lem-small-exact}
since $f<p$. Thus all representatives have valuation $>8\sigma$,
which also gives $v(b_i)>2d$ for the second target.

For the first target, $G/(G_*U)$ reduces to one in $\vp_\rho X$
at every solution. Lemma~\ref{lem:finiteball} gives $v(z_i)>i\rho$
and hence finiteness, since no solution lies on the boundary.
For $f=0$ and $U=1$, the representatives and weights of $G_*$
together with $z_i=0$ give a solution. Thus $C_0>0$.

Fix $d>0$ as in the statement. For $f>0$ consider the family
\[
 U=\mathcal P\Bigl(1+\vp_{\alpha-Kd}c
          \bigl(Y^K+\sum_{q<K}w'_qY^q\bigr)\Bigr),
\]
where
\[
 \min\{0,Kd-D\}\leq v(c)\leq\max\{0,Kd-D\}
 \quad\text{and}\quad v(w'_q)\geq0.
\]
The base is a connected closed annulus times a closed polydisk.
We obtain the given target at $c=\vp_{Kd-D}w_K$ and
$w'_q=w_q/w_K$, and the unit target at $c=1$ and $w'_q=0$.
Since $pa d\leq Kd-v(c)\leq Md$, the preceding argument applies
throughout the family with $Kd-v(c)$ in place of $D$. For $f=0$
we vary the $w_q$ over the closed unit polydisk, with the unit
target at the origin.

In either family, any solution with $v(b_i)>d$ for all $i$
satisfies $v(b_i)>2d$ and $v(z_j)>jd$. We may therefore count
these solutions on the closed polydisk
\[
 v(b_i)\geq2d\quad\text{and}\quad v(z_j)\geq jd.
\]
There is no solution on the boundary. By Lemma~\ref{lem:finiteball}
the family is finite flat. In the unit fibre we have already
shown that all $v(b_i)>8\sigma$, so its full length
$\ell_f(\mathbf r)$ is counted. This proves the asserted length
for the second target. Finally, the first target is obtained by
taking $D=Kd$ and $w_q=\vp_{(K-q)d}u_q$ in the second. All its
solutions have $v(b_i)>d$, which proves the remaining assertion.
\end{proof}

\subsection{The orbits at the boundary and the relative positions}

To count the zeros of $\prod_i b_i$ as $\gamma$ varies, we shall
compute its valuation on $m\sigma\leq v(\gamma)\leq2m\sigma$.
We first show that if $d=\min_i v(b_i)\leq4\sigma$, then
$v(\gamma)=md$ and the representatives of valuation $d$ reduce
to a single tame orbit. We shall then determine where the
points in each direction separate and count their possible
relative positions.

\begin{lemma}\label{lem:classify}
Let $1\leq e<p$ and $v(\gamma)\geq m\sigma$, allowing $\gamma=0$. At a
solution of the deforming system set $d=\min_iv(b_i)$ and
$H=\#\{i\mid v(b_i)=d\}$. If $d\leq4\sigma$, then $2\leq H\leq e$ and
$v(\gamma)=md$. There is $b\in k^\times$ such that, for every $i$
with $v(b_i)=d$, we have
\[
 \overline{(b_i/\vp_d)^m}=b
 \quad\text{and}\quad
 \overline{\gamma/\vp_d^m}=(H-1)b .
\]
After rotating these $H$ representatives into any one of the directions
$t^m=b$, their weights sum to zero in $\mathbb F_p$. Let
$\chi=\chi_*+\kappa_1(G/G_*)$. Then $\delta_\chi(r)=Nr$ for $0\leq r\leq d$.
In $y=1/t$ at $d$,
\[
 \omega_\chi(d)=\mathrm d\Bigl(\frac{y^N}{(1-by^m)^{H-1}}\Bigr)
 \quad\text{and}\quad
 R_d=\begin{cases}M-mH&H<e,\\pa-m&H=e.\end{cases}
\]
In particular all $v(b_i)>4\sigma$ if $e=1$ or $\gamma=0$.
\end{lemma}
\begin{proof}
Write $\delta=\delta_\chi$ and $\Delta=\chi-\chi_*$. We first
determine the initial slope. By Lemma~\ref{lem:recognize} at the
root with $P=M$, we have $v_0(W-1)>\alpha$. This inequality
persists for sufficiently small $r>0$, since
$v([X^q]W)\geq q\rho$. For $e>1$ the term $\vp_\alpha X^N$
in \eqref{eq:deforming} gives depth $Nr>par$ for such $r$,
since $p\nmid N$ and $v(\gamma)>0$. For $e=1$ the twist is
trivial there and $\chi_*$ has depth $par=Nr$. In either case
$\delta(r)=Nr$ near the root.

Suppose $d\leq4\sigma$. For $0<r<r_c$, we have $\delta(r)\geq par$
by \eqref{eq:depth-bound} (see also \cite[Theorem~2.9(3)]{Dang})
and $R_r\leq M$ by \eqref{eq:slopes} and \eqref{eq:branch-ineq}.
In particular
\[
 \delta_\Delta(d)\leq\max\{\delta(d),pad\}\leq Md<\alpha.
\]
Thus the rational product representing $G/G_*$ reduces to a
$p$th power at $d$. Fix a nonzero direction occupied by one
of the $H$ orbits and rotate all the representatives meeting
this direction into it. The rotation $b_i\mapsto\lambda_i b_i$
replaces $r_i$ by $\bar\lambda_i r_i$. Since $G_*$ has no
point in this direction, the order of the reduced product
there is $\sum_i\bar\lambda_i r_i/m$ modulo $p$, the sum being
over the rotated representatives. Hence their weights sum to
zero in $\mathbb F_p$. In particular $H\geq2$.

For $d\leq r<r_c$ none of these $H$ orbits lies in the direction
of zero. Integrating the bound $R_r\leq M-mH$ gives
\[
 par_c\leq Md+(M-mH)(r_c-d)
 \quad\text{and hence}\quad H(r_c-d)\leq er_c.
\]
By \eqref{eq:L-bounds}, $d<r_c/(e+1)$. Thus $H\leq e$ and we
may assume $e\geq2$.

To see that only one orbit occurs on reduction, observe that
on $(0,d)$ there are no finite poles away from zero. Thus
\eqref{eq:slopes} gives $L_r\leq R_r$. Consequently
\[
 N\leq L_d\leq M
 \quad\text{and}\quad \delta(d)\geq Nd>pad.
\]
Since $\delta_{\chi_*}(d)=pad$, $\Delta$ has the same depth
and differential as $\chi$ at $d$. The differential is exact
since $\Delta$ has order $p$ and depth less than $\alpha$. By equivariance
$L_d\equiv-1\pmod m$, so $L_d=pa+mh$ with $h=e-1$ or $e$.

Set $x=y^m$. Since the order at $y=0$ is $L_d-1$,
equivariance gives
\begin{equation}\label{eq:omega-classify}
 \omega_\chi(d)=Cy^{pa}\frac{x^{h-1}P(x)}{F(x)}\,dx
 \quad\text{and}\quad
 F(x)=\prod_{\nu=1}^s(1-b'_\nu x)^{h_\nu},
\end{equation}
where $C\in k^\times$, $P(0)=1$, $(P,F)=1$ and the $b'_\nu$
are distinct and nonzero. By \eqref{eq:branch-ineq} the sum
$q=\sum_\nu h_\nu$ is at most $H$. At $t=0$ we obtain
\[
 R_d=L_d+m(\deg P-q)\leq M-mH
 \quad\text{and hence}\quad H-q+\deg P\leq e-h.
\]
In particular $q\geq H-1\geq1$.

Dividing by the $p$th power $y^{pa}$ and averaging a primitive
over $\mu_m$, we see that $x^{h-1}P(x)\,dx/F(x)$ is exact in
$k(x)$. Its polynomial part has degree at most $e-q-1$, and
the pole orders are at most $q\leq e<p$. We can therefore
integrate the partial fractions term by term, since the
residues vanish. Choosing the constant so that the primitive
vanishes at zero, we obtain
\[
 \frac{D(x)}{\prod_\nu(1-b'_\nu x)^{h_\nu-1}},
\]
where $\deg D\leq(e-q)+(q-s)=e-s$.
Its first nonzero term is $x^h/h$ since $h<p$. Thus
$e-1\leq h\leq e-s$, whence $s=1$, $h=e-1$ and
$D=x^{e-1}/(e-1)$. Setting $b=b'_1$ and differentiating gives
\[
 P(x)=1+\frac{q-e}{e-1}bx.
\]
If $q<H$, then $q<e<p$, so $\deg P=1$, contrary to
$H-q+\deg P\leq1$. Thus $q=H$. By \eqref{eq:branch-ineq} the pole of order $H$
in each direction $t^m=b$ accounts for all $H$ representatives. The formula for $R_d$
now follows from $\deg P$. Since $L_d=N$ and the slopes on
$(0,d)$ are nondecreasing, $\delta(r)=Nr$ on $[0,d]$.

It remains to determine $c$ in
\[
 \omega_\Delta(d)=c\,\mathrm d\Bigl(\frac{y^N}{(1-by^m)^{H-1}}\Bigr).
\]
Set $\beta=\alpha-Nd$ and $u=\min\{\beta,\alpha+v(\gamma)-Md\}$.
In $Y=\vp_dX$ all positive coefficients of $U_\gamma$ have
valuation at least $u>0$. Lemma~\ref{lem:finiteball} applied to
the equations in degrees divisible by $p$ gives $v(z_i)\geq id$.
Hence $B$ is integral in $Y$. Since
$pa\rho\leq Nd=\delta_\Delta(d)\leq\alpha-u$, we may apply
Lemma~\ref{lem:recognize} with $P=M$ and precision $u$.

If $u<\beta$, the differential at depth $\alpha-u$ is zero,
whereas $[Y^M]U_\gamma$ has valuation $u$. Since $M$ is
primitive and $[Y^M]W=0$, this contradicts \eqref{eq:recognize}.
Thus $u=\beta$ and $v(\gamma)\geq md$. Comparing the two
primitive degrees $N$ and $M$ in \eqref{eq:recognize} gives
\[
 c=1
 \quad\text{and}\quad
 c(H-1)b=\overline{\gamma/\vp_d^m}.
\]
The left side of the second equality is nonzero, so
$v(\gamma)=md$.
\end{proof}

\begin{lemma}\label{lem:wind}
Let $1\leq e<p$ and $v(\gamma)=md$ with $\sigma\leq d\leq2\sigma$. At a
geometric solution of the deforming system set $H=\#\{i\mid v(b_i)=d\}$.
Then all $b_i$ are nonzero and
\[
 v\Bigl(\prod_{i=1}^{n_e}b_i\Bigr)=\frac1m+
 \begin{cases}d&H<e,\\ ed&H=e.\end{cases}
\]
The first case includes $H=0$.
\end{lemma}
\begin{proof}
Write $\delta$ and $\omega$ for the conductors of
$\chi=\chi_{\rm base}+\kappa_1(G)$. By Lemma~\ref{lem:classify}
all $v(b_i)\geq d$, and either $H=0$ or $2\leq H\leq e$. We
claim that $\delta(d)=Nd$ in every case and that
$R_d=M-mH$ if $H<e$. For $H>0$ this follows
from the same lemma. For $H=0$ apply Lemma~\ref{lem:gap} with
$K=M$ and $D=Nd$, since in $Y=\vp_dX$ the coefficient of $Y^M$
before projection is $\vp_{\alpha-Nd}$ times the unit
$\gamma/\vp_{md}$.

We compute the sum of the valuations by integrating the right
slope. For $d\leq r\leq r_c$ set
\[
 j(r)=\#\{i\mid v(b_i)<r\}
 \quad\text{and}\quad h(r)=\#\{i\mid v(b_i)=r\}.
\]
By \eqref{eq:slopes} and \eqref{eq:branch-ineq}, for $r<r_c$
we have
\[
 L_r-R_r=-\sum_{z\in k^\times}\ord_z\omega(r)\leq mh(r)
 \quad\text{and}\quad R_r\leq M-m(j(r)+h(r)).
\]
At $r_c$ the factors with $v(b_i)>r_c$ reduce to one.
Removing them changes the character by one of depth less
than $\delta(r_c)=\alpha$, so $\omega(r_c)$ is unchanged.
Only the $a+1$ branch points of $\chi_{\rm base}$ and the
$mh(r_c)$ points of valuation $r_c$ can now contribute to
the finite poles. Thus $L_{r_c}\leq a+mh(r_c)$.

Suppose first that $H<e$. The upper bound for $R_r$ is attained
at $d$. Between successive valuations the slope cannot decrease,
and at a valuation $r$ it drops by at most $mh(r)$, the drop
in the bound. Thus equality holds throughout $[d,r_c)$ and
\[
 a+m(n_e-j(r_c))=M-mj(r_c)=L_{r_c}\leq a+mh(r_c).
\]
It follows that no representative has valuation greater than
$r_c$, so in particular none is zero. Integrating gives
\[
 \begin{aligned}
 \alpha&=Nd+M(r_c-d)-m\sum_i(r_c-v(b_i))\\
       &=ar_c-md+m\sum_i v(b_i).
 \end{aligned}
\]
Since $\alpha-ar_c=1$, the asserted formula follows.

Now let $H=e$. We have $R_r\leq M-me=pa$ on $[d,r_c)$.
Hence $\delta(r)-par$ is nonincreasing, nonnegative by
\eqref{eq:depth-bound}, and equal to $m(e-1)d$ at $d$.
For $d\leq r\leq ed$, \eqref{eq:L-bounds} gives
\[
 \delta(r)\leq pa\cdot ed+m(e-1)d\leq eMd<\alpha.
\]
As long as $\delta(r)>par$ on this interval, $\omega(r)$
is exact by \eqref{eq:rule-cartier}. Thus the coefficient
of $t^{-pa-1}dt$ vanishes, ruling out $R_r=pa$. Equivariance
then gives $R_r\leq pa-m$. Consequently $\delta(r)-par$
vanishes by $ed<r_c$ and remains zero. We obtain
\[
 pa=L_{r_c}\leq a+mh(r_c)
 \quad\text{and hence}\quad h(r_c)\geq (p-1)a/m=A.
\]
There are just $n_e-e=A$ remaining representatives, so all have
valuation $r_c$ and $\sum_i v(b_i)=ed+Ar_c=ed+1/m$.

We record also the consequence of equality in the pole bound
at $r_c$. Write $\omega_-=c\,dt/D$ as in \eqref{eq:tree-diff}.
Each old pole has order at least two by
Lemma~\ref{lem:old-direction}. In
$\C(\omega(r_c))=\omega(r_c)+\omega_-$ the Cartier operator
lowers every pole order greater than one. Thus an old pole
cannot increase in order and every new pole is simple.
Equality forces the representatives of valuation $r_c$ to
give disjoint orbits of simple poles away from the old ones.
At such a representative the weight is $m$ times the residue,
by the logarithmic Kummer formula. When $H=e$, let $Q$ be
monic with these $(p-1)a$ new roots. There are no finite zeros,
so $\omega(r_c)=c'\,dt/(DQ)$, and comparing the coefficients
of $t^{-a-1}dt$ in the Cartier equation at infinity gives
$(c')^{1/p}=c$.
\end{proof}

\begin{lemma}\label{lem:marks}
Let $1\leq e<p$. Fix the weights and an index $i$. On the deforming curve
over $v(\gamma)\geq m\sigma$ impose $b_i=0$, counting $\gamma$ among the
unknowns. The resulting scheme is finite of length equal to that of the
unit system at $e-1$ with the $i$th weight deleted. At every point
$v(\gamma)>m\sigma$. Summing the lengths over the indices and the
weights, with the normalization at $e$, gives $\frac{p-1}{m}C_{e-1}$.
\end{lemma}
\begin{proof}
When $b_i=0$, its factor in $G$ is one. Delete it and set
\[
 Q=\frac{G}{G_*B^pU_0}
 \quad\text{and}\quad V_u=\frac{U_{u\gamma}}{U_0}
\]
for $|u|\leq1$, where $U_0$ is the unit target at $e-1$. We have
$V_1=1+\vp_\alpha\gamma X^M+O(X^{M+1})$ by
\eqref{eq:projection-coeff}. Since no allowed degree lies
strictly between $N$ and $M$, the primitive equations become
\[
 [X^q]Q=0
 \quad\text{and}\quad [X^M]Q=\vp_\alpha\gamma,
\]
where the first equation holds for every primitive $q\leq N$.
The last equation determines $\gamma$. To eliminate its
occurrence in the other equations, we vary only the equations
in degrees divisible by $p$, taking
\[
 [X^{pj}](Q/V_u)=0
\]
for each allowed $j$ with $pj\leq L$.
At $u=1$ this is the given system. At $u=0$, apart from the
equation determining $\gamma$, we have the unit system at $e-1$.

We first obtain estimates without using the equation of degree
$M$. At the root $v_0(V_u-1)>\alpha$ since
$v(u\gamma)\geq m\sigma$. Multiplying $Q/V_u$ by $V_u$ gives
$v([X^{pj}]Q)>\alpha$ for the indicated $j$. There are at most
$N+1$ branch points after deleting $b_i$, so the root assertion
of Lemma~\ref{lem:recognize} with $P=N$ gives
$v_0(Q-1)>\alpha$. The argument at the root in
Lemma~\ref{lem:gap} with $K=N$ now gives $v(b_j)>8\sigma$ for
$j\neq i$. At $2\sigma$ all factors in $Q/V_u$ except $B^{-p}$
reduce to one. Hence Lemma~\ref{lem:finiteball} gives
$v(z_j)>2j\sigma$.

We need a sharper estimate for $[X^M]Q$. Set $Y=\vp_\sigma X$
and $s=\alpha-N\sigma$. Every coefficient of $V_u-1$ in $Y$
has valuation at least $s$, since
\[
 \alpha+v(u\gamma)-M\sigma\geq\alpha-N\sigma=s.
\]
Equality can occur only in degree $M$, which is prime to $p$.
Since $Q/V_u$ reduces to one in $Y$, multiplication by $V_u$
gives $v([Y^{pj}]Q)>s$ for the same $j$. The primitive
coefficients through $N$ vanish. We may therefore apply the
coefficient assertion of Lemma~\ref{lem:gap} with $f=e-1$,
$K=N$, $d=\sigma$ and $D=N\sigma$. It gives
\[
 v([Y^M]Q)>s
 \quad\text{and hence}\quad
 v([X^M]Q)>s+M\sigma=\alpha+m\sigma.
\]
Thus the equation of degree $M$ forces $v(\gamma)>m\sigma$.

All solutions lie strictly inside the prescribed balls. There
are $n_e$ primitive equations for the $n_e-1$ remaining
representatives and $\gamma$, and one equation for each $z_j$.
Lemma~\ref{lem:finiteball} gives a finite flat family over the
$u$-disk. Since the estimate on $[X^M]Q$ did not use the last
primitive equation, the fibre at $u=0$ is the graph of
$\gamma=\vp_{-\alpha}[X^M]Q$ over the whole unit system at
$e-1$. Projection is an isomorphism, so the length at $u=1$
is the required length, including multiplicities.

There are $n_e$ choices of the deleted index and $p-1$ choices
of its weight. Since $n_{e-1}=n_e-1$, the normalized sum is
\[
 \frac{n_e(p-1)n_{e-1}!\,m^{n_{e-1}}}{n_e!\,m^{n_e}}C_{e-1}
 =\frac{p-1}{m}C_{e-1}.
\]
\end{proof}

\begin{lemma}\label{lem:packet}
In Lemma~\ref{lem:classify} number the $H$ labels of valuation $d$ from
$1$ to $H$ in order of their indices. Choose $\lambda_i\in\mu_m$ with
$\lambda_H=1$ so that all $\lambda_ib_i/\vp_d$ have the same reduction.
Set
\[
 c=b_H/\vp_d,\quad s=H-1,\quad \beta=\alpha-Nd
 \quad\text{and}\quad \ell=\beta/s.
\]
In the coordinate $S=T/\vp_d$ write
\[
 \lambda_ib_i/\vp_d=c+\vp_\ell x_i
\]
for $1\leq i\leq H$, where $x_H=0$ and $\bar c^m=b$.
Then the $x_i$ are integral with distinct reductions. Choose integer lifts
$a_i$ of the weights $\bar\lambda_ir_i$ with $\sum_ia_i=0$. Set
$E_j=[Z^j]\prod_{i=1}^H(1-x_iZ)^{a_i}$ and
$w_j=\vp_{j\ell-\beta}E_j$ for $1\leq j\leq s$. Then the $w_j$ are integral
and $w_s$ is a unit. All positive coefficients of
\[
 V=\mathcal P\Bigl(\prod_{i=1}^H(1-(c+\vp_\ell x_i)Y)^{a_i}\Bigr)
\]
have valuation at least $\beta$, and for every allowed $q$
\begin{equation}\label{eq:packet-row}
 \vp_{-\beta}[Y^q]V\equiv c^q\sum_{j=1}^s\binom{q-1}{j-1}c^{-j}w_j\pmod{\fr}.
\end{equation}
Fix the rotations and prescribe the reductions of $(c,w_1,\ldots,w_s)$
with $\bar c\bar w_s\neq0$. Before imposing the remaining equations, the
number of analytic inverses of the change from the labelled points to
$(c,w_1,\ldots,w_s)$, summed over the weights, is
$\prod_{i=1}^s(pi-s)$, each defined on the entire set of lifts of these
reductions.
\end{lemma}
\begin{proof}
The first separation occurs at
$r_0=\min_{i<H}v(\lambda_i b_i/\vp_d-c)$.
By Lemma~\ref{lem:classify}, $\Delta=\chi-\chi_*$
has depth $Nd$ at $d$ and its differential has a pole of order
$H$ at $\bar c$. Thus the initial slope on the disks
$v(S-c)\geq r$ is $H-1=s$ by \eqref{eq:slopes}.
Before the first separation the slope cannot decrease, since
there are no finite poles away from zero, and it is at most
$s$ by the branch count in the direction of zero. Thus the
depth is $Nd+sr$. As $\Delta$ has order $p$, this is at most
$\alpha$, so $r_0\leq\ell$.

At $r_0$ the order at infinity is $s-1=H-2$.
Since the divisor of a differential on $\mathbb P^1_k$ has
degree $-2$, the finite poles have total order at least $H$.
The $H$ representatives give the opposite bound. There are no
finite zeros, and each occupied direction has pole order equal
to the number of representatives in it. There are at least two
such directions. If the depth were less than $\alpha$, the
differential would be exact, contrary to
Lemma~\ref{lem-small-exact} with $h=s$. Thus $r_0=\ell$ and the
differential is logarithmic. Its poles are simple, proving
that the $x_i$ are integral with distinct reductions.

To compute the contribution of these points, note that
\[
 \mathcal P(1-\lambda_i b_iX)
 =\mathcal P(1-b_iX)^{\lambda_i^{-1}},
\]
so the rotated weights are $\bar\lambda_i r_i$. Their sum is
zero in $\mathbb F_p$ by Lemma~\ref{lem:classify}. We can
therefore choose lifts $a_i$ of sum zero without changing
the character. The powers of $1-cY$ cancel, giving
\[
 F=\prod_{i=1}^H\Bigl(1-\frac{\vp_\ell x_i}{S-c}\Bigr)^{a_i}
   =1+\sum_{j\geq1}\vp_{j\ell}E_j(S-c)^{-j}.
\]
The series converges for the Gauss valuation in $S$, and
the terms with $j>s$ have valuation greater than $\beta$.

In the rational projection, $F$ occurs with exponent $1/m$
modulo $p$. All other factors of $\Delta$ are unbranched in
the direction $\bar c$. Suppose
$b'=\min_{1\leq j\leq s}v(\vp_{j\ell}E_j)<\beta$.
Then $\overline{\vp_{-b'}(F-1)}$ has a pole of order between
$1$ and $s<p$ at $\bar c$. Its derivative has a pole there,
so this factor contributes at depth $\alpha-b'>Nd$. To give
depth $Nd$ the remaining character would have to cancel this
pole, which is impossible by \eqref{eq:branch-ineq}. Thus all
$w_j$ are integral. At depth $Nd$ the pole has order $s+1$,
so the term with $j=s$ must contribute and $w_s$ is a unit.

Expanding $(S-c)^{-j}=Y^j/(1-cY)^j$ at $Y=0$, we see that
all positive coefficients of $F$ have valuation at least
$\beta$. At this precision \eqref{eq:projection-coeff} keeps
just the allowed degrees. Since
\[
 [Y^q]\frac{Y^j}{(1-cY)^j}=\binom{q-1}{j-1}c^{q-j},
\]
we obtain \eqref{eq:packet-row}.

It remains to count the inverse maps. Since $c$ is fixed and
$x_H=0$, we need only solve for $x_1,\ldots,x_s$. Set
$h_i=\bar x_i$ and $R_i=\bar a_i$. For fixed $w_j$, the equations
$E_j=\vp_{\beta-j\ell}w_j$ for $1\leq j\leq s$ reduce to
\[
 \prod_i(1-h_i Z)^{a_i}
 \equiv 1+\bar w_s Z^s\pmod{Z^{s+1}}.
\]
Taking logarithms through degree $s<p$ and using $\sum_iR_i=0$
gives the moment equations
\[
 \sum_iR_i h_i^j=0,\quad
 \sum_iR_i h_i^s=-s\bar w_s
 \quad\text{and}\quad h_H=0,
\]
where $0\leq j<s$ in the first equation.
If the $h_i$ took only $l\leq s$ distinct values, the equations
for $0\leq j<l$ would form a Vandermonde system in the sums
$\sum_{i:h_i=h}R_i$. Each sum would vanish, contrary to the
last moment. Thus the $h_i$ are distinct. For $1\leq j\leq s$
the Jacobian of the moments with respect to $h_1,\ldots,h_s$
has determinant
\[
 \det(jR_i h_i^{j-1})_{1\leq j,i\leq s}
 =s!\Bigl(\prod_{i=1}^s R_i\Bigr)
   \prod_{1\leq i<l\leq s}(h_l-h_i)\neq0.
\]
The $j$th moment is $-j\bar E_j$ plus a polynomial in the
preceding coefficients, by the logarithm expansion. Since
$s<p$, the Jacobian of the coefficient equations is invertible
as well.

By Hensel's lemma each reduced solution lifts uniquely. The
lift is analytic in the $w_j$. Indeed, on each closed polydisk
in their residue classes the initial error has norm bounded by
some $r<1$. Since the inverse Jacobian is integral, after $n$
Newton steps the error has norm at most $r^{2^n}$. The lifts
thus converge uniformly and agree on intersections.

We shall now count the ordered solutions over $k$ as the weights
vary. Fix $\lambda\in k$ with $\lambda^s=(-s\bar w_s)^{-1}$.
Multiplying all $h_i$ by $\lambda$ gives a bijection with the
solutions whose last moment is one. For these solutions set
$Q(t)=\prod_{i=1}^H(t-h_i)$. Expanding at infinity, we see
that the moment equations are equivalent to
\[
 \sum_i\frac{R_i\,dt}{t-h_i}=\frac{dt}{Q(t)}.
\]
Indeed, $Q(t)\sum_i R_i/(t-h_i)$ is a polynomial with expansion
$1+O(t^{-1})$. Thus $R_i=1/Q'(h_i)$ is uniquely determined.
Cartier replaces each $R_i$ in the partial fractions by
$R_i^{1/p}$. Hence the weights lie in $\mathbb F_p^\times$
if and only if $\C(dt/Q)=dt/Q$. We may impose this equation
without requiring distinct roots, since Cartier lowers the
order of every pole of order greater than one.

Write $dt/Q=Q^{p-1}dt/Q^p$. Since $H<p$, the exponents
congruent to $-1$ modulo $p$ between $0$ and $H(p-1)$ are
$jp-1$ for $1\leq j\leq s$. Thus for $1\leq i\leq s$ the Cartier equations are
\[
 \Phi_i=[t^{(H-i)p-1}]Q^{p-1}=\delta_{is},
\]
where the Kronecker delta $\delta_{is}$ is one if $i=s$ and
zero otherwise. Each $\Phi_i$ is homogeneous of degree
$H(p-1)-((H-i)p-1)=pi-s$ in the $h_j$. Their only common
zero is the origin. Indeed, if all $\Phi_i$ vanish, then
$dt/Q$ is exact and Lemma~\ref{lem-small-exact} with $h=s$
gives just one pole, necessarily zero since $h_H=0$.

To compute the length, set
$B=k[h_1,\ldots,h_s]/(\Phi_1,\ldots,\Phi_{s-1})$.
Since the only common zero is the origin, the $\Phi_i$ form
a homogeneous system of parameters in the polynomial ring,
hence a regular sequence \cite[Tag~02JN]{Stacks}. In particular
$\Phi_s$ is a nonzero divisor in $B$. For a graded $k$-algebra
$A=\bigoplus_{n\geq0}A_n$ write
$\operatorname{Hilb}_A(z)=\sum_{n\geq0}(\dim_k A_n)z^n$
for its Hilbert series. Successively dividing out by the
$\Phi_i$ multiplies the series by $1-z^{pi-s}$ at step $i$.
Thus
\[
 \operatorname{Hilb}_{B/\Phi_s B}(z)
   =\prod_{i=1}^s\frac{1-z^{pi-s}}{1-z}.
\]
Taking $z=1$ gives $\dim_k(B/\Phi_s B)=\prod_{i=1}^s(pi-s)$.
To pass from $\Phi_s=0$ to $\Phi_s=1$, lift a homogeneous
basis of $B/\Phi_s B$ to homogeneous elements of $B$.
By induction on degree these generate $B$ over $k[\Phi_s]$.
In a nontrivial relation we could cancel the common power of
$\Phi_s$ and reduce modulo $\Phi_s$, contradicting independence.
Thus $B$ is free over $k[\Phi_s]$ and $B/(\Phi_s-1)$ has
the same length as $B/\Phi_s B$.

We show that all these points are simple. For a solution over
$k[\varepsilon]/(\varepsilon^2)$, the roots are distinct modulo
$\varepsilon$. At each lifted root we have
\[
 Q'(h_i)^{p-1}=[z^{p-1}]Q(h_i+z)^{p-1}=1.
\]
Indeed, $\binom{n}{p-1}$ vanishes in $k$ unless
$n\equiv p-1\pmod p$, and of these degrees only $p-1$ has a
nonzero coefficient in $Q^{p-1}$. Since $p-1$ is a unit, the coefficient
of $\varepsilon$ in $1/Q'(h_i)$ is zero. The differences
$h_i-h_j$ for $i\ne j$ are units, so the partial fraction
identity still holds over the dual numbers. The moments
are therefore fixed, and their invertible Jacobian forces
the coefficient of $\varepsilon$ in each $h_i$ to vanish.
Since the roots are ordered and rotation permutes
the weight lists, the length just computed is the required
number of inverses.
\end{proof}

\subsection{Separating the equations and the recurrence}

Suppose that exactly $H\geq2$ representatives have valuation $d$.
We shall first solve for the remaining representatives by
omitting the last $H$ primitive equations. These $H$ equations
then determine $c,w_1,\ldots,w_{H-1}$. The resulting lengths
give a recurrence for $C_e$.

\begin{lemma}\label{lem:inside}
Let $v(\gamma)=md$ with $\sigma\leq d\leq2\sigma$, and let $2\leq H\leq e$.
Set
\[
 s=H-1,\quad f=e-H,\quad K=pa+mf=M-mH,\quad \beta=\alpha-Nd
 \quad\text{and}\quad Y=\vp_dX.
\]
Choose $H$ labels, ordered by their indices, and relative rotations as in
Lemma~\ref{lem:packet}. Suppose the rotated weights sum to zero in
$\mathbb F_p$ and choose integer lifts $a_i$ with $\sum_ia_i=0$. Use the
coordinates $c,x_1,\ldots,x_s$ and the functions $w_j$ of that lemma. For
each allowed $q$ set
$P_q(c,w)=\sum_{j=1}^s\binom{q-1}{j-1}c^{q-j}w_j$, with a summand zero
for $j>q$. Let $\mathcal D$ be the domain
\[
 |c|=|w_s|=1,\quad |x_i|\leq1,\quad |w_j|\leq1,
\]
with the additional condition $|P_K(c,w)|=1$ if $f>0$.
In the deforming system impose the primitive equations through $K$ and the
equations in allowed multiples of $p$ through $L$, and require $v(b_i)>d$
for the remaining labels. The resulting space is finite flat over
$\mathcal D$ of degree $\ell_f(\mathbf r')$, where $\mathbf r'$ is the
list of remaining weights. Each remaining representative has valuation
$>2d$, and for every allowed $q$ with $K<q\leq M$,
\begin{equation}\label{eq:inside}
 \vp_{-\beta}[Y^q]W=P_q(c,w)-\mathbf 1_{q=N}-(\gamma/\vp_d^m)\mathbf 1_{q=M}+\eta_q,
\end{equation}
where $|\eta_q|<1$ and the indicator $\mathbf 1_{q=j}$ is one if $q=j$ and zero
otherwise. The $|\eta_q|$ have a common upper bound less than one.
\end{lemma}
\begin{proof}
Number the selected representatives $1,\ldots,H$ and write
$G_{\rm in}$ for the projected product of the remaining
factors. We first absorb the change of the integer exponents
into the auxiliary series $B$. With the rotations of
Lemma~\ref{lem:packet} we have
\[
 G=G_{\rm in}VD^p
 \quad\text{and}\quad
 D=\prod_{i=1}^H\mathcal P(1-\lambda_i b_iX)^{(\lambda_i r_i-a_i)/p}.
\]
Indeed, rotation raises a projected factor to the power
$\lambda_i^{-1}$. Since $\lambda_i r_i-a_i\in p\Z_p$, both
$D$ and $D^{-1}$ are integral in $Y$. By
\eqref{eq:count-gauge} we may change variables and write
\[
 B_{\rm old}/D=B(z)E,
\]
where $E=1+O(X^{J+1})$ and $J=\lfloor L/p\rfloor$.
For $\rho\leq r\leq d$ the series $E$ is integral in
$\vp_rX$ whenever $v(z_i)\geq ir$.

In this proof congruences in $Y$ are taken coefficientwise
modulo terms of valuation greater than $\beta$. On
$\mathcal D$, the expansion of Lemma~\ref{lem:packet} gives
$[Y^q]V\equiv\vp_\beta P_q(c,w)$ in allowed degrees, and
all positive coefficients have valuation at least $\beta$.
Since $e\geq H\geq2$, writing $U=U_\gamma$ gives
\[
 U\equiv1+\vp_\beta\bigl(Y^N+(\gamma/\vp_d^m)Y^M\bigr).
\]
To apply Lemma~\ref{lem:gap} to $G_{\rm in}$ we retain only
the primitive degrees through $K$ in the new target $T'=U/V$.
Set
\[
 T_0=\mathcal P\Bigl(1+\sum_{\substack{q\leq K\\q\ {\rm primitive}}}
               ([Y^q]T')Y^q\Bigr)
 \quad\text{and}\quad R=T'/T_0.
\]
The positive coefficients of $T'$, $T_0$ and $R$ have valuation
at least $\beta$. Since products of two such coefficients have
valuation greater than $\beta$, \eqref{eq:projection-coeff}
gives $[Y^q]R\equiv0$ for primitive $q\leq K$. When $f>0$,
$K$ is primitive and $K<N$, so
\[
 [Y^K]T'\equiv-\vp_\beta P_K(c,w).
\]
The condition $|P_K(c,w)|=1$ therefore gives the required
leading coefficient. Thus $T_0$ satisfies the hypotheses of
Lemma~\ref{lem:gap} with depth parameter $Nd$ in both cases.

It remains to show that the factors $E$ and $R$ do not change
the length. For $|u|\leq1$ set
\[
 E_u=\mathcal P(1+u(E-1)),\quad R_u=\mathcal P(1+u(R-1))
 \quad\text{and}\quad
 W_u=\frac{G_{\rm in}}{G_*(BE_u)^pT_0R_u}.
\]
Since $E$ and $R$ are equivariant, $W_1=W$. Impose the
specified equations on $W_u$ and suppose the remaining
representatives have valuation greater than $d$. Then
$G_{\rm in}/(G_*T_0R_u)$ reduces to one in $Y$.
The series $E_u$ satisfies the same integrality and degree
conditions as $E$, so Lemma~\ref{lem:finiteball} gives
$v(z_i)>id$.

Set $D_u=W_uR_u$. In $Y$ the reduction of $W_u$ is
$\overline{E_u}^{-p}$, which agrees with one through degree
$L$ since $p(J+1)>L$. Hence through that degree
\[
 D_u\equiv W_u+(R_u-1)
 \quad\text{and}\quad R_u-1\equiv u(R-1).
\]
Thus $D_u$ satisfies the coefficient inequalities of
Lemma~\ref{lem:gap}, with $BE_u$ in place of $B$ and target
$T_0$. We conclude that the remaining $v(b_i)>2d$ and
$v([Y^q]D_u)>\beta$ for all primitive $q\leq M$.

We may now work on the closed balls $v(b_i)\geq2d$ and
$v(z_j)\geq jd$, since the inequalities are strict at every
solution. The domain $\mathcal D$ is an affinoid subdomain of
a polydisk in $c,x_1,\ldots,x_s$, hence smooth. We have $n_f$
primitive equations for the remaining representatives and
one equation for each $z_j$. Lemma~\ref{lem:finiteball} gives
finite flatness over each component of $\mathcal D$ times the
$u$-disk. At $u=0$ we have $E_0=R_0=1$, so the degree is
$\ell_f(\mathbf r')$ by Lemma~\ref{lem:gap}. It is therefore
the same at $u=1$.

Finally, every allowed $q$ with $K<q\leq M$ is primitive,
since $q=pa+mi$ for some $1\leq i\leq e<p$. As
$[Y^q]T_0\equiv0$, the congruence for $D_1$ gives
\[
 [Y^q]W\equiv-[Y^q]R\equiv-[Y^q]T'\equiv[Y^q](V-U).
\]
This is \eqref{eq:inside}. The uniform bound on the errors
follows from the maximum principle on the finite affinoid
space over $\mathcal D$.
\end{proof}

\begin{lemma}\label{lem:loss}
Let $v(\gamma)=md$ with $\sigma\leq d\leq2\sigma$. The part of the deforming
fibre with all $v(b_i)>d$ has normalized length $C_e$. For $2\leq H\leq e$
the part with exactly $H$ representatives of valuation $d$ has normalized
length $a_HC_{e-H}$, where
\[
 a_H=\frac1{H!}\prod_{i=1}^{H-1}(pi-H+1).
\]
\end{lemma}
\begin{proof}
The first assertion follows from Lemma~\ref{lem:gap} with
$K=M$ and $D=Nd$. Fix $2\leq H\leq e$ and use the notation
of Lemma~\ref{lem:inside}. We must impose the $H$ omitted
primitive equations. Set
\[
 \Gamma=\gamma/\vp_d^m,\quad q_i=K+mi
 \quad\text{and}\quad
 F_i(c,w)=P_{q_i}(c,w)-\mathbf 1_{i=s}-\Gamma\mathbf 1_{i=s+1}
\]
for $1\leq i\leq s+1$. Thus $q_s=N$ and $q_{s+1}=M$.

For a solution with $H$ representatives of valuation $d$,
Lemmas~\ref{lem:classify} and~\ref{lem:packet} give all the
conditions defining $\mathcal D$ except possibly $|P_K|=1$.
To check this condition we first deduce $\overline{F_i}=0$
directly from the differentials.

By \eqref{eq:packet-row} the selected orbits contribute a
character of depth at most $Nd$ at $d$. At depth $Nd$ its
coefficient of $y^{q-1}dy$ is $q\overline{P_q}$ for every
allowed $q$. Subtract this character from $\chi$. The
difference has depth at most $Nd$ and at most $K+1$ branch
points, all of valuation greater than $d$. Its differential
at depth $Nd$ is regular at $y=0$, since both terms are
regular there. By \eqref{eq:branch-ineq} its only possible
pole is at $t=0$, of order at most $K+1$. Thus it contributes
nothing to $y^{q-1}dy$ for $q>K$. By
Lemma~\ref{lem:classify}, $\omega_\chi(d)$ is the derivative of
\[
 \frac{y^N}{(1-by^m)^s}=y^N+sb\,y^M+O(y^{M+m}),
\]
where $sb=\bar\Gamma$.
Comparing the coefficients for $q=q_i$ and using $p\nmid q_i$
gives $\overline{F_i}=0$.

We solve $F_i=0$ by interpolation over either the residue
field or the valuation ring. For a unit $c$ set
\[
 R(z)=\sum_{j=1}^s\binom{K+mz-1}{j-1}c^{-j}w_j.
\]
The coefficient of $w_j$ is a polynomial of degree $j-1$ with
leading coefficient $m^{j-1}c^{-j}/(j-1)!$, a unit since $s<p$.
Thus the $w_j$ give coordinates on the polynomials of degree
less than $s$. Evaluation at $1,\ldots,s$ is invertible since
these points are distinct modulo $p$. As $P_{q_i}=c^{q_i}R(i)$,
the first $s$ equations give $R(i)=0$ for $1\leq i<s$ and
$R(s)=c^{-N}$. Hence
\[
 R(z)=c^{-N}\binom{z-1}{s-1}.
\]
Comparing leading coefficients and evaluating at zero gives
\[
 w_s=m^{1-s}c^{s-N}
 \quad\text{and}\quad P_K=(-1)^{s-1}c^{K-N}.
\]
In particular the reduced equations imply $|P_K|=1$, as required
for Lemma~\ref{lem:inside}. Substituting $R(s+1)=sc^{-N}$
in the last equation leaves $sc^m=\Gamma$. After a finite
extension this has $m$ roots, each with $smc^{m-1}$ a unit.
Since the first $s$ equations determine the $w_j$ by an
invertible linear system, the Jacobian of $F=(F_i)$ is
invertible at every root.

Each reduced zero of $F$ therefore lifts uniquely. Fix a lift
$z_0=(c_0,w^0)$, the rotations, the weights and one reduced
solution for the $x_i$ above $\bar z_0$. Lemma~\ref{lem:packet}
gives an analytic inverse on the residue class of $z_0$.
Writing $z=(c,w)$ and using the maximum norm, we have
\[
 \|F(z)\|=\|z-z_0\|
\]
whenever $\|z-z_0\|<1$.
Indeed, the Jacobian and its inverse are integral, so the
linear term preserves the norm. The higher terms have norm
at most $\|z-z_0\|^2$. After extending constants,
choose $r<1$ in the value group greater than the common bound
for the $|\eta_{q_i}|$ in \eqref{eq:inside}. Every solution
in this residue class then lies strictly inside the closed
polydisk $\|z-z_0\|\leq r$.

Pull back the finite flat family of Lemma~\ref{lem:inside}
along the analytic inverse on this polydisk. On the resulting
space impose
\[
 F_i(z)+u\eta_{q_i}=0
\]
for $1\leq i\leq s+1$ and $|u|\leq1$.
The norm equality excludes boundary solutions for every $u$.
After rescaling the polydisk, Lemma~\ref{lem:finiteball}
gives constant length over the $u$-disk. At $u=0$ the only zero on
the base is $z_0$, and the invertible Jacobian shows that
the equations generate its maximal ideal. Their pullback
therefore cuts out the full fibre over $z_0$, whose length
is $\ell_f(\mathbf r')$ even if it is nonreduced.
At $u=1$ we recover the omitted equations by
\eqref{eq:inside}.

There are $\binom{n_e}{H}$ choices of labels and $m^{H-1}$
choices of relative rotations. For a given solution the
rotations are unique since $\lambda_H=1$ and $\bar c\neq0$.
For each of the $m$ zeros of $F$ the number of analytic
inverses summed over the selected weights is
$\prod_{i=1}^s(pi-s)$ by Lemma~\ref{lem:packet}. Summing the
remaining lengths by \eqref{eq:Ce} and using $n_f=n_e-H$
gives the normalized length
\[
 \binom{n_e}{H}m^{H-1}m\Bigl(\prod_{i=1}^s(pi-s)\Bigr)
 \frac{n_f!\,m^{n_f}}{n_e!\,m^{n_e}}C_f=a_HC_f.
\]
\end{proof}

\begin{lemma}\label{lem:rec}
Set $a_1=0$ and $a_H=\frac1{H!}\prod_{i=1}^{H-1}(pi-H+1)$ for $2\leq H<p$.
For $1\leq e<p$,
\begin{equation}\label{eq:shell-rec}
 C_e+\sum_{H=2}^{e-1}a_HC_{e-H}+ea_eC_0=(p-1)C_{e-1}.
\end{equation}
\end{lemma}
\begin{proof}
We shall compute the valuation of a norm first from its zeros
and then from the points of each fibre. Let $R$ be the ring of
analytic functions on $v(\gamma)\geq m\sigma$.
For each ordered list $\mathbf r$ of weights, the deforming
system defines a finite flat $R$-algebra $Q_{\mathbf r}$.
Indeed, Lemma~\ref{lem:classify} excludes $v(b_i)=\rho$ since
$\rho<\sigma$. Thus $G/(G_*U_\gamma)$ reduces to one in
$\vp_\rho X$, and Lemma~\ref{lem:finiteball} gives both
$v(z_i)>i\rho$ and finite flatness. Set
\[
 D_e=n_e!\,m^{n_e}
 \quad\text{and}\quad
 F_e=\prod_{\mathbf r}\operatorname{Norm}_{Q_{\mathbf r}/R}
                \Bigl(\prod_{i=1}^{n_e}b_i\Bigr).
\]
By Lemma~\ref{lem:wind}, $F_e$ has no zero on the annulus
$m\sigma\leq v(\gamma)\leq2m\sigma$.

After extending constants, let $R_0$ be the local ring of
the disk at a zero $\gamma_0$ of $F_e$ and set
$B=Q_{\mathbf r}\otimes_R R_0$. Multiplication by $b_i$ on
the finite free $R_0$-module $B$ has nonzero determinant
since $F_e$ is not identically zero. As $R_0$ is a discrete
valuation ring, we have
\[
 \ord_{\gamma_0}\operatorname{Norm}_{Q_{\mathbf r}/R}(b_i)
 =\operatorname{length}_{R_0}(B/b_iB)
\]
by the determinant formula \cite[Tag~02QB]{Stacks}. The right
side is the length of the part of $b_i=0$ supported over
$\gamma_0$, with $\gamma$ still a variable. By multiplicativity
of the norm these lengths add even if several $b_i$ vanish
together. Thus Lemma~\ref{lem:marks} gives
$D_e(p-1)C_{e-1}/m$ zeros counted with multiplicity.

By Weierstrass preparation \cite[\S2.2, Corollary~9]{BoschRigid},
after a finite extension $F_e$ is a product of linear factors
and a unit of constant valuation on the disk. Every zero
$\gamma_0$ has $v(\gamma_0)>2m\sigma$, so
$v(\gamma-\gamma_0)=md$ for $v(\gamma)=md$ and
$\sigma\leq d\leq2\sigma$. Thus for some constant $c_e$,
\[
 \frac{v(F_e(\gamma))}{D_e}=c_e+(p-1)C_{e-1}d.
\]

On the geometric fibre at $\gamma$, let $\ell_x$ be the
length of the local algebra at $x$. Multiplication by
$\prod_i b_i$ acts on each of its $\ell_x$ composition factors
by $\prod_i b_i(x)$. Thus the contribution of $x$ to
$v(F_e(\gamma))$ is $\ell_x\sum_i v(b_i(x))$
\cite[Tag~0GSZ]{Stacks}. Grouping the points by $H$ as in
Lemma~\ref{lem:classify} and applying Lemma~\ref{lem:wind} to
the values and Lemma~\ref{lem:loss} to the lengths gives
\[
 \frac{v(F_e(\gamma))}{D_e}
 =\Bigl(\frac1m+d\Bigr)\Bigl(C_e+\sum_{H=2}^{e-1}a_HC_{e-H}\Bigr)
 +\Bigl(\frac1m+ed\Bigr)a_eC_0.
\]
For $e=1$ the last term is zero. Comparing the coefficients
of $d$ proves \eqref{eq:shell-rec}.
\end{proof}

\begin{lemma}\label{lem:positive}
For $0\leq e<p$ we have
\[
 C_e=\frac{C_0}{e!}\prod_{i=1}^e(pi-e)>0 .
\]
Every prescribed last Witt coordinate giving jump $M=pa+me$ in this range
is realized over the given marked quotient.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:gap}, $C_0>0$. To solve the recurrence we
extend the formula for $a_H$ to all $H\geq2$. In
$\mathbb Q[[w]]$ set
\[
 r=p-1,\quad F(w)=1+\sum_{H\geq2}a_Hw^H
 \quad\text{and}\quad D(w)=\sum_{e=0}^{p-1}(C_e/C_0)w^e.
\]
In the coefficient of $w^e$ in $FD$, the term with $H=e$
is $a_e$, whereas in \eqref{eq:shell-rec} divided by $C_0$
it is $ea_e$. Thus Lemma~\ref{lem:rec} gives
$[w^e](F-rw)D=(1-e)a_e$ for $1\leq e<p$. Since $(F-rw)D$ has
constant term one, we obtain
\[
 (F-rw)D\equiv F-wF'\pmod{w^p}.
\]

Let $z=z(w)$ be the unique series with zero constant term
satisfying $z=w(1-pz)^{1/p}$. We claim that
\[
 F(w)=(1-z)(1-pz)^{-1/p}.
\]
Indeed, the derivative of the right side with respect to $z$
is $rz(1-pz)^{-1/p-1}$. Thus the linear coefficient in $w$
vanishes, and for $H\geq2$ Lagrange inversion
\cite[Theorem~2.1.1]{Gessel} gives the coefficient of $w^H$ as
\[
 \frac rH[z^{H-2}](1-pz)^{(H-1)/p-1}
 =\frac{r}{H(H-2)!}\prod_{i=1}^{H-2}(pi-H+1)=a_H,
\]
since $p(H-1)-H+1=r(H-1)$.

Now $F/w=1/z-1$, whence
\[
 F-wF'=\frac{w^2z'}{z^2}
 \quad\text{and}\quad F-rw=\frac{w(1-pz)}{z}.
\]
Dividing by the unit $F-rw$ gives
$D\equiv wz'/(z(1-pz))\pmod{w^p}$. Substituting
$w=z(1-pz)^{-1/p}$ in the residue \cite[Theorem~4.1.1]{Gessel},
we obtain for $0\leq e<p$
\[
 \begin{aligned}
 \frac{C_e}{C_0}
 &=\res_{w=0}\frac{z'(w)\,dw}{w^ez(w)(1-pz(w))}\\
 &=[z^e](1-pz)^{e/p-1}
 =\frac1{e!}\prod_{i=1}^e(pi-e)>0.
 \end{aligned}
\]

To realize the prescribed coordinate $f_n$, let $g$ be the
standard last coordinate of the reduction of $\chi_*$, with
the lower coordinates fixed by the marking. The difference
$f_n-g$ is a sum of primitive monomials $x^{-q}$ with
$q\leq M$. Choose integral lifts $u_q$ of their coefficients
and set
\[
 U=\mathcal P\Bigl(1+\vp_\alpha
       \sum_{\substack{q\leq M\\q\ {\rm primitive}}}u_qX^q\Bigr).
\]
For $e>0$ we have $\deg_{x^{-1}}g\leq pa<M$, so $u_M$ is a
unit. In all cases Lemma~\ref{lem:gap} gives normalized
length $C_e>0$ for the target $U$, so there is a solution
after a finite extension.

By Lemma~\ref{lem:recognize}, $\chi_{\rm base}+\kappa_1(G)$
agrees with $\chi_*+\kappa_1(U)$ at the root. Projection
preserves the indicated monomials at precision $\alpha$, so
$\kappa_1(U)$ reduces to the Artin--Schreier class of $f_n-g$.
Its image under the last Verschiebung adds
$(0,\ldots,0,f_n-g)$ to the Witt vector. The reduction
therefore has the prescribed last coordinate and jump $M$.
Since there are at most $a+1+mn_e=M+1$ branch points, we
obtain good reduction by Remark~\ref{rem:branch},
which follows from \cite[Proposition~6.18]{Obus} and
\cite[Corollary~5.13(i)]{OW}.

The correction has order dividing $p$ and lies in the tame
eigenspace, so it preserves the lower character. The two
lifts of the tame generator differ by an element of the kernel
of order $p$. Since the tame multiplier minus one is a unit,
conjugating by an element of this kernel identifies the lifts
and gives the required marking.
\end{proof}

\section{Proofs of the main results}\label{sec:proof}

We first complete the proof of Theorem~\ref{main:new} for odd $p$.
By Theorem~\ref{thm:treecriterion} and Lemma~\ref{lem:positive},
the remaining case has $M=pa+me$ with $e\geq p$. In fact $e>p$,
since $p\nmid M$ when $M>pa$ by \eqref{eq:jumps}. We then treat
$p=2$ and explain how to extend a prescribed lift of a quotient
of any degree $p^i$ in the cyclic tower.

\subsection{The case of a large last jump}\label{sec:large}

Retain the notation of Section~\ref{sec:count}. Suppose $M=pa+me$
with $e>p$. We shall use $A+1$ orbits to prescribe the primitive
coefficients through degree $K=pa+m$ at a small radius $h>0$.
Lemma~\ref{lem:hub} will supply the remaining $M-K=m(e-1)$
branch points.

\begin{lemma}\label{lem:large}
Let $e>p$ and let $h>0$ be rational and sufficiently small. Set
\[
 M=pa+me,\quad K=pa+m,\quad D=Mh,\quad s=\alpha-D
 \quad\text{and}\quad Y=\vp_hX.
\]
Choose $L$ as in the proof and form $B=B(z)$ as in
Section~\ref{sec:count}. For $G$ take the $A$ weights of $G_*$
and one further nonzero weight. On the closed unit polydisk with
coordinates $v_q$ for primitive $q\leq K$ set
\[
 U=\mathcal P\Bigl(1+\vp_s\sum_{\substack{q\leq K\\q\ {\rm primitive}}}v_qY^q\Bigr),
 \quad V=\frac{G}{G_*B^p}\quad\text{and}\quad W=V/U.
\]
On the balls $v(b_i)\geq2h$ and $v(z_i)\geq2ih$ impose on $W$ the primitive
equations through $K$ and the equations in allowed multiples of $p$
through $L$. The space of solutions is finite flat and surjective over
the polydisk, and both sets of inequalities are strict at every geometric
solution. The series $\vp_{-s}(V-1)$ is integral in $Y$, with
\[
 \overline{\vp_{-s}(V-1)}
 =\sum_{\substack{q\leq K\\q\ {\rm primitive}}}\bar v_qy^q,
\]
where $y=\bar Y$.
\end{lemma}
\begin{proof}
Choose $h>0$ with $2h<r_c$ and
\[
 D+Kh<\min\{\alpha,m(r_c-2h)\}.
\]
Set $\rho=h/10$ and $P=\lceil\alpha/h\rceil$. Choose positive integers
$k_0,L$ such that
\[
 \frac{p^{-k_0}}{p-1}<pa\rho,\quad L>p\alpha/\rho
 \quad\text{and}\quad L\geq p^{k_0}P,
\]
and set $J=\lfloor L/p\rfloor$. We have $P>K$ and $s>Kh$.

As in Lemma~\ref{lem:gap}, set $\theta=\kappa_1(G/G_*)$ and
$\chi=\chi_*+\theta$. Both $G$ and $G_*$ reduce to one at $h$, so
$\delta_\theta(h)<\alpha$. If $\delta_\theta(h)\geq D>pah=\delta_{\chi_*}(h)$,
then $\theta$ and $\chi$ have the same differential. It is exact
and regular away from $t=0$, since the branch points of $\theta$
are nonzero and have valuation greater than $h$. As $\chi$ has at
most $a+1+m(A+1)=K+1$ branch points, \eqref{eq:branch-ineq} bounds
the pole order by $K+1$. Thus by equivariance
\[
 \omega_\theta(h)=
 \sum_{\substack{q\leq K\\q\ {\rm primitive}}}a_qy^{q-1}dy.
\]
If $\delta_\theta(h)>D$, apply Lemma~\ref{lem:recognize} at precision
$\alpha-\delta_\theta(h)<s$. The primitive equations and the bound
$v([Y^q]U)\geq s$ for $q>0$ give $a_q=0$ for all $q$, a contradiction.
Thus $\delta_\theta(h)\leq D$ and $\delta_\chi(h)\leq D$.

Lemma~\ref{lem:recognize} at precision $s$ now gives
$v([Y^q]W)\geq s$ for $1\leq q\leq P$. The equations give strict
inequality in primitive degrees through $K$ and in allowed multiples
of $p$ through $P$. For primitive $q>K$ this follows from
\eqref{eq:recognize}, since the differential at depth $D$ and
$\overline{\vp_{-s}(U-1)}$ have no corresponding term.
By equivariance, $\overline{\vp_{-s}(W-1)}$ therefore vanishes
through degree $P$. For $q>P$ we have $v([Y^q]W)\geq qh>s$,
since all factors and their inverses are integral in $\vp_{2h}X$,
using $s>Kh$ for $U$. Hence $V=WU$ has the asserted reduction.

We next show that no representative has valuation $2h$. The slope
bound gives
\[
 \delta_\chi(2h)\leq D+Kh<\alpha
 \quad\text{and}\quad \delta_{\chi_*}(2h)=2pah<\alpha.
\]
Thus the rational product representing $\theta$ reduces to a $p$th
power at $2h$. If just one representative had valuation $2h$, the orders in
the directions of its orbit would be prime to $p$. Thus if any
representative has valuation $2h$, at least two do. For $r>2h$
we then lose at least $2m$ points from the count in the direction
of zero, so the right slope is at most $K-2m=pa-m$. We obtain
the contradiction
\[
 \alpha=\delta_\chi(r_c)
 \leq D+Kh+(pa-m)(r_c-2h)<\alpha
\]
by \eqref{eq:depth-bound} and our choice of $h$.

Now $G/(G_*U)$ reduces to one in $\vp_{2h}X$. The last assertion of
Lemma~\ref{lem:finiteball} gives $v(z_i)>2ih$. There are $A+1$
primitive equations and one further equation for each $z_i$. After
rescaling the balls, the first assertion of that lemma gives finite
flatness. Over the origin we may take the representatives of $G_*$,
one extra representative equal to zero, and $B=1$. The degree is
therefore positive on the connected base.
\end{proof}

\begin{lemma}\label{lem:last-hub}
Let $e>p$ with $p\nmid e$. Every prescribed last Witt coordinate giving
jump $M=pa+me$ is realized over the given marked quotient.
\end{lemma}
\begin{proof}
Let $g$ be the standard last coordinate of the reduction of $\chi_*$.
As in Lemma~\ref{lem:positive}, choose integral lifts $c_q$ of the
coefficients of $f_n-g$ and set
\[
 U=\mathcal P\Bigl(1+\vp_\alpha
 \sum_{\substack{q\leq M\\q\ {\rm primitive}}}c_qX^q\Bigr)
 \quad\text{and}\quad \gamma=\bar c_M\ne0.
\]
Take $K=pa+m$, $Y=\vp_hX$ and $s=\alpha-Mh$. On the family of
Lemma~\ref{lem:large} we have
\[
 \overline{\vp_{-s}(V-1)}
 =\sum_{\substack{q\leq K\\q\ {\rm primitive}}}\bar v_q\bar Y^q
 \quad\text{and}\quad
 \overline{\vp_{-s}(U-1)}=\gamma\bar Y^M,
\]
since $\alpha-qh=s+(M-q)h$. We shall choose a factor of the form
constructed in Subsection~\ref{sec:move} so that the product with
$V$ agrees with $U$ through degree $M$.

Apply Lemma~\ref{lem:hub} with $(a,j,e)$ replaced by
$(a+m,p-1,e-p)$, since
\[
 p(a+m)-m(p-1)=K\quad\text{and}\quad p(a+m)+m(e-p)=M.
\]
Fix $C\in k^\times$ and scale the roots of the resulting polynomial
$D_1$ of degree $B'=e-1$ so that $-CD_1(0)/M=\gamma$.
Write the primitive as $P=P_0+P_{\rm aux}$, with $P_0$ its principal
part at zero. For the increments $y=(y_1,\ldots,y_E)$ of the
parameters in that lemma, set $P_q(y)=[t^{-q}]P_{{\rm aux},y}$.
Since $[t^{-K}]P_0=-C/K$ and $dP$ starts at infinity with
$CD_1(0)t^{-M-1}dt$, we have
\[
 P_K(0)=C/K,\quad P_q(0)=0
 \quad\text{and}\quad P_M(0)=\gamma,
\]
where the middle equality holds for $K<q<M$ with $p\nmid q$.
Fix $v_K$ at an integral lift of $-P_K(0)$. The family remains
finite flat and surjective over the other $v_q$.

Let $\widehat A_y$ lift the sum of principal parts at one representative
of each nonzero orbit, with the prescribed increments. We dilate the
centres by a unit $u$ to vary the coefficient of degree $M$ while
fixing that of degree $K$. For each allowed $\ell$ with $p\ell\leq M$
adjoin a variable $z'_\ell$ and set
\begin{equation}\label{eq:J-last-hub}
 J=V\,\mathcal P\Bigl(
 \bigl(1+\vp_su^{-K}\widehat A_y((uY)^{-1})\bigr)^m
 \bigl(1+\vp_{s/p}\sum_{\substack{p\ell\leq M\\\ell\ {\rm allowed}}}z'_\ell Y^\ell\bigr)^p\Bigr).
\end{equation}
Here the $y_i$ and $z'_\ell$ range over closed unit disks and $|u|=1$.
The positive coefficients of $J$ in $Y$ have valuation at least $s$,
since the mixed terms of the last power have valuation at least
$1+s/p>s$. For each allowed $q\leq M$ impose
\[
 \Phi_q=u^K\vp_{-s}[Y^q](J-U)=0.
\]
At precision $s$ the projection of the $m$th power sums the rotated
principal parts with weights $\zeta^{-d}$, giving $P_{{\rm aux},y}$.
Dilation multiplies the coefficient of degree $q$ by $u^{q-K}$.
Thus at geometric points the reductions of the $\Phi_q$ are
\[
 f_q=u^K\bigl(v_q+(z'_{q/p})^p-\gamma\mathbf 1_{q=M}\bigr)+u^q P_q(y),
\]
where we omit bars and interpret a missing variable as zero.

For primitive $K\leq q<M$, dividing $f_q=0$ by $u^q$ gives
$P_q(y)=P_q(0)$, by our choice of $v_K$. These $E$ equations
isolate $y=0$ by the Jacobian assertion of Lemma~\ref{lem:hub}.
At $y=0$ the equation in degree $M$ gives $u^{M-K}=1$, so $u=1$
is isolated even when $p\mid B'$. The remaining equations give
\[
 v_q=-P_q(0)
 \quad\text{and}\quad  (z'_\ell)^p=-P_{p\ell}(0),
\]
where the first equality holds for every primitive $q<K$.
Thus we have an isolated common zero and as many equations as
base coordinates.

To lift this zero we use Lemma~\ref{lem:finiteball}, since the
zero need not be simple. Translate the base coordinates by integral
lifts of the zero, taking $u=1$ and $y=0$, and denote the new
coordinates by $x$. Lift the translated $f_q$ to integral polynomials
$F_q(x)$ vanishing at zero. By isolation we may choose an integral
polynomial $Q$ with $\bar Q(0)=1$ such that zero is the only common
zero of the $\bar F_q$ on $\bar Q\ne0$. On $|Q(x)|=1$ impose
\[
 F_q(x)+\lambda\bigl(\Phi_q-F_q(x)\bigr)=0
\]
for each allowed $q\leq M$ and $|\lambda|\leq1$.
Since $\Phi_q$ and $F_q$ agree on reduction at every geometric
point, each solution has $\bar x=0$. At $\lambda=0$ we have a
solution over $x=0$ by Lemma~\ref{lem:large}. The maximum principle
\cite[\S3.1, Theorem~15]{BoschRigid} on the affinoid of solutions
gives $\sup\|x\|<1$. After a finite extension choose $r$ in the
value group with $\sup\|x\|<r<1$.

On $\|x\|\leq r$ we have $|u|=|Q(x)|=1$, so the ambient family
is finite flat over this polydisk times the $\lambda$-disk.
All solutions lie in $\|x\|<r$. Rescaling and applying
Lemma~\ref{lem:finiteball}, we see that the fibre length is
constant in $\lambda$. It is positive at zero, so after a finite
extension we have a solution at $\lambda=1$.

The equations and equivariance give $J\equiv U\pmod{Y^{M+1}}$.
For $q>M$ the coefficient of $X^q$ in each series has valuation
at least $s+qh>\alpha$. Thus $v_0(J/U-1)>\alpha$. At the root the
projections converge, so we may omit the auxiliary $p$th powers
and use the integer projections. The resulting twist adds the
Artin--Schreier class of $f_n-g$.

The old points and the $A+1$ orbits of $G$ account for at most
$K+1$ branch points. Let $S_0$ be a pole of order $b'<p$ of
$\widehat A_y(S/u)$, where $S=1/Y$. Since $\bar y=0$ and
$\bar u=1$, the leading coefficient is a unit and $S_0$ has
reduction distinct from the other poles and their nontrivial
translates. Set $S=S_0+\vp_{s/b'}Z$. Then
\[
 \overline{Z^{b'}\bigl(1+\vp_su^{-K}\widehat A_y(S/u)\bigr)}
 =Z^{b'}+\nu,
\]
where $\nu\in k^\times$.
There are $b'$ simple zeros near $S_0$ by Hensel's lemma, and these
zeros, taken over all poles, exhaust the numerator by degree. Thus a
pole contributes at most $b'+1$ points before rotation. By
Lemma~\ref{lem:hub} the total contribution is at most $mB'=M-K$.
The character has at most $M+1$ branch points, so it has good
reduction by Remark~\ref{rem:branch}. The marking agrees as in
Lemma~\ref{lem:positive}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:new}]
By Theorem~\ref{thm:treecriterion} it remains to consider $m>1$
and $M>pa$ with all old branch points of valuation at least $r_c$.
Since $M\equiv pa\pmod m$, write $M=pa+me$ with $e>0$.
By \eqref{eq:jumps}, $p\nmid M$ and hence $p\nmid e$. The result
follows from Lemma~\ref{lem:positive} for $e<p$ and
Lemma~\ref{lem:last-hub} for $e>p$.
\end{proof}

\subsection{Quadratic twists in characteristic two}\label{sec:binary}

Suppose that $p=2$. Then $\alpha=2$ and the tame quotient acts
trivially, since $\Aut(C_{2^n})$ is a $2$-group. We take $m=1$ here
and treat the tame factor in Subsection~\ref{sec:cyclic-tame}.

To see why Lemma~\ref{lem:free-drop} fails for $p=2$, take $D=t^4$
and $c=1$. We would need a polynomial $Q=a_0+a_1t+a_2t^2$ of
degree two. Since
$\C(dt/(DQ))=((DQ)')^{1/2}dt/(DQ)$, the Cartier equation gives
\[
 (DQ)'=Q^2+1,\quad
 a_1t^4=a_0^2+1+a_1^2t^2+a_2^2t^4.
\]
Comparing coefficients gives $a_1=a_2=0$. Thus at a terminal
disk we shall use only the monic solution of
Lemma~\ref{lem:equivariant-critical}. At a split we need upper
slopes $2d$ and $2d+1$ in directions of lower slope $d$. We shall
first construct a lift of slope $2d$ and then obtain either slope
by a quadratic twist.

Use the tree of Section~\ref{sec:split}, stopping at lower depth one.
Let $T$ be the outer coordinate on an edge of length $L>0$. On the
initial edge take the prescribed lower character $\chi_-$, and on
any subsequent edge take the isolated character of
Lemma~\ref{lem:old-direction}. It has $d+1$ branch points in
$v(T)\geq L$ and for $0\leq r\leq L$ we have
\[
 \delta_{\chi_-}(r)=\beta+dr,
\]
where $0\leq\beta<\beta+dL\leq1$.
Translate an old branch point to $T=0$. We call $\chi_*$ a
\emph{minimal lift} if $2\chi_*=\chi_-$, it has $2d+1$ branch
points, all in $v(T)\geq L$, and for $0\leq r\leq L$ we have
\[
 \delta_{\chi_*}(r)=2\beta+2dr.
\]
For $\beta=0$ we require good reduction and leave the last Witt
coordinate of jump $2d$ free. For $\beta>0$ we impose no separability
condition on the reduction. The characters on an isolated direction
are unramified at infinity.

\begin{lemma}\label{lem:binary-inner}
Let $\chi_*$ be a minimal lift. Choose integers $K,N$ and a rational
$h>0$ with
\[
 K\in\{2d,2d+1\},\quad N\geq K,\quad
 (N+K)h<\min\{2-2\beta,L\}.
\]
Set $W=2-2\beta$, $D=2\beta+Nh$, $s=2-D$, $X=1/T$ and $Y=\vp_hX$. Let
$a_1,\ldots,a_d$ be the additional branch points of $\chi_*$ and
$G_*=\prod_{j=1}^d(1-a_jX)$. On the closed unit polydisk with coordinates
$v_q$ for positive odd $q\leq K$, set
\[
 U=1+\vp_s\sum_{\substack{1\leq q\leq K\\q\ {\rm odd}}}v_qY^q .
\]
After a finite flat surjective base change there are analytic functions
$b_1,\ldots,b_{K-d}$ and a polynomial $B$ in $X$ with analytic
coefficients and $B(0)=1$ such that, with
$G=\prod_{i=1}^{K-d}(1-b_iX)$ and $V=G/(G_*B^2)$,
\[
 v(b_i)>2h,\quad V-U=O(Y^{K+1}),\quad v_h(V-U)>s,
\]
the last inequality uniformly on geometric points. The character
$\chi=\chi_*+\kappa_1(G/G_*)$ satisfies $2\chi=\chi_-$ and has at most
$K+1$ branch points.
\end{lemma}
\begin{proof}
Each new point of $\chi_*$ has inertia of order two, so twisting
by $1/G_*$ removes all $d$ of them. We replace them by the $K-d$
points $b_i$. Each factor $1-b_iX$ is one at infinity and has no
pole except possibly at $T=0$, an old branch point. Hence
\[
 2\chi=\chi_-\quad\text{and}\quad
 \#\mathcal B(\chi)\leq d+1+(K-d)=K+1.
\]
By \eqref{eq:rule-cartier} we have
$\delta_\chi(r)\geq2\beta+2dr$ on $[0,L]$.

Choose $J$ with $2J\geq K$ and $2Jh>2$. Set
$B=1+\sum_{i=1}^Jz_iX^i$ and $A=V/U$. On the balls
$v(b_i)\geq2h$ and $v(z_i)\geq2ih$ impose
\[
 [Y^q]A=0
 \quad\text{and}\quad
 [Y^{2i}]A=0
\]
for odd $q$ with $1\leq q\leq K$ and for $1\leq i\leq J$, respectively.
Since $s>Kh$ and $L>2h$, all factors of $A$ and their inverses
are integral in $\vp_{2h}X$. In particular $v([Y^q]A)\geq qh$,
so the series converges at $v(T)=h$.

Suppose that $b=v_h(A-1)\leq s$. Then $0<b<2$. The equations and
the bound $2Jh>2$ imply that $\overline{\vp_{-b}(A-1)}$ is a
nonzero polynomial in $\bar Y$ involving only odd powers of degree
greater than $K$. Its differential has a pole of order greater
than $K+1$ at $t=\overline{T/\vp_h}=0$. Hence $\kappa_1(A)$ has
depth $2-b\geq D$ and this differential. On the other hand,
\[
 \chi=\chi_*+\kappa_1(U)+\kappa_1(A).
\]
The first two summands have depth at most $D$ and, at equality,
pole orders at most $2d+1$ and $K+1$, respectively. Thus the pole
of the last summand persists in $\chi$, contrary to
\eqref{eq:branch-ineq}. We conclude that $v_h(A-1)>s$.
The bound is uniform by the maximum principle
\cite[\S3.1, Theorem~15]{BoschRigid} through degree $2J$ and the
bound $qh$ thereafter. Since $A-1=O(Y^{K+1})$ by the equations,
multiplication by $U$ proves both assertions about $V-U$.

We have shown that $\delta_\chi(h)\leq D$. Hence
$\delta_\chi(2h)\leq D+Kh<2$. Since $\delta_{\chi_*}(2h)<2$,
the reduction of $G/G_*$ at $2h$ is a square. If any $b_i$ has
valuation $2h$, at least two indices must have this valuation.
Then for $r>2h$ at most $K-1$ points remain in the direction of
zero. The slope bound gives
\[
 2\beta+2dL\leq\delta_\chi(L)
 \leq D+Kh+(K-2)(L-2h)<2\beta+2dL,
\]
where the last inequality follows from $K-2\leq2d-1$ and
$(N+K)h<L$. This proves $v(b_i)>2h$ for all $i$.

In the variable $\vp_{2h}X$ the reduction of $G/(G_*U)$ is now
one. The even equations give $\overline B^{-1}\equiv1$ through
degree $J$ by Frobenius. Thus $v(z_i)>2ih$. There are $K-d$ odd
equations and $J$ even equations. Rescaling the balls and applying
Lemma~\ref{lem:finiteball} gives finite flatness. Over the origin
take $b_j=a_j$ for $1\leq j\leq d$, the extra representative zero
if $K$ is odd, and $B=1$. Surjectivity follows by connectedness.
\end{proof}

\begin{corollary}\label{cor:binary-strict}
Let $\chi_*$ be a minimal lift and $K=2d$ or $2d+1$. At the outer endpoint
prescribe the following data. If $\beta=0$, prescribe a standard last
Witt coordinate giving jump $K$. If $\beta>0$, prescribe a principal part
$\Psi$ at zero of order $K+1$ with $\C\Psi=\omega_-(0)$, where $\omega_-$
is the differential of $\chi_-$. There is a family of quadratic twists of
$\chi_*$ parametrized by a finite flat cover of the closed unit polydisk
in the $u_q$, $q$ positive odd $\leq K$. The map is surjective, with a
marked point over zero realizing the prescribed data. The change from
this point is represented up to squares by
\[
 1+\vp_W\Bigl(\sum_{\substack{1\leq q\leq K\\q\ {\rm odd}}}u_qX^q+E'\Bigr),
\]
where $W=2-2\beta$ and $E'$ has zero constant term and coefficients of spectral norm
uniformly less than one. At every point with all $|u_q|<1$ there are
exactly $K+1$ branch points.
\end{corollary}
\begin{proof}
Take $N=K$ in Lemma~\ref{lem:binary-inner} and make the base
change $v_q=\vp_{(K-q)h}(c_q+u_q)$, where the $c_q$ are integral
and will be chosen below. Since $s+Kh=W$, we have
\[
 V=1+\vp_W\sum_{\substack{1\leq q\leq K\\q\ {\rm odd}}}
 (c_q+u_q)X^q+E,
\]
where $[X^q]E=0$ for $q\leq K$ and
$v([X^q]E)>W+(q-K)h$ for $q>K$. The map remains finite flat and
surjective after this base change.

If $\beta=0$, choose the $\bar c_q$ to be the coefficients of the
prescribed last Witt coordinate minus that of $\chi_*$. The twist
at $u=0$ adds the Artin--Schreier class of this difference.

For $\beta>0$, write $\omega_*(0)$ for the differential of $\chi_*$
at the outer endpoint. Its only pole is at zero, of order $2d+1$.
By \eqref{eq:rule-cartier},
$\C\omega_*(0)=\omega_-(0)=\C\Psi$. Hence we can choose the
$\bar c_q$ so that, in $t=\bar T$,
\[
 \Psi-\omega_*(0)=
 d\Bigl(\sum_{\substack{1\leq q\leq K\\q\ {\rm odd}}}
 \bar c_qt^{-q}\Bigr).
\]
The twist adds precisely this differential at depth $2\beta$
when $u=0$.

When $|u_q|<1$ for every $q$, these same data are obtained, so the
right slope is $K$. Indeed, if $K$ is odd then $\bar c_K\ne0$,
and if $K$ is even all terms we add have degree less than $K$.
The slope bound forces equality in the count
$\#\mathcal B(\chi)\leq d+1+(K-d)$. In particular, the $K-d$ new
points are nonzero, distinct and disjoint from the old ones. At the
root we obtain good reduction by Remark~\ref{rem:branch}.

After extending constants choose a point $o$ over $u=0$. The change
from $o$ is represented by $V/V(o)$ up to squares. The terms involving
$E$ have valuation uniformly greater than $W$, and the products of
two positive-degree terms of valuation at least $W$ have valuation
at least $2W>W$. Division thus gives the asserted expansion.
\end{proof}

We now construct a minimal lift by induction on the number of
splits, as in Subsection~\ref{ss:induction}. Set
\[
 T_L=T/\vp_L,\quad K=2d,\quad S=2-2(\beta+dL)
 \quad\text{and}\quad W=S+KL=2-2\beta.
\]
By \eqref{eq:lower-monomial} the lower differential at $L$ is
$c\,dx/D$, where $x=\overline{T_L}$ and
$D=\prod_{i=1}^r(x-b_i)^{d_i+1}$ has degree $d+1$.

Suppose first that $S>0$. The inner endpoint is a split, and we
have a minimal lift on each outgoing edge by induction. We shall
keep the slope $2d_1$ in one direction $b_1$ and increase the
slope from $2d_i$ to $2d_i+1$ in each other direction $b_i$. Set
\begin{equation}\label{eq:binary-Omega}
 B=x-b_1,\quad F=D^2/B,\quad\Omega=\frac{c^2\,dx}{F},\quad
 N_1=2d_1,\quad N_i=2d_i+1
\end{equation}
with $i>1$ in the last equality.
Since $\C(B\,dx)=dx$, we have $\C\Omega=c\,dx/D$. The pole
at $b_i$ has order $N_i+1$ and
\[
 \sum_i(N_i+1)=\deg F=K+1
 \quad\text{and}\quad \ord_\infty\Omega=K-1.
\]
As in Subsection~\ref{ss:induction}, an iterate of Cartier kills
$c\,dx/D$ and hence $\Omega$. Thus $\Omega$ has zero residues.
Since Cartier commutes with taking principal parts,
Lemma~\ref{lem:old-direction} gives the required Cartier image
at each $b_i$.

Choose an old branch point with $T_L$-coordinate $\widetilde b_i$
above each $b_i$. In $Y_i=T_L-\widetilde b_i$ apply
Corollary~\ref{cor:binary-strict} with the principal part of
$\Omega$ at $b_i$. The sum of the marked characters has double
$\chi_-$ by compatibility of isolation. Their differentials sum to
$\Omega$ since the difference is regular on $\PP^1_k$. Thus the
sum has depth $2-S$ and left slope $K$ at $L$. We shall vary
the summands to prescribe the coefficients below $K$.

\begin{lemma}\label{lem:p2join}
For each $i$ let the family be finite flat and surjective over the closed
unit polydisk with coordinates $u_{ij}$ for odd $1\leq j\leq N_i$, with a
point over zero marked, and suppose the change from this point is
represented up to squares by
\[
 V_i=1+\vp_S\Bigl(\sum_{\substack{1\leq j\leq N_i\\j\ {\rm odd}}}u_{ij}Y_i^{-j}+E_i\Bigr),
\]
where $V_i$ is one at the marked point and $E_i$ is a series in positive
powers of $Y_i^{-1}$ with analytic coefficients of spectral norm less
than one. Use the convention of Subsection~\ref{ss:chart} at the Gauss
valuation. On the product of the families adjoin $d-1$ disk coordinates
$z_\ell$ and set
\[
 J=\Bigl(\prod_iV_i\Bigr)\Bigl(1+\vp_{S/2}\sum_{\ell=1}^{d-1}z_\ell T_L^{-\ell}\Bigr)^2
 =1+\vp_S\sum_{q>0}c_qT_L^{-q}.
\]
For rational $\epsilon>0$ the equations $c_q=\vp_\epsilon t_q$,
$1\leq q<K$, give, after extending constants, a finite flat surjection onto
the closed unit polydisk of the $t_q$. At every geometric point
$|u_{ij}|<1$, $|z_\ell|<1$ and $v_L(J-1)>S$.
\end{lemma}
\begin{proof}
Translation preserves integrality of the expansion at infinity.
Since $0<S<2$, we have $1+S/2>S$, so the $c_q$ have spectral
norm at most one. At a geometric point their reductions are the
coefficients of
\[
 f(x)+\sum_{\ell=1}^{d-1}\bar z_\ell^2x^{-2\ell},
\]
where $f(x)=\sum_{i,j}\bar u_{ij}(x-b_i)^{-j}$.
At a solution the coefficients of $x^{-q}$ vanish for $0<q<K$.
Since $K$ is even, differentiation gives $df/dx=O(x^{-K-2})$.
By \eqref{eq:binary-Omega}, $F$ clears all poles of $df/dx$ in
the affine line. Thus $F\,df/dx$ is a polynomial vanishing at
infinity, since $\deg F=K+1$. Hence $df=0$. Comparing principal
parts gives $\bar u_{ij}=0$ as every $j$ is odd. The even degrees
then give $\bar z_\ell=0$. Thus every $c_q$ reduces to zero and
$v_L(J-1)>S$ by discreteness.

There are $\sum_i d_i+r-1=d$ coordinates $u_{ij}$ and $d-1$
coordinates $z_\ell$, hence $K-1$ in all. Lemma~\ref{lem:finiteball}
gives finite flatness over the $t_q$. The marked points with $z=0$
lie over $t=0$, so the map is surjective by connectedness.
\end{proof}

Suppose now that $S=0$, so the edge ends at a terminal disk. We
need only the monic case of Lemma~\ref{lem:equivariant-critical}.
Indeed, for $p=2$ and $m=1$, equation \eqref{eq:phi-eq} reads
\[
 (DQ)'=Q^2+c^2.
\]
Writing $Q=x^d+\sum_{i<d}w_i^2x^i$, we obtain the following
identity for $0\leq i<d$.
\[
 w_i^2=\bigl([x^{2i+1}]DQ\bigr)^{1/2}-c\mathbf 1_{i=0}.
\]
The right sides are affine linear in the $w_i$. The leading
monomials $w_i^2$ are pairwise coprime, so the squarefree monomials
give a basis of the quotient algebra, of dimension $2^d$ over $k$.
The Cartier equation shows that the roots of $Q$ are simple and
disjoint from those of $D$.

Lift the old exponents with sum zero as in the discussion preceding
Lemma~\ref{lem:terminal-chart}. The resulting character has depth
two and differential $\omega'$ with $\C\omega'=\omega'+\omega_-$.
Hence $c^2dx/(DQ)-\omega'$ is logarithmic, with residue one at
each new root. The proof of Lemma~\ref{lem:terminal-chart} with
$j=0$ applies here. Indeed, even with the leading coefficient of
$Q$ allowed to vary, $(DQ)'=Q^2+c^2$ expresses the square of each
coefficient as an affine linear function of the coefficients.
Thus moving the $d$ new roots and adjoining $d-1$ variables for
the auxiliary square gives independent coefficients below $K$.

In both cases the marked point $o$ has $J(o)=1$, depth $2-S$
and left slope $K$ at $L$. Choose a rational $0<\epsilon<L$
such that the slope remains $K$ on $[L-\epsilon,L]$. The equations
\[
 c_q=\vp_\epsilon t_q
\]
for $1\leq q<K$ give a finite flat surjection onto the closed unit $t$-polydisk.
For $S=0$ this is the closed domain in the proof of
Lemma~\ref{lem:compact}, and for $S>0$ it follows from
Lemma~\ref{lem:p2join}. At every point $v_L(J-1)>S$, so the
depth and differential at $L$ are fixed.

We apply the minimization argument of Lemma~\ref{lem:compact}.
At a terminal disk the new roots have fixed reductions. At a
split the inequalities $|u_{ij}|<1$ and
Corollary~\ref{cor:binary-strict} give distinct branch points in
each direction. Thus all $K+1$ branch points in $v(T)\geq L$
give disjoint sections with constant inertia orders. As in
Subsection~\ref{ss:induction}, the resulting family is smooth with
the prescribed quotient, and a point of full inertia gives
connectedness. Good reduction on the initial edge and
Lemma~\ref{lem:old-direction} on the other edges give closed
disks in the quotient and positive depth for the first quotient
at $0<r\leq L$. Thus the residue extensions are purely inseparable
of full degree by Subsection~\ref{ss:good}.

By Lemma~\ref{lem-prescribed-minimum} on the reduced affinoid,
choose a point $a$ minimizing the left endpoint $\lambda$ of the
interval $\lambda\leq r\leq L$ on which
\[
 \delta_a(r)=2\beta+Kr.
\]
Comparison with $o$ gives $\lambda\leq L-\epsilon$. Set $r=\lambda$
and $\Delta=L-r$. For a polynomial $P$ over $k$ in positive odd
degrees below $K$, choose an integral lift $\widehat P$ in the same
degrees. We can find $b$ with
\[
 J(b)\equiv J(a)
 \bigl(1+\vp_{S+K\Delta}\widehat P(\vp_r/T)\bigr)
 \pmod{T_L^{-K}}.
\]
Indeed, in $T_L^{-1}$ the added term of degree $j$ has valuation
at least $S+(K-j)\Delta\geq S+\epsilon$, so surjectivity gives
$b$. All positive coefficients of $J(b)/J(a)$ in $T_L^{-1}$
have valuation $>S$ by \eqref{eq:gauss-norm}. In $\vp_r/T$ those
of degree $q\geq K$ therefore have valuation
$>S+q\Delta\geq S+K\Delta$. This gives \eqref{eq:linear-part}
with $F=P(t^{-1})$ and $t=\overline{T/\vp_r}$.

If $\lambda>0$, all branch points reduce to zero at $\lambda$
and the right slope is $K$. By \eqref{eq:rule-cartier} the
Cartier image is the lower monomial. Thus the upper differential is
\[
 Ct^{-K-1}dt+df,
\]
where $C\in k^\times$ and $f\in\sum_{\substack{0<j<K\\j\ {\rm odd}}}kt^{-j}$.
Taking $P(t^{-1})=-f$ leaves $Ct^{-K-1}dt$, so the depth at
$\lambda$ is unchanged and the left slope is $K$. By the slope
bound $\delta_b(r)-(2\beta+Kr)$ is nonincreasing. It vanishes
at $\lambda$ and $L$, hence throughout $[\lambda,L]$ and, by
piecewise linearity, just to the left of $\lambda$. This
contradicts minimality.

Thus $\lambda=0$ and $S+KL=W$. The same calculation at zero
adds $dP(t^{-1})$ if $\beta>0$ and the Artin--Schreier class
of $P(t^{-1})$ if $\beta=0$, preserving the slope $2d$.
At the root, depth zero, initial slope $2d$ and the branch count
give good reduction by Remark~\ref{rem:branch}. This completes
the construction of a minimal lift.

For $n=2$, Dang proved the extension result under an additional
hypothesis on the quadratic lift
\cite[Theorem~0.5 and Definition~4.1]{DangFour}.

\begin{proposition}\label{prop:binary}
For $p=2$ and $n\geq2$, every marked lift of the quotient of a local
$C_{2^n}$-action by its subgroup of order two extends after a finite
extension of constants.
\end{proposition}
\begin{proof}
As in Subsection~\ref{ss:induction}, the tree is finite. Indeed,
by Lemma~\ref{lem:old-direction} each occupied direction at lower
depth in $(0,1]$ contains at least two old points, so every path
has positive lower slope. Applying the preceding construction
from the terminal disks back to the root gives a minimal lift
$\chi_*$ on the initial edge with $d=a$, $\beta=0$ and $L>0$.

Let $g$ be the standard last coordinate of its reduction, with lower
coordinates fixed by the marking. Write $M=2a+e$ and lift the coefficients
of $f_n-g$ to integral $c_q$ for odd $1\leq q\leq M$. It suffices to realize
the twist represented at the root by
\[
 U_0=1+\vp_2\sum_{\substack{1\leq q\leq M\\q\ {\rm odd}}}c_qX^q .
\]
If $e=0$ or $1$, take $K=N=M$ in Lemma~\ref{lem:binary-inner} and
set $v_q=\vp_{(M-q)h}c_q$. Then $U=U_0$ and $V-U_0$ vanishes
through degree $M$. In degree $q>M$ its coefficient in $X$ has
valuation greater than $s+qh>2$. Thus $v_0(V/U_0-1)>2$ and the
twisted character has at most $M+1$ branch points.

Suppose that $e>1$. By \eqref{eq:jumps} we have $e=2l+1$ with
$l\geq1$ and $\gamma=\bar c_M\ne0$. Apply Lemma~\ref{lem:binary-inner}
with $K=2a+1$, $N=M=K+2l$, $s=2-Mh$ and $Y=\vp_hX$. The positive
coefficients of $V$ and $U_0$ in $Y$ have valuation at least $s$ and
\[
 \overline{\vp_{-s}(V-1)}
 =\sum_{\substack{1\leq q\leq K\\q\ {\rm odd}}}\bar v_q\bar Y^q
 \quad\text{and}\quad
 \overline{\vp_{-s}(U_0-1)}=\gamma\bar Y^M.
\]

To prescribe the $l$ odd coefficients above $K$ we use $l$ simple
poles. Choose distinct $\rho_1,\ldots,\rho_l\in k^\times$ and lift
them to units $\widetilde\rho_i$. Adjoin $l$ variables $y_i$ and
$a+l$ variables $z'_i$ on closed unit disks and set
\[
 H=1+\vp_s\sum_{i=1}^l\frac{y_i}{Y^{-1}-\widetilde\rho_i},\quad
 J=VH\Bigl(1+\vp_{s/2}\sum_{i=1}^{a+l}z'_iY^i\Bigr)^2.
\]
Since $1+s/2>s$, the positive coefficients of $J$ in $Y$ have
valuation at least $s$. For $1\leq q\leq M$ impose
$\Phi_q=\vp_{-s}[Y^q](J-U_0)=0$. Expanding each simple fraction
at $Y=0$ gives
\[
 \overline{\Phi_q}=\bar v_q+\sum_{i=1}^l\bar y_i\rho_i^{q-1}
 +(\bar z'_{q/2})^2-\gamma\mathbf 1_{q=M},
\]
where a missing variable is zero. For $q=K+2+2j$ with $0\leq j<l$ we obtain
\[
 \sum_{i=1}^l\bar y_i\rho_i^{K+1+2j}=\gamma\mathbf 1_{j=l-1}.
\]
Dividing column $i$ by $\rho_i^{K+1}$ gives the Vandermonde matrix
in the distinct $\rho_i^2$. Thus the solution $\bar y_i=A_i$ is
unique. If some $A_i=0$, the first $l-1$ equations force all the
others to vanish by the same argument, contrary to $\gamma\ne0$.
The odd degrees through $K$ determine the $\bar v_q$ and the even
degrees determine the $\bar z'_i$ by Frobenius. We have a unique
common zero in the $M=(a+1)+l+(a+l)$ residue coordinates.

As in Lemma~\ref{lem:last-hub}, translate the zero to the origin
and lift the resulting polynomials to $F_q(x)$ with $F_q(0)=0$.
For $|\lambda|\leq1$, the equations
\[
 F_q(x)+\lambda\bigl(\Phi_q-F_q(x)\bigr)=0
\]
for $1\leq q\leq M$ force $\bar x=0$ by uniqueness, so Lemma~\ref{lem:finiteball}
applies on the entire closed polydisk. By
Lemma~\ref{lem:binary-inner} the fibre at $\lambda=0$ contains a
point over $x=0$. Constancy of the fibre length gives a solution
at $\lambda=1$ after a finite extension.

At this solution $J$ and $U_0$ agree through degree $M$. For $q>M$
their coefficients of $X^q$ have valuation at least $s+qh>2$.
Hence $v_0(J/U_0-1)>2$, and omitting the auxiliary squares gives
$\chi_*+\kappa_1(GH/G_*)$. In the coordinate $t=Y^{-1}$ the
factor $H$ has a simple pole at each $\widetilde\rho_i$. Setting
$t=\widetilde\rho_i+\vp_sZ$, we obtain
\[
 \overline{\vp_{-s}(t-\widetilde\rho_i)H}=Z+A_i.
\]
Since $A_i\ne0$, Hensel's lemma gives a simple zero in this
direction. These $l$ zeros exhaust the numerator by degree. The
number of branch points is therefore at most
$(a+1)+(a+1)+2l=M+1$.

In both cases the twist adds the Artin--Schreier class of $f_n-g$,
hence $(0,\ldots,0,f_n-g)$ under the last Verschiebung. Thus the
reduction has the prescribed last jump, and
Remark~\ref{rem:branch} gives good reduction. Doubling the character
recovers the fixed quotient. We may match the marking since every
deck transformation of the lower cover lifts under the surjection
$C_{2^n}\to C_{2^{n-1}}$.
\end{proof}

\subsection{The tame factor and the passage to arbitrary quotients}\label{sec:cyclic-tame}

When $C_m$ acts trivially on $C_{p^n}$, Dang
\cite[Proposition~0.4]{DangFour} reduced the refined lifting problem
to the $p$-group, extending an argument of Obus
\cite[Proposition~6.3]{ObusSurvey}. We give the details for one
step of the tower to keep track of the markings.

\begin{proposition}\label{prop:cyclic-tame}
Let $k$ be algebraically closed of characteristic $p>0$, including $p=2$.
Set $P_i=C_{p^i}$ and $H=C_m$, $p\nmid m$. For $n\geq2$ suppose that
every marked lift of the $P_{n-1}$-quotient of a local $P_n$-action
extends to a lift of the action after a finite extension of the
coefficient ring. Then every marked lift of the $P_{n-1}\times H$-quotient
of a local $P_n\times H$-action extends to a marked lift of the action
after a finite extension of the coefficient ring. For $n=1$ this holds
without any lifting hypothesis.
\end{proposition}
\begin{proof}
Let $Y_n$ be the disk with the given action and $Y_i$ the quotient
by the subgroup of order $p^{n-i}$. Set
\[
 B=Y_n/(P_n\times H),\quad X_i=Y_i/H
 \quad\text{and}\quad D=Y_i/P_i=Y_0.
\]
Since the fields of $X_i$ and $D$ have coprime degrees $p^i$
and $m$ over the field of $B$, their compositum is the field
of $Y_i$. By \eqref{eq:invariants} the corresponding quotients
of the prescribed lift $\mathcal Y_{n-1}$ are smooth marked disks
$\mathcal X_{n-1}$, $\mathcal D$ and $\mathcal B$. We shall lift
$X_n/B$ and then take the compositum with $\mathcal D$.

For $m>1$ choose a parameter $T$ on $\mathcal D$ by averaging
as in \eqref{eq:average}. A generator of $H$ sends $T$ to $\xi T$,
where $\xi\in R^\times$ is the lift of the primitive $m$th root
giving the tangent action. Thus $S=T^m$ is a parameter on
$\mathcal B$. For $m=1$ take $S=T$.

For $n\geq2$, lift $X_n/B$ over $\mathcal X_{n-1}/\mathcal B$
by hypothesis. If $m>1$, linearizing the $H$-action on
$\mathcal Y_{n-1}$ gives a unique fixed section. Since $P_{n-1}$
commutes with $H$, it fixes this section, whose image on
$\mathcal D$ is $T=0$. Thus $\mathcal X_{n-1}$ has full inertia
above $S=0$. In $\mathcal X_n$ the inertia group there maps onto
$P_{n-1}$, so it is all of $P_n$.

For $n=1$ we construct a lift with full inertia above $S=0$
directly. Choose an Artin--Schreier generator $y$ of $X_1/B$ with
$y^p-y=f(\bar S)$ in standard form and choose a generator acting by
$y\mapsto y+1$. If $f$ has pole order $j$, then $p\nmid j$ and
$y$ has pole order $j$ on $X_1$. Extracting a $j$th root of a unit,
we may write $y=z^{-j}$ for a parameter $z$. On $R[[Z]]$ set
\[
 \sigma(Z)=Z(\zeta_p+Z^j)^{-1/j},
\]
choosing the root whose constant term reduces to one. Then
$\sigma(Z^{-j})=\zeta_p Z^{-j}+1$, so $\sigma^p(Z)/Z$ is a
$j$th root of unity reducing to one. Hence $\sigma^p=1$ and the
action lifts the given one. By \eqref{eq:invariants} the norm
of $Z$ is a quotient parameter. Lift the change from the reduction
of this parameter to $\bar S$ with zero constant term. This
identifies the quotient with $\mathcal B$ and sends the fixed
section $Z=0$ to $S=0$.

If $m=1$ we are done. Otherwise set $Q=p^n$ and centre a
parameter $Z$ on $\mathcal X_n$ at the unique point over $S=0$.
The generic multiplicity of $S$ at this point is $Q$, and the
order of $\bar S$ on $X_n$ is also $Q$. Thus $S=Z^QU(Z)$ with
$U\in R[[Z]]^\times$. Choose an $m$th root of $U$ and set
$T'=T/U^{1/m}$. The normalization of $(T')^m=Z^Q$ is $R[[W]]$,
where
\[
 Z=W^m\quad\text{and}\quad T'=W^Q.
\]
Indeed, this ring is finite and normal, and the two fraction
fields agree by B\'ezout's identity since $(m,Q)=1$.

The commuting actions on the compositum preserve this normalization.
On reduction the two marked subfields generate the field of $Y_n$,
so the normalization has the required special fibre and marking.
Taking invariants under the subgroup of order $p$ gives the
normalization of $\mathcal B$ in the compositum of the fields of
$\mathcal X_{n-1}$ and $\mathcal D$. This is precisely
$\mathcal Y_{n-1}$, since it is normal and these two subfields
already have coprime degrees $p^{n-1}$ and $m$. The identification
respects the markings on both subfields, hence also on $Y_{n-1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:general}]
It suffices to extend a marked lift at level $j$ to one at level
$j+1$ for $i\leq j<n$.

Suppose first that $G$ is nonabelian. By
\cite[Proposition~1.6 and Remark~1.7]{Obus}, the vanishing of the
KGB obstruction gives $u_1\equiv-1\pmod m$. The upper jumps for
the full extension are $u_l/m$ by \cite[Lemma~3.6]{OP}. Thus for a generator $\sigma$ of
$P$, Obus and Pries \cite[Theorem~1.1(b) and~(d)]{OP} give
\[
 \frac{|\op{Cent}_G(\sigma)|}{p^n}=\gcd(m,u_1)=1
 \quad\text{and}\quad u_l\equiv u_1\equiv-1\pmod m.
\]
Hence $C_m$ acts faithfully on $P$. Since the kernel of
$\Aut(C_{p^n})\to\Aut(C_p)$ is a $p$-group, the action remains
faithful on every nontrivial quotient of $P$. In particular
$m\mid p-1$. At level $j+1$ the jumps are $u_1,\ldots,u_{j+1}$,
so Theorem~\ref{main:new} applies for $j\geq1$.

For $j=0$ we use the lift at level one constructed by Obus
\cite[Lemma~4.2]{Obus}. To identify its tame quotient with the
prescribed one, choose a parameter $x$ on the common special fibre
with $\tau(x)=\zeta x$. Averaging as in \eqref{eq:average} gives
parameters $T,T'$ on the two lifts reducing to $x$ and satisfying
\[
 \tau(T)=\xi T\quad\text{and}\quad \tau(T')=\xi T'.
\]
The isomorphism $T\mapsto T'$ therefore respects the action and
the marking.

If $G$ is abelian, then $G=C_{p^n}\times C_m$. For $j\geq1$ the
assertion for the $p$-group follows from Theorem~\ref{main:new}
with $m=1$ for odd $p$ and from Proposition~\ref{prop:binary} for
$p=2$. Proposition~\ref{prop:cyclic-tame} gives the assertion
for $C_{p^{j+1}}\times C_m$, including $j=0$. Since there are
only $n-i$ steps, the final coefficient ring is finite over $R$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dihedral}]
The upper jumps of the cyclic subextension of a local
$D_{p^n}$-action are odd by \cite[Remark~1.10]{Obus}. Hence the
KGB obstruction vanishes by \cite[Proposition~1.6]{Obus}, and we
apply Theorem~\ref{main:general} with $m=2$. When no quotient lift
is prescribed, take $i=0$ and lift $x\mapsto-x$ by $T\mapsto-T$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:global}]
The first assertion follows from
Theorem~\ref{main:general} and the local--global principle
\cite[Theorem~3.1]{ObusSurvey}.

For the second assertion, let $y\in Y(k)$ and let $z$ be
its image in $Z$. Set $I=\Gamma_y$. Then
\[
 (\Gamma/N)_z=IN/N\simeq I/(I\cap N).
\]
Since $N$ is a $p$-group, $I\cap N$ is a subgroup of the
cyclic Sylow $p$-subgroup of $I$. Moreover,
\[
 \widehat{\cO}_{Z,z}\simeq
 \widehat{\cO}_{Y,y}^{I\cap N}.
\]
Completing the prescribed lift at $z$ therefore gives a lift
of the quotient action of $I/(I\cap N)$. If $I\cap N$
is nontrivial, Theorem~\ref{main:general} gives a lift of
the $I$-action inducing this lift of the quotient. If
$I\cap N$ is trivial, the required local lift is already
given.

Choose one point above each branch point of $Y\to X$ and
take a common finite extension of the coefficient rings of
the resulting local lifts. We apply the patching construction
of \cite[Propositions~1.2.2 and~1.2.4]{Saidi}. Away from
the branch points of $Y\to X$, the finite \'etale cover and
the maps to its quotients lift uniquely modulo each power
of the uniformizer. The same uniqueness on the intersections
with the completed local rings makes the identifications
compatible with the prescribed quotient. Patching gives the
required lift of the tower.
\end{proof}

\clearpage
\bibliographystyle{plain}
\bibliography{references}
\end{document}